%% file: smale-pugh.tex
\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.markings}
\definecolor{sea}{HTML}{006F78}
\definecolor{rust}{HTML}{B24514}
\usepackage[unicode,colorlinks=true,linkcolor=sea,urlcolor=sea,citecolor=sea]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\HP}{H_{\mathbb P}}
\newcommand{\Hil}{H_{\mathrm{pl}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\LL}{\mathcal L}
\newcommand{\pp}{\partial}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\hypersetup{pdftitle={Bounds and growth for closed solutions of polynomial Abel equations},pdfauthor={Haibo Lu}}
\title[Closed solutions of polynomial Abel equations]{Bounds and growth for closed solutions of polynomial Abel equations}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{28 December 2026}
\AtBeginDocument{\begingroup\footnotesize\fontencoding{OT1}\selectfont\endgroup}
\begin{document}
\begin{abstract}
Let \(H_{\mathbb P}(d)\) be the supremum of the number of isolated
real closed solutions of \(x'=A(t)x^3+B(t)x^2\) on \([0,1]\) for
polynomial coefficients of degree at most \(d\).
We bound it by the planar Hilbert number in degree \(\sqrt{2d}+O(1)\).
This gives uniform finiteness conditional on the planar uniform
bound of OpenAI. Using a bound on arithmetic formula size, we construct
more than \(d^{c\sqrt{\log\log d}}\) hyperbolic solutions of each
sign for large \(d\) and an absolute \(c>0\), even with either
coefficient fixed at any polynomial taking both signs on the interval.
In time degree three we prove a sharp bound of nine on the whole
return interval near an explicit center. Rational pairs realize
all 45 distributions of up to eight nonzero solutions between
the two signs. For normalized cubic pairs the sharp local bounds
near zero are eight for the number of isolated nonzero solutions
and seven for their individual multiplicities.
\end{abstract}
\maketitle
\input{introduction}
\input{suspension}
\input{growth}
\input{moments}
\input{passages}
\input{scales}
\input{local}
\input{endpoint}
\input{cluster}

\input{neighborhood}
\appendix
\input{compression}
\input{negative}
\input{wronskians}
\input{references}

\end{document}


\begin{abstract}
This supplement to \emph{Bounds and growth for closed solutions of
polynomial Abel equations} gives two additional rational examples.
In the first there are four hyperbolic solutions of each sign. In
the second there are eight on one side of zero and none on the other.
We verify the counts over the whole real return interval.
\end{abstract}
\maketitle

We study \(x'=A(t)x^3+B(t)x^2\) with \(x(-1)=x(1)\).
The real return map \(T\) is defined on all initial values whose
solutions remain finite throughout \([-1,1]\).
We count distinct isolated fixed points. The origin is always a
fixed point, and has multiplicity two if \(\int B\ne0\), since
\(T(r)=r+r^2\int B+O(r^3)\). At a nonzero fixed point a simple
zero of \(T(r)-r\) is equivalent to hyperbolicity, since \(T'>0\).
Integrals without limits are taken over \([-1,1]\).
\input{nine}
\input{oneside}
\input{disclosure}

%% file: introduction.tex
\section{The polynomial Smale--Pugh problem}\label{sec:intro}

How many isolated real solutions of
\begin{equation}\label{eq:abel}
          x'=A(t)x^3+B(t)x^2,\qquad x(1)=x(0)
\end{equation}
can occur when \(A,B\) range over the polynomials of degree at most
\(d\)? This is the polynomial case of the Smale--Pugh problem
\cite[\S1]{HTZ1}. We compare the number with a planar Hilbert
number, construct families for which it grows faster than every
power of \(d\), and study the first degree beyond the known
quadratic case.

Let \(T(r)=x(1)\) for the solution starting at \(x(0)=r\).
Its domain consists of \emph{all} \(r\in\R\) for which \(x\)
remains finite on \([0,1]\). This is an open interval containing
zero, by continuous dependence and the ordering of scalar solutions.
The map \(T\) is real analytic and \(T'>0\). We count distinct
isolated fixed points, including zero when isolated. If \(T\)
equals the identity near zero, it does so on its entire domain.
We call this a \emph{center}, with count zero. A closed solution
is \emph{hyperbolic} if \(T'(r)\ne1\).

\subsection{Comparison with planar fields}
Write \(\HP(d)\) for the supremum of this count over the two
real polynomial spaces, including zero polynomials.
Lins Neto's construction \cite{LN}, as recalled in
\cite[p.~2]{HTZ1}, gives arbitrarily many isolated closed solutions
as the degrees increase. The uniform question asks whether one
finite bound works for all pairs once \(d\) is fixed.
There is no condition on the sizes of their coefficients, on
their values at the two ends, or on the size of a closed graph.

Let \(\Hil(D)\) be the supremum of the number of limit cycles of
a real planar polynomial vector field with both components of
total degree at most \(D\). We count geometric images of nonconstant
periodic solutions. A limit cycle has an open neighborhood containing
no other whole periodic orbit. Write \(H_+(d)\) for the supremum when only positive
isolated closed solutions of \eqref{eq:abel} are counted. These suprema may
a priori be infinite.

\begin{theorem}\label{thm:upper}
For integers \(r\ge2\) and \(0\le d\le 2r+1\),
\begin{equation}\label{eq:five}
                     \HP(d)+r-2\le\Hil(r+3).
\end{equation}
For \(r\ge2\) and \(0\le d\le2r-1\),
\begin{equation}\label{eq:positive}
                     H_+(d)+r-1\le\Hil(r+2).
\end{equation}
For \(d\ge1\) we also have
\begin{equation}\label{eq:compressed}
      \HP(d)+1\le\Hil(n+3),\qquad
            n=\left\lceil\frac{\sqrt{8d+65}-3}{2}\right\rceil .
\end{equation}
\end{theorem}

Thus \(\HP(5)\le\Hil(5)\), while the count on one sign
in degree three needs only planar degree four.
For large \(d\), \eqref{eq:compressed} uses planar degree
\(\sqrt{2d}+O(1)\). To deduce finiteness we use the following
external statement, given in \cite[Theorem~1.1]{OAI} and in the
exposition \cite[Theorem~A and Definition~1.1]{Uniform} following
the Lean formalization of the planar argument.
\begin{equation*}\tag{P}\label{eq:external}
 \text{For each integer \(D\ge1\) there is a finite integer \(B_D\)
 with \(\Hil(D)\le B_D\).}
\end{equation*}
The convention on isolation in \eqref{eq:external} is exactly
the one used here.

\begin{corollary}\label{cor:finite}
Assuming \eqref{eq:external}, for every \(d\ge0\) the number
\(\HP(d)\) is finite and is a maximum.
\end{corollary}

Indeed, choose \(r\ge2\) with \(d\le2r+1\). By \eqref{eq:five},
\(B_{r+3}-r+2\) bounds a nonempty set of nonnegative integer
counts. The comparisons themselves are independent of
\eqref{eq:external}. They give no numerical bound without an
estimate of the corresponding Hilbert number.

The planar field obtained by adjoining \(\dot t=1\) to the scalar
equation has no periodic orbits. Instead, we take a finite selection
of closed solutions and construct a polynomial field with two
turns. One leg of each circuit approximates the scalar equation,
and the other almost preserves the final value. We use the reciprocal
of \(x\) and obtain extra cycles to account for zero. In
\eqref{eq:five} and \eqref{eq:positive} the two legs run close to a parabola and a line.
For \eqref{eq:compressed}, let \(\mu=\int_0^1 B\) and
\(q(t)=\int_0^t(B-\mu)\). We approximate \(q\) and \(A-\mu q\)
by restricting low-degree planar polynomials to a graph of higher
degree. Only the chosen compact sets of solutions require uniform
approximation. The degree bound is independent of this choice.

\subsection{Growth with one prescribed coefficient}
For \(\deg A\le n,\ \deg B\le m\), \(n,m\ge2\), Huang, Tian and
Zhao \cite[Theorem~5.2]{HTZ2} obtain the lower bound
\[
             2\big(m-\lfloor m/2\rfloor+\lfloor n/2\rfloor\big)-1
\]
including zero. In particular \(\HP(d)\ge2d-1\) for \(d\ge2\).
Already with one coefficient fixed, the large-degree behavior
depends on whether that coefficient changes sign.

\begin{theorem}\label{thm:growth}
There is an absolute \(c>0\) with the following property.
Fix a real polynomial \(g\) taking both signs in \((0,1)\).
For every sufficiently large \(d\) depending on \(g\), each family
\[
   A=g,\quad\deg B\le d\qquad\text{and}\qquad
   B=g,\quad\deg A\le d
\]
contains an equation with more than \(d^{c\sqrt{\log\log d}}\)
hyperbolic closed solutions of each sign. For \(A=g\) one may
impose \(\int_0^1 B=0\). For \(B=g\) one may require an additional
hyperbolic rational solution above the selected positive graphs.
\end{theorem}

For instance \(g(t)=t-1/2\) suffices. If \(g\) is nonzero and
has one weak sign, the maximum total count is two for
\(d\ge\deg g\) by Proposition~\ref{prop:onesign}.
For sign-changing \(g\), the arithmetic formula size bound of
\cite[Lemma~2.1]{Many} yields short compositions with many simple
intersections. We adapt the maps in \cite[\S\S5--6]{Many} and the
alternating contacts and Hermite interpolation in
\cite[\S7.3 and Appendix~A.1, A.3]{Many}. In either family the
left and right shooting maps on both signs of one equation
simultaneously approximate four prescribed compositions in \(C^1\)
on any compact interval of positive inputs (Lemma~\ref{lem:four}).
Simple intersections persist and give hyperbolic closed solutions.

\subsection{Small and large solutions in one equation}
To distinguish amplitudes up to constant changes of state, write
\(\|P\|\) for the largest absolute monomial coefficient in the
time variable being used. For \((A,B)\ne(0,0)\), put
\[
                s=\max\{\sqrt{\|A\|},\|B\|\}.
\]
The change \(X=sx\) replaces \(A,B\) by \(A/s^2,B/s\).
We call the pair \emph{normalized} if \(s=1\). Allowing both
coefficients to vary, we can prescribe widely separated ranges of
amplitudes even under this normalization.

\begin{theorem}\label{thm:scales}
There are absolute \(c,C>0\) such that for all sufficiently large
\(d\) and every \(0<r<R\) there is a normalized pair of degree
at most \(d\) on \([0,1]\) with, on each sign,
\begin{itemize}
\item at least \(2d-C\sqrt d\) hyperbolic closed solutions satisfying
\(0<|x(t)|<r\) throughout the interval,
\item more than \(d^{c\sqrt{\log\log d}}\) hyperbolic closed solutions
with \(|x(0)|>R\).
\end{itemize}
\end{theorem}

The first count comes from the rank of a system of polynomial
moments. For the second, we approach a limiting reciprocal graph
with many zeros. At each zero the flow passes near a saddle.
The ratios of its eigenvalues and the distances between consecutive
separatrices allow us to realize compositions of powers and
translations. The two sets of conditions can be imposed together.

\subsection{Cubic coefficients}
Huang, Tian and Zhao prove \(\HP(2)=3\)
\cite[Theorems~1 and~3]{HTZ1}. Theorems~\ref{thm:upper}
and~\ref{thm:cubic}, together with the reflection \(x\mapsto-x\)
which replaces \(B\) by \(-B\), give
\[
 8\le H_+(3)\le\Hil(4)-1,\qquad
 9\le\HP(3)\le\min\big\{\Hil(5),\,2\Hil(4)-1\big\}.
\]
We also give a sharp estimate near the origin, uniform in both
coefficients. For this purpose use \([-1,1]\), let \(T\) denote
the return on this interval, and put
\begin{equation}\label{eq:deflated}
              D(r)=\frac{T(r)-r}{r^2}
\end{equation}
with analytic continuation through \(r=0\). The factor \(r^2\)
is common to all displacements.

\begin{theorem}\label{thm:cubic}
For each \(0\le k\le8\) there are two polynomials of degree
three with rational coefficients for which the full domain has
exactly nine isolated real closed solutions. Besides zero there
are \(k\) positive and \(8-k\) negative solutions, all hyperbolic.
More generally, \(\HP(d)\ge4d-3\) for
\(3\le d\le12\).

For normalized noncenters of degree at most three on \([-1,1]\),
there is a common \(\rho>0\) such that \(D\) has at most eight
zeros in \(|r|\le\rho\), even over \(\mathbb C\) with multiplicities.
Every sign distribution of eight simple nonzero real zeros can
occur arbitrarily close to zero. The sharp multiplicity bound for
a nonzero real zero in a sufficiently small common disc is seven.
If at least seven zeros of \(D\) lie in this disc, then \(D\)
has at most eight zeros in the union of the disc and the entire
real return interval, still counted with multiplicity.
\end{theorem}

The order of the isolated origin in the \emph{undivided}
displacement is at most eight. An example of order eight with
\(\deg B\le2,\deg A\le3\) was already known
\cite[Theorem~1.1(2)]{Alwash}. To bound zeros uniformly near a
center we must also account for simultaneous vanishing of all
return coefficients, a distinction fundamental in the study of
Abel center equations and cyclicity \cite[\S\S1,3]{BPY},
\cite[Theorem~2 and Corollary~4]{BB}. We divide the displacement
in coordinates adapted to the center set. For normalized noncenters with
seven zeros of \(D\) tending to zero, \(B\to0\). Up to scaling
and reflection, every limiting \(A\) has the same quartic
primitive vanishing at both ends. Its level sets exclude extra
real roots even at a limiting pole. A cubic relation characterizes
the limits of eight small real roots divided by their largest
absolute value (Theorem~\ref{thm:cluster}).

Fix \(g\ne0\) of degree at most three. For normalized cubic
noncenters with \(A\in\R g\), at most six real zeros of \(D\)
lie near zero, counted with multiplicity and including the origin
if present. Six occur for \(g(t)=1-5t-3t^2+11t^3\).
For \(B\in\R g\) the same bound holds unless \(g\) is proportional
to \(12t/7-4t^3\). In this direction \(D(0)=0\) and the sharp
bound for nonzero real zeros is seven. The radius may depend
on \(g\) (Proposition~\ref{prop:fixed}).

We now allow both coefficients to vary near one of the limiting
centers. For \(B=0\) every nonzero solution satisfies
\((x^{-2})'=-2A\). The cubic in the next theorem has a primitive
vanishing at both endpoints,
\[
                -\tfrac14(1-t^2)(11t^2-4t+1).
\]
Hence this cubic paired with zero gives a center. Near it we can
count on the entire real return interval without assuming that
seven zeros are small.

\begin{theorem}\label{thm:neighborhood}
For every \(r_0>0\) there is an open neighborhood of
\[
                   A=1-5t-3t^2+11t^3,\qquad B=0
\]
in the space of real polynomial pairs of degree at most three on
\([-1,1]\) with the following property. For each noncenter in
the neighborhood, the number of real zeros of \(D\) on the
entire return interval, with multiplicities, is at most four
or belongs to \(\{6,8\}\). In the latter case all real zeros
lie in \(|r|<r_0\). Four simple zeros outside this interval
are attainable.

The possible pairs of numbers of distinct positive and negative
isolated closed solutions in this neighborhood are exactly
\[
              (i,j)\in\mathbb Z_{\ge0}^2,\qquad i+j\le8.
\]
Every pair is attained arbitrarily near the center by rational
cubic coefficients, with all nonzero closed solutions hyperbolic.
The sharp maximum including the isolated origin is nine.
\end{theorem}

To prove this we shoot from both endpoints in the reciprocal
coordinate. Three integrals control the derivative of the
matching equation, including at infinite initial amplitude.
The signs of two Wronskians also restrict the last critical value,
which allows a joint count on both signs.
For each fixed direction of \(B\), Corollary~\ref{cor:globalfixed}
gives bounds from three to seven on the number of nonzero real zeros
of \(D\) on the entire return interval, counted with multiplicity.
The neighborhood may depend on the direction.
The unrestricted value of \(\HP(3)\) remains open.

\noindent\textbf{Organization.}
Section~\ref{sec:lift} proves \eqref{eq:five} and \eqref{eq:positive}.
Appendix~\ref{sec:compression}
proves \eqref{eq:compressed}.
Section~\ref{sec:growth} and Appendix~\ref{sec:twoB} give
Theorem~\ref{thm:growth}. Sections~\ref{sec:moments}
and~\ref{sec:passages} develop the two constructions combined
in Section~\ref{sec:scales} to prove Theorem~\ref{thm:scales}.
Section~\ref{sec:moments} also gives the finite-degree lower
bounds. Section~\ref{sec:local} gives the common disc for \(D\).
If it contains at least seven zeros, Section~\ref{sec:boundary}
bounds the count on its union with the real return interval.
Section~\ref{sec:cluster} determines the limiting configurations,
proves the sharp multiplicity bound and gives explicit rational
examples for all 45 pairs of sign counts. Section~\ref{sec:neighborhood}
and Appendix~\ref{sec:wronskians} prove Theorem~\ref{thm:neighborhood}.
The supplement gives two further examples on different scales.

\noindent\textbf{Conventions and notation.}
On \([a,b]\) we write \(r=x(a)\) and \(T(r)=x(b)\).
The substitution \(t=a+(b-a)u\) sends a coefficient \(f\) to
\((b-a)f(a+(b-a)u)\), preserving its degree bound and the return map.
An integral in time without limits is over the working interval.
All logarithms are natural unless the base is indicated.

%% file: suspension.tex
\section{Realizing a finite selection by nested limit cycles}\label{sec:lift}

We compare return maps on small closed intervals around finitely many
initial values. Each interval will give opposite signs of displacement
at its endpoints.

\subsection{Crossings of the return map}
The following observation allows a simultaneous perturbation at fixed
points of either parity. A \emph{bracket} for a continuous function
\(f\) is a closed interval \([a,b]\) in its domain with
\(f(a)f(b)<0\). For a return map we use its displacement.

\begin{lemma}\label{lem:cross}
Let \(h'=F(t,h)\) be real analytic near a finite selection of isolated
closed graphs on \([0,1]\). For arbitrarily small nonzero constants
\(\delta\), the equation \(h'=F(t,h)+\delta\) admits at least as many
pairwise disjoint brackets as there are selected graphs. The brackets
can be taken in any prescribed open set containing the selected
initial values. Their distribution among those values may change.
\end{lemma}

\begin{proof}
At every selected value the derivative of the endpoint with respect
to \(\delta\), at zero, is
\[
       \int_0^1\exp\!\left(\int_s^1 F_h(t,h(t))\dd t\right)\dd s>0.
\]
Choose small disjoint intervals containing the respective values in
their interiors and having no other fixed points. At a crossing the
two endpoint signs persist for both signs of \(\delta\).
At a tangency one sign of \(\delta\) gives two brackets, since
the displacement at the old fixed point has the opposite sign to the
two endpoint displacements. The two brackets can be separated by
shortening them slightly. The average of the two resulting counts
is at least the size of the selection.
\end{proof}
\subsection{A polynomial field with two turns}\label{sec:twoturns}
For each nonzero solution of \eqref{eq:abel}, the reciprocal \(v=1/x\)
satisfies \(v'=-B-A/v\). Select any finite number \(N\) of isolated
nonzero solutions. By Lemma~\ref{lem:cross}, after an arbitrarily small
constant change of \(B\) we have at least \(N\) disjoint brackets in
\(v\), with \(\mu=\int_0^1 B\dd t\ne0\). We continue to denote the
shifted polynomial by \(B\). By continuous dependence the graphs
over each bracket lie in a compact interval of one strict sign.
This interval can depend on the finite selection.

We give a common construction for \eqref{eq:five} and
\eqref{eq:positive}. For the first comparison translate to \(h=M+v\)
with \(M\) so large that all the chosen graphs lie in \(h>0\).
For the second comparison select only positive solutions, take
\(h=v\) and modify the equation slightly. With \(k=t(1-t)\)
the two equations to be realized are
\begin{equation}\label{eq:target}
 \begin{array}{ll}
 \text{both signs}& h'=-B-A/(h-M),\\
 \text{positive sign}& h'=-k^\alpha B-k^{2\alpha} A/h .
 \end{array}
\end{equation}
In the first case set \(\alpha=1\). In the second take
\(\alpha=1/l\) with \(l\) a sufficiently large integer.
Indeed as \(\alpha\downarrow0\) the second right side tends to
\(-B-A/h\) in the integral over time of the uniform \(C^1\)-norm
on compact positive \(h\)-intervals. Thus all bracket signs
persist by Gronwall's inequality up to first exit from slightly
larger intervals. We also require \(\int_0^1 k^\alpha B\ne0\),
possible since \(\mu\ne0\). Fix \(\alpha\) before proceeding.

For \(e>0\) define a height \(H\) and a polynomial \(w\) by
\begin{equation}\label{eq:lens}
          H=z^\alpha(k-z)/e,\qquad w=(1+\alpha)z-\alpha k .
\end{equation}
We use the following choices of \(V,f_0,f_1\).
\begin{equation}\label{eq:choices}
\begin{array}{c|c|c|c|c}
 & V & f_0 & f_1 & \text{time degree allowed}\\ \hline
 \text{both signs} & H-M & -B & -A & d\le2r+1\\
 \text{positive sign} & (k-z)/e & -kB & -kA & d\le2r-1
\end{array}
\end{equation}
For the second row \(H\) serves only as a coordinate.
The use of \(V\) of degree two instead of three saves one degree
in the planar field.

For \(j=0,1\) choose polynomials \(R_j,S_j\) in \(t,z\)
of total degrees at most \(r,r-1\), respectively, satisfying
\begin{equation}\label{eq:restrict}
                 k'R_j(t,k)-kS_j(t,k)=f_j(t).
\end{equation}
We can take \(S_j=-4f_j(1/2)\), since
\((f_j+kS_j)/k'\) is then a polynomial of degree at most \(2r\).
Every such polynomial is the restriction of one of degree at most
\(r\) to \(z=k\), by \(t^2=t-k\).
Our polynomial field is
\begin{equation}\label{eq:field}
       \dot t=Vw+e(VR_0+R_1),\qquad
       \dot z=Vzk'+ez(VS_0+S_1).
\end{equation}
For \(r\ge2\) its degree is at most \(r+\deg V\).

In \(0<t<1,\ 0<z<k\), every level \(eH=c\) between zero
and the maximum \(c_\alpha\) is an oval. Indeed
\[
             (t-1/2)^2=1/4-z-c z^{-\alpha}
\]
and \(z^\alpha(1/4-z)\) has a unique interior maximum at
\(z_*=\alpha/(4(1+\alpha))\), with value \(c_\alpha\).
Use \(H\) on the section \(\Sigma=\{t=1/2,\ 0<z<z_*\}\).
Figure~\ref{fig:lens} shows the two legs for \(\alpha=1\).
We orient \eqref{eq:field} by division by \(V\), which may have
different signs on different brackets.

\begin{figure}
\centering
\begin{tikzpicture}[x=10.5cm,y=4.2cm,>=Latex,font=\small]
\draw[->] (-.045,0)--(1.065,0) node[right] {\(t\)};
\draw[->] (0,0)--(0,1.1) node[above] {\(4z\)};
\draw[gray,densely dashed] plot[domain=0:1,samples=90] (\x,{2*\x*(1-\x)});
\draw[gray,thick] (.5,0)--(.5,.5);
\draw[very thick,sea,postaction={decorate},decoration={markings,
 mark=at position .62 with {\arrow{Latex}}}]
 plot[domain=0:180,samples=129,variable=\a]
 ({.5-.44*cos(\a)},{.5*(1-.7744*cos(\a)^2)+.5*sqrt(max(0,(1-.7744*cos(\a)^2)^2-.2256^2))});
\draw[very thick,rust,postaction={decorate},decoration={markings,
 mark=at position .68 with {\arrow{Latex}}}]
 plot[domain=180:0,samples=129,variable=\a]
 ({.5-.44*cos(\a)},{.5*(1-.7744*cos(\a)^2)-.5*sqrt(max(0,(1-.7744*cos(\a)^2)^2-.2256^2))});
\node at (.50,.74) {\(w>0\)};
\node at (.68,.18) {\(w<0\)};
\node[right] at (.50,.32) {\(\Sigma\)};
\node at (.72,.59) (zero) {\(w=0\)};
\draw[gray,->] (zero.south) -- (.74,.3848);
\fill (.5,.5) circle[radius=1.5pt];
\node[below] at (0,0) {\(0\)};
\node[below] at (1,0) {\(1\)};
\end{tikzpicture}
\caption{An oval \(64eH=0.2256^2\) with the orientation of
\((w,zk')\). The dashed curve separates the two legs.}\label{fig:lens}
\end{figure}
\begin{lemma}\label{lem:lift}
On each selected bracket in \(H\) the return of \eqref{eq:field}
oriented by division by \(V\) exists for all sufficiently small \(e\)
and converges uniformly to the corresponding return of
\eqref{eq:target}.
\end{lemma}

\begin{proof}
Fix one bracket and a compact interval in \(H>0\) containing the
range of its reference graphs in its interior, avoiding \(M\)
in the first case. Until first exit put
\[
           R=R_0+R_1/V,\qquad S=S_0+S_1/V.
\]
Both are bounded since \(1/V=1/(H-M)\) or \(z^\alpha/H\).
For the divided field,
\begin{equation}\label{eq:sheets}
 \begin{aligned}
 \dot t&=w+eR,\qquad \dot z=z(k'+eS),\\
 \dot w&=k'\big((1-\alpha)w+\alpha k\big)
                         +e\big((1+\alpha)zS-\alpha k'R\big),\\
 \dot H&=z^\alpha(k'R-wS).
 \end{aligned}
\end{equation}
The height constraint keeps \(0<z<k\) and
\(k\ge c_1 e^{1/(1+\alpha)}\) for some \(c_1>0\), by
\(eH\le k^{1+\alpha}\). On every fixed
\(\eta\le t\le1-\eta\), \(0<\eta<1/4\), the speed
\(|\dot t|\) is bounded away from zero for small \(e\).
On \(w<0\) we have \(z\to0,\ w\to-\alpha k\) and
\(\dd H/\dd t\to0\). On \(w>0\) we have \(z\to k,\ w\to k\),
so \eqref{eq:restrict} gives
\[
 \frac{\dd H}{\dd t}\longrightarrow
 k^{\alpha-1}\big(f_0+f_1\lim(1/V)\big),\qquad
 \lim(1/V)=\begin{cases}1/(H-M)&\text{in the first case},\\
                         k^\alpha/H&\text{in the second}.\end{cases}
\]
These are the right sides in \eqref{eq:target} with \(h=H\).
All convergences on the two legs are uniform in \(t,H\).

At the ends \(t\le\eta\) and \(t\ge1-\eta\) use
\(-\alpha k<w<k\), so that \((1-\alpha)w+\alpha k\ge\alpha^2 k\).
Since \(e=o(k)\), \(\dot w\) has the sign of \(k'\)
and \(|\dot w|\ge\alpha^2 k/3\) for small \(e\).
Consequently a visit to either strip takes finite time.
The orbit cannot reach the outer edge, and at the inner edge
the sign of \(\dot t\) is that of \(w\). Thus it returns on the
other leg unless there is an earlier exit in height.
As \(|\dot H|\le Ck^\alpha\), the total height variation during
a visit is bounded by
\[
      C_\alpha\int_{-\eta}^{\eta}|w|^{\alpha-1}\dd w
                      =O_\alpha(\eta^\alpha),
\]
using \(k^{\alpha-1}\le |w|^{\alpha-1}\) away from \(w=0\).

From \(\Sigma\) the lower leg travels left with height variation
\(o_e(1)\) up to \(t=\eta\) at fixed \(\eta\). After the turn
the difference from the reference height at \(\eta\) is
\(O_\alpha(\eta^\alpha)+o_e(1)\) since the reference derivative
is bounded. The same estimate holds along the upper leg up
to \(1-\eta\) by Gronwall's inequality with a fixed Lipschitz bound
for \eqref{eq:target}. The second turn and final lower leg give
this estimate relative to the terminal reference value.
The estimates apply also up to first exit, comparing with the
endpoint heights in the strips. Taking first \(\eta\) and then
\(e\) small excludes exit by the fixed height margin.
\end{proof}

\subsection{Additional crossings at large heights}
The reciprocal coordinate omitted zero. We obtain \(r-1\)
additional crossings by varying \(R_0,S_0\) while keeping the
combination \(k'R_0(t,k)-kS_0(t,k)\) in \eqref{eq:restrict} fixed.

Start at \(H=c/e\) with \(0<c<c_\alpha\).
Uniformly on compact subintervals of these \(c\)'s, the
displacement in \(H\) tends to
\begin{equation}\label{eq:area}
      I(c)=\oint_{z^\alpha(k-z)=c}
           \big(z^{\alpha-1}R_0\dd z-z^\alpha S_0\dd t\big)
\end{equation}
on the clockwise oval, oriented by \((w,zk')\).
Indeed \(1/V=O(e)\) near these ovals, so \eqref{eq:sheets}
converges regularly to \((\dot t,\dot z)=(w,zk')\), and
integrating \(\dot H\) to the transverse return gives
\eqref{eq:area}. The regions
\[
       \Omega_c=\{0<t<1,\ 0<z<k,\ z^\alpha(k-z)>c\}
\]
increase to \(0<t<1,\ 0<z<k\) as \(c\downarrow0\).
The area density from Green's theorem is integrable at \(z=0\)
since \(\alpha>0\). To evaluate the limit one may truncate the
limiting region at \(z=\epsilon\), where the horizontal segment
contributes \(O(\epsilon^\alpha)\). Integration on the upper
boundary and \eqref{eq:restrict} now give
\[
          I(0+)=\int_0^1 k^{\alpha-1} f_0(t)\dd t .
\]
This is \(-\mu\) in the first case and \(-\int_0^1k^\alpha B\)
in the second, both nonzero.

For \(1\le j<r\), adding a multiple of
\[
                 (t z^j,\ (2z-t)z^{j-1})
\]
to \((R_0,S_0)\) preserves \eqref{eq:restrict}, since
\(k't=2k-t\). The changes in \(I\) per unit multiple are
linearly independent. Indeed, the area integrand before accounting
for orientation is
\[
 \partial_t(tz^{j+\alpha-1})+
 \partial_z\big((2z-t)z^{j+\alpha-1}\big)
 =z^{\alpha-1}\big((2j+2\alpha+1)z^j-(j+\alpha-1)t z^{j-1}\big).
\]
We can replace \(t\) by \(1/2\) in this integral by reflection.
The polynomials multiplying \(z^{\alpha-1}\) then have distinct
degrees.

To conclude independence we show that for any polynomial \(F\)
the following function of \(c\) determines \(F\). We use
\(a_+=\max(a,0)\).
\begin{equation}\label{eq:abelarea}
 \iint_{\Omega_c}z^{\alpha-1}F(z)\dd t\dd z
 =2\int_0^{1/4}\sqrt{\big(z^\alpha(1/4-z)-c\big)_+}\,
                          z^{\alpha/2-1}F(z)\dd z .
\end{equation}
If this vanishes identically, integrate against
\(\dd c/\sqrt{c-a}\) from \(a>0\) to \(c_\alpha\).
The beta integral gives \(\int(y-a)_+\dd\nu(y)=0\), with
\(\nu\) the image of \(z^{\alpha/2-1}F(z)\dd z\) under
\(y=z^\alpha(1/4-z)\). Differentiating twice on the open interval
gives \(\nu=0\) there. For nonzero \(F\), the two inverse
branches cannot cancel near \(y=0\). The contribution to the density
from \(z\to0\) is asymptotic to a nonzero multiple of
\(y^{\operatorname{ord}_0(F)/\alpha-1/2}\), by division by
\(|\dd y/\dd z|\). The contribution from \(z\to1/4\) has
integer order. Since \(1/\alpha\) is an integer, the orders
are different. This proves the claim.

Choose \(r-1\) increasing points in \((0,c_\alpha)\) with
nonsingular evaluation matrix for the changes in \(I\).
Otherwise their evaluation vectors would span a proper subspace.
Prescribe alternating signs of \(I\) at these points, starting
opposite to \(I(0+)\). At a still smaller positive point the
sign is that of \(I(0+)\). Fix the resulting coefficients before
taking \(e\) small. The actual displacements then give \(r-1\)
disjoint brackets, after slight shortening, in addition to the
bounded ones.

\subsection{Isolation and the degree comparisons}\label{sec:isolating}
We explain why these brackets count different geometric orbits
in the plane.

\begin{proof}[Proof of \eqref{eq:five} and \eqref{eq:positive}]
On each bracket the return is analytic by transversality and
has opposite displacement signs at the ends. It has an isolated
fixed point in the interior. Each circuit meets \(\Sigma\) just once.
In a sufficiently small tubular neighborhood of such a circuit
we have a strictly increasing angular coordinate modulo one turn,
by projection along short normals with the chosen orientation.
Any whole periodic orbit in that neighborhood gives a periodic
point of the local return. Since this map is increasing, the point
is fixed. This proves isolation in the plane. The circuits are
disjoint and nested, since each crosses \(t=1/2\) just twice,
on opposite sides of \(z=z_*\).

Thus \eqref{eq:field} has at least \(N+r-1\) limit cycles,
also when \(N=0\). In the first case the degree is at most
\(r+3\), and passing to reciprocals omitted at most one isolated
solution. In the second case the degree is at most \(r+2\)
and we count all selected positive solutions.
Arbitrary finite selections give both comparisons.
\end{proof}

The cycles can all be made hyperbolic at the same degree.
Replace the polynomial field \(X\) by \(X_\xi=X+\xi JX\),
where \(J(a,b)=(-b,a)\). The returns and signs persist for small
\(\xi\). With \(Y=X_\xi/V\) we have
\(\det(Y,\pp_\xi Y)=|X|^2/V^2>0\) on the circuits.
For the derivative \(Z\) in \(\xi\) of a trajectory at a fixed
initial point,
\[
 \frac{\dd}{\dd\tau}\det(Y,Z)
   =(\operatorname{div}Y)\det(Y,Z)+\det(Y,\pp_\xi Y).
\]
The determinant starts at zero and is positive at return, unchanged
by differentiation of the hitting time. The displacement therefore
has nonzero derivative in \(\xi\). Its zeros are locally graphs of
\(\xi\) over the section, so avoiding the critical values gives
simple fixed points in every bracket.

\subsection{Other polynomial equations}
The construction with \(\alpha=1\) also applies to arbitrary
polynomial dependence on the state. For
\(h'=\sum_{i=0}^m f_i(t) h^i\) of time degree at most \(d\), apply Lemma~\ref{lem:cross} directly
and translate to positive heights. Denote the new coefficients
again by \(f_i\). In \eqref{eq:sheets} with \(\alpha=1\) use
\(R=\sum_i R_i H^i,\ S=\sum_i S_i H^i\), with
\eqref{eq:restrict} for every coefficient. The convergence proof in
Lemma~\ref{lem:lift} applies on compact height intervals without a
denominator, followed by isolation as in Section~\ref{sec:isolating}. Taking
\(r=\max\{1,\lceil(d-1)/2\rceil\}\) gives the bound
\(\Hil(\max\{2,3m+r\})\) for all isolated real closed solutions.

%% file: growth.tex
\section{Many hyperbolic solutions with one coefficient fixed}\label{sec:growth}

For a lower bound as the degree grows, two intervals of opposite
sign allow us to
compare two independently chosen compositions, even if the fixed
coefficient has many other sign changes. We first explain why one
sign precludes this behavior.

\subsection{The sign condition}

If some linear combination of \(A,B\) has constant sign and is
not identically zero, there is at most one nonzero isolated closed
solution by the criterion of \'Alvarez, Gasull and Giacomini
recalled in \cite[p.~2]{HTZ1}. For a single
coefficient of one sign we can also read off the multiplier.
On any nonzero graph put \(\sigma=\sgn x\), \(v=1/x\), \(u=v^2\).
The equations
\begin{equation}\label{eq:reciprocal}
       v'=-B-A/v,\qquad u'=-2A-2\sigma B\sqrt u
\end{equation}
give two tests for uniqueness of a closed graph.

\begin{proposition}\label{prop:onesign}
If \(A\) or \(B\) is nonzero and has one weak sign on the interval,
there is at most one nonzero closed solution, and any such solution
is hyperbolic. The maximum total count for a fixed such coefficient
\(g\) and degree bound \(d\ge\deg g\) on the other one is two.
For \(g\equiv0\) the maximum is one.
\end{proposition}

\begin{proof}
If \(A\) has one sign, \(\int B=-\int A/v\) determines the only
possible sign of \(v\) and excludes both signs when \(\int B=0\).
On that branch the derivative of the return in \(v\) is
\(\exp\int A/v^2\), strictly on one side of one.
If \(B\) has one sign, use
\(\int A=-\sigma\int B\sqrt u\) and the derivative
\(\exp\int(-\sigma B/\sqrt u)\) in \(u\).
Each branch domain is an interval, so the displacement has at most
one zero there. Choosing the other coefficient to be \(-g\) gives
the solution \(x=1\), as well as the isolated origin.
With a coefficient identically zero the other equation is separable,
and a nonzero mean gives the isolated origin alone.
\end{proof}

\subsection{Two shooting problems}

Fix \(g\) as in Theorem~\ref{thm:growth}. For a polynomial \(H\ge0\) on
\([0,1]\) with \(H(0)=H(1)\) and \(N>0\), consider
\begin{equation}\label{eq:motion}
       Z'=-Ng(t)K(Z,H(t)),\qquad Z>0.
\end{equation}
We use one of two kernels throughout each construction. Direct
differentiation gives the following changes of state and resulting
coefficients in \eqref{eq:abel}.
\begin{equation}\label{eq:kernels}
\begin{array}{c|c|c|c}
 K(z,h)&x&A&B\\ \hline
 (z+h)^{-1}&\sqrt N/(Z+H)&g&-H'/\sqrt N\\[2pt]
 \sqrt{z+h^2}-h&N/(2\sqrt{Z+H^2})&-P(P'+g)&g
\end{array}
\qquad P=2H/N .
\end{equation}
In each row the change is nonsingular along a positive \(Z\)-graph,
and the same at \(t=0,1\). We can therefore count transverse matches
for \eqref{eq:motion}.

Choose a left and a right open subinterval on which \(g\) has
opposite strict signs. Fix a cut \(a\) between them. If the left sign
is negative, shoot from the two endpoints to \(a\) with the same
initial value. Otherwise shoot from \(a\) to the two endpoints
as in Figure~\ref{fig:shoot}. In either case the two shots increase in the selected subintervals.
A simple zero of the difference of the two output maps gives a
hyperbolic closed solution, as we verify for both signs in
Section~\ref{sec:bothshots}.

\begin{figure}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\foreach \x/\txt in {0/0,4.8/a,9.6/1}{
 \draw[gray] (\x,-.16)--(\x,.16) node[above,black]{\(\txt\)};
 \draw[gray] (\x,-1.42)--(\x,-1.1);}
\foreach \y in {0,-1.26}{
 \draw[gray] (0,\y)--(9.6,\y);
 \draw[very thick,sea] (1.1,\y)--(3.3,\y);
 \draw[very thick,rust] (5.8,\y)--(8.8,\y);
 \foreach \x in {1.35,2,2.95,6.2,6.85,7.55,8.35}
   \fill (\x,\y) circle[radius=1.6pt];}
\draw[->,sea] (.2,.27)--(4.43,.27) node[midway,above]{\(g<0\)};
\draw[->,rust] (9.4,.27)--(5.17,.27) node[midway,above]{\(g>0\)};
\draw[<-,sea] (.2,-.99)--(4.43,-.99) node[midway,above]{\(g>0\)};
\draw[<-,rust] (9.4,-.99)--(5.17,-.99) node[midway,above]{\(g<0\)};
\end{tikzpicture}
\caption{The arrows give the shooting directions. The signs apply
only to the thick segments, where the dots mark the nodes \(t_i\).}\label{fig:shoot}
\end{figure}

Call a polynomial \(Q\) of positive even degree, nonnegative on
\(\R\), a \emph{profile}. For such a \(Q\) and \(c>0\) let \(\Psi_{c,Q}\) be the map from \(-\infty\) to \(+\infty\) of
\begin{equation}\label{eq:elementary}
                  \frac{\dd Z}{\dd v}=cK(Z,Q(v)),\qquad Z(-\infty)=z>0 .
\end{equation}
A word is a finite list of such maps in traversal order, with the
empty list giving the identity. For the first row of \eqref{eq:kernels}
these are the words of \cite[\S6]{Many}.

The maps are increasing in the initial value and take \(z\) to a
larger finite value. To check the endpoints, set \(v=\tan\theta\),
\(q=\deg Q\), \(C=\cos\theta\), \(Q_*=C^q Q(\tan\theta)\).
In \(\theta\) the right sides, divided by \(c\), become
\[
 \frac{C^{q-2}}{Z C^q+Q_*},\qquad
 \frac{Z C^{q-2}}{\sqrt{Z C^{2q}+Q_*^2}+Q_*}.
\]
The denominators are positive up to the endpoints and bounded below
by their values for \(Z=z\). Thus the growth is at most linear
in \(Z\), and the maps are analytic. This also gives local analytic
dependence around \(c=0\), \(Q(v)=v^q\), for perturbations of degree
at most \(q\).

We approximate the two words by concentrating the motion near their nodes.

\begin{lemma}\label{lem:realization}
Let two words for the same row of \eqref{eq:kernels} have total
length \(L\ge1\) and polynomial degrees at most an even integer \(m\).
There are polynomials \(H_N\) of degree at most \(L(m+2)\), nonnegative
on \([0,1]\) and zero at both ends, for which the two shooting maps
converge to the two words in \(C^1\) on compact subintervals of \(z>0\)
as \(N\to\infty\).
\end{lemma}

\begin{proof}
Place distinct points \(t_i\) in the two intervals in traversal
order, one for each \(\Psi_{c_i,Q_i}\). Let \(\epsilon_i=1\) or \(-1\)
give the direction of traversal and put \(w_i=c_i/|g(t_i)|\).
We adapt the nonnegative weights of
\cite[\S7.2, p.~34, before (7.10)]{Many}. Each weight equals one at
its own node and vanishes to high even order at the others. Here
we use time as the interpolation variable and \(t(1-t)\) to obtain
the endpoint zeros. Set
\begin{equation}\label{eq:HN}
 H_N(t)=\sum_{i=1}^L
 \frac{t(1-t)}{t_i(1-t_i)}
 \prod_{j\ne i}\left(\frac{t-t_j}{t_i-t_j}\right)^{m+2}
 Q_i\left(\frac{\epsilon_i N(t-t_i)}{w_i}\right).
\end{equation}
On \([0,1]\) all terms are nonnegative. The degree is at most
\(2+(L-1)(m+2)+m=L(m+2)\).
In \(t=t_i+\epsilon_i w_i v/N\), the \(i\)-th term tends to
\(Q_i(v)\) locally uniformly, and the others are \(O(N^{-2})\) there.
The scalar factor in \eqref{eq:motion} in this variable tends to
\(-\epsilon_i w_i g(t_i)=c_i\).

On a sufficiently small fixed neighborhood of \(t_i\) the factor
multiplying \(Q_i\) is bounded below by a positive constant. Hence
\[
  (1+H_N)^{-1}\le \frac{C_i}{1+v^2}
\]
throughout that neighborhood. Outside the disjoint neighborhoods,
a single summand gives \(H_N\ge c_*N^2t(1-t)\) for \(N\) large
and some \(c_*>0\). In particular
\[
             N\int_{\rm outside}\frac{\dd t}{1+H_N(t)}
                         =O(N^{-1}\log N).
\]
On a compact positive \(Z\)-interval both kernels and their first two
\(Z\)-derivatives are bounded by a constant times \((1+H_N)^{-1}\).
On each expanding \(v\)-interval extend the right side by zero
outside. Dominated convergence now gives convergence in the integral
of the uniform \(C^1\)-norm in \(Z\). On every intervening interval
the same norm has integral tending to zero.

The limiting trajectories from a compact set of initial values
lie in a compact subinterval of \(Z>0\). Enlarge it slightly.
Gronwall's inequality up to first exit gives uniform convergence on
each successive interval, so that no exit occurs. The variational
equation and the integrable bound for the second derivatives give
convergence of the derivatives in the initial value. This proves the
claim also when one word is empty.
\end{proof}
\subsection{Short compositions with many intersections}

We specify the arithmetic input of \cite[Lemma~2.1]{Many}. A formula
starts with real scalar multiples of monomials in \(X\), including
constants and zero. At level \(i\) we take a linear combination of
\(k_i\) products, each of \(r_i\) entries of the preceding level.
Write \(S=\prod k_i\), \(R=\prod r_i\). For all sufficiently large
integers \(n\) the polynomial
\begin{equation}\label{eq:pn}
 F_n(X)=\sum_{a=0}^{2^n-1}(-1)^a4^{-a^2}X^a
\end{equation}
has such a formula with
\begin{equation}\label{eq:complexity}
       \log S=O(n/\sqrt{\log n}),\qquad R\le n^{1/4},
\end{equation}
where every \(r_i\) is a power of two and all initial exponents
are less than \(2^n\). At \(X=16^j\), \(0\le j<2^n\), the \(j\)-th
term dominates since \(2\sum_{k\ge1}4^{-k^2}<1\). Thus \(F_n\)
has \(2^n-1\) distinct simple positive roots.

We need the same degree and length estimates for each row of
\eqref{eq:kernels}. The next argument extends the construction of
\cite[Lemmas~6.1--6.2 and \S6.3]{Many} to the second kernel.
We give the common calculation to specify how the change of exponents
affects the multiplication of functions.

\begin{lemma}\label{lem:words}
For either kernel and every sufficiently large integer \(n\) there
are two words whose difference has at least \(2^n-1\) distinct
simple positive zeros. Their maximum length \(J\) and maximum
profile degree \(m\) satisfy
\[
                         \log(Jm)=O(n/\sqrt{\log n}).
\]
\end{lemma}

\begin{proof}
We encode real powers by elementary motions, then build the monomials
of \eqref{eq:pn} and evaluate the formula by compositions.

\noindent\textbf{Step 1. Elementary powers.}
Use a small parameter \(u>0\). A pair of words \((U,V)\) represents
\(f\) at order \(p\) if both maps are analytic at \(u=0\), both
equal the identity there, and
\[
                     U(z)-V(z)=u^p f(z)+O(u^{p+1})
\]
locally analytically for \(z>0\). Take \(q\ge2\) even and \(1\le j<q\)
odd. In \eqref{eq:elementary} use \(c=\lambda u\), with
\(Q_0=v^q\) and \(Q_u=v^q+u v^{j-1}\), respectively.
The difference of the first map and the second at order two is
\[
      \lambda\int_\R v^{j-1}(-\pp_h K)(z,v^q)\dd v.
\]
Indeed the initial variations in \(Z\) agree, leaving just the
derivative in the second argument of \(K\). For the first kernel the derivative
with its minus sign is \((z+v^q)^{-2}\). For the second it is
\(1-v^q/\sqrt{z+v^{2q}}\). Both integrals converge and are positive.
Scaling \(v\) by \(z^{1/q}\) or \(z^{1/(2q)}\) and choosing \(\lambda>0\)
gives
\begin{equation}\label{eq:powers}
 Y_e(z)=z^{1+e},\qquad e=b+\kappa j/q,\qquad
 (b,\kappa)=(-3,1)\ \text{or}\ (-1,1/2)
\end{equation}
at order two. Within either row, a sum of two or more such indices
is strictly smaller than every single index.

\noindent\textbf{Step 2. Operations on pairs.}
Pairs at a common order add by concatenation. A real factor is
obtained by a positive rescaling of \(u\) and, if necessary,
interchanging the two words. The zero function uses two empty
words. If two pairs represent \(f,g\) at orders \(p\ge s\), with
respective maximum lengths \(l_1,l_2\), the bracket
\([f,g]=fg'-gf'\) has a pair at order \(p+s\) of length at most
\(2^{s+1}(l_1+l_2)\).

For clarity, the operator identity behind this assertion
\cite[Lemma~6.2]{Many} uses no special property of the first kernel.
Write the substitution operator \(\varphi\mapsto\varphi\circ U\)
also as \(U\), so concatenation is operator multiplication in the
listed order. For the two pairs \((U,V),(A,B)\) we have
\(U-V=u^p f\pp_z+O(u^{p+1})\), \(A-B=u^s g\pp_z+O(u^{s+1})\).
Starting with \(UB,VB\), replace two lists \(D,E\) by \(DE,ED\)
a total of \(s+1\) times. Each replacement raises the difference
order by at least one, since
\[
              DE-ED=(D-E)(E-\id)-(E-\id)(D-E).
\]
The result \(UBX,VBY\) agrees through order \(p+s\). Thus
\(X-Y=-u^p f\pp_z+O(u^{p+1})\).
Changing the first \(B\) in each displayed prefix to \(A\) adds
\[
              (U-V)(A-B)X+V(A-B)(X-Y)
\]
to the difference. The coefficient of \(u^{p+s}\) is
\([f,g]\pp_z\), as required. The length bound counts the doublings.

\noindent\textbf{Step 3. Monomials.}
Put \(h=\lceil\sqrt n\rceil\), \(L_*=3h+4\),
\(p_i=2(h!)(2^{\lceil n/h\rceil}+i)+1\) for \(1\le i\le h\),
and \(\Pi=\prod_i p_i>2^n\). The \(p_i\) are odd and pairwise
coprime, since every prime divisor of \(p_i-p_j\) divides \(2(h!)\).
For \(0\le a<2^n\) choose \(0\le a_i<p_i\) with
\(a_i(\Pi/p_i)\equiv a\bmod p_i\). Then
\[
             \sum_i a_i/p_i=a/\Pi+\omega,\qquad
               \omega\in\{0,\ldots,h-1\}.
\]
For each \(\nu=-1,0,1\) form \(L_*\) fractions by taking the
\(h\) numbers \((2a_i+1)/(2p_i)\) and \(h+2\) pairs of \(1/4\)'s.
Replace \(h+1-\omega+\nu\) pairs by pairs of \(3/4\)'s.
Their sum is
\[
 a/\Pi+\nu+D_*,\qquad
 D_*=\sum_i 1/(2p_i)+(h+2)/2+h+1 .
\]
These are admissible fractions in \eqref{eq:powers}.
Since \([Y_e,Y_f]=(f-e)Y_{e+f}\), successive brackets give
\(Y_{\beta+\kappa(\nu+a/\Pi)}\), with
\(\beta=bL_*+\kappa D_*\), at order \(2L_*\).
Start with the fractions over \(2p_1\) and \(4\). Equality would
give \(2(2a_1+1)\in\{p_1,3p_1\}\), impossible since \(p_1\) is odd.
All later coefficients are nonzero by \eqref{eq:powers}. Rescale the resulting
nonzero factor. Each step uses \(s=2\), so the maximum length is
at most \(16^{L_*}\) and \(m\le2p_h\).

\noindent\textbf{Step 4. Products and sums.}
Balance each product in the formula as a binary tree.
For an expression \(F\) of product size \(P\) (initially \(1\),
doubled at each binary product, unchanged at sums), represent
the three functions
\begin{equation}\label{eq:triple}
           z^{1+P\beta+\kappa\nu}F(z^{\kappa/\Pi}),
             \qquad \nu=-1,0,1,
\end{equation}
at order \(2L_*P\). Step 3 handles the leaves. For two expressions
of the same size let \(f,g\) be their functions at \(\nu=0\).
We use
\begin{equation*}\tag{3.9a}\label{eq:product}
 [z^i f,z^j g]-[z^j f,z^i g]=2(j-i)z^{i+j-1}fg .
\end{equation*}
Choosing \((i,j)=(-\kappa,0),(-\kappa,\kappa),(0,\kappa)\)
gives \eqref{eq:triple} for the product after rescaling.
At input order \(s=2L_*P\), each product increases the length by
a factor at most \(2^{s+3}\), and sums at level \(i\) cost at most
\(k_i\). Summing the exponents over \(P=1,2,4,\ldots,R/2\) gives
\[
          \log J\le\log S+O(Rh),\qquad
          \log m=O(n/h+h\log(2h)).
\]
These imply the asserted bound by \eqref{eq:complexity}. For the
final function with \(\nu=0\) in \eqref{eq:triple} the \(2^n-1\) roots of
\(F_n\) give simple positive zeros. Fix disjoint small compact
intervals about these zeros. Dividing the difference by its leading
power of \(u\) gives \(C^1\) convergence there, so the zeros persist
for one common sufficiently small \(u>0\).
\end{proof}

\subsection{Simultaneous approximation on both signs}\label{sec:bothshots}

Lemma~\ref{lem:realization} treats the positive branch. We now
prescribe a left and a right word independently on each branch
\(\sigma=\pm1\). In Figure~\ref{fig:shoot} read the signs of
\(g\) for the first kernel in \eqref{eq:kernels} and of
\(\sigma g\) for the second. The direction of time at a used
node \(t_i\) on branch \(\sigma_i\) is
\[
 \epsilon_i=
 \begin{cases}
   -\sgn g(t_i) & (A=g),\\
   -\sigma_i\sgn g(t_i) & (B=g).
 \end{cases}
\]
In particular, for \(A=g\) both branches use the same arrows.

\begin{lemma}\label{lem:four}
Let the four words for a common kernel \(K_1(z,y)=1/(z+y)\) or
\(K_2(z,y)=\sqrt{z+y^2}-y\) have total length \(L\ge1\) and maximum
profile degree at most an even integer \(q\).
On any compact positive interval of inputs the four shooting maps
of a single equation \eqref{eq:abel} can approximate the words
arbitrarily closely in \(C^1\), in nonsingular coordinates \(Z\)
agreeing at the two endpoints. The variable coefficient has degree
\(O_g(Lq)\). For \(K_1\) we can take \(A=g\), \(\int B=0\).
For \(K_2\) we can take \(B=g\), \(A=-P(P'+g)\) with \(P\) a
polynomial positive on \([0,1]\), \(P(0)=P(1)\), and \(1/x>P\)
on the positive shots.
\end{lemma}

\begin{proof}
For \(K_2\) we use two scales in the squared reciprocal equation.
The factor \(\sigma\) in \eqref{eq:reciprocal} persists on subtracting
a reference solution on the same branch, as in \eqref{eq:around}.
Appendix~\ref{sec:twoB} gives this construction.

For \(K_1\) we work on \([-1,1]\). If \(g_0\) is the prescribed
coefficient on \([0,1]\), write \(g(t)=g_0((t+1)/2)/2\).
Fix the two sign intervals and the cut in terms of \(g\) alone.
We seek polynomials \(H_\sigma\) with constant sum, both
nonnegative on \([-1,1]\). Put \(r=2q+2,\ b=r+2\) and take
\[
 H_\sigma=N^r(1+\sigma S)+\sigma J_N,\qquad
 B=-H_+'/\sqrt N,\qquad v=1/x=\sigma(Z+H_\sigma)/\sqrt N ,
\]
where \(S,J_N\) vanish at both endpoints. Since
\(H_\sigma'=\sigma H_+'\), substitution in \eqref{eq:reciprocal}
gives
\[
 \frac{\sigma Z'+H_+'}{\sqrt N}
     =\frac{H_+'}{\sqrt N}-\frac{\sigma\sqrt N\,g}{Z+H_\sigma},
 \qquad
 Z'=-\frac{Ng}{Z+H_\sigma}
\]
on both branches. We have \(\int B=0\) and
\(H_\sigma(-1)=H_\sigma(1)=N^r\). Wherever \(Z>0\) and
\(H_\sigma\ge0\), the graph is finite and
\(\pp_Z x=-\sigma\sqrt N/(Z+H_\sigma)^2\ne0\).

We place the motions on \(x>0\) near minima of \(S\) and
those on \(x<0\) near maxima.
We follow the Li\'enard construction of
\cite[Appendix~A.1, pp.~45--46]{Many}, composing a normalized
primitive with a Chebyshev polynomial to raise the order of
alternating contacts with \(\pm1\). Here a linear argument
\(\omega t\) replaces the argument concentrated near \(3/4\).
Let
\begin{equation}\label{eq:cheb}
 \Phi(v)=\frac{\int_0^v (1-s^2)^{b/2-1}\dd s}
                  {\int_0^1 (1-s^2)^{b/2-1}\dd s},\qquad
 S(t)=\Phi(T_p(\omega t)),\qquad \omega=\cos\frac{\pi}{2p},
\end{equation}
where \(p\ge2\) is an integer and \(T_p(\cos v)=\cos(pv)\).
Then \(S(\pm1)=0\) and \(|S|\le1\). The interior extrema of
\(T_p\) are quadratic, and \(1\mp\Phi\) vanishes to order
\(b/2\) at \(\pm1\). Thus all zeros of \(1+\sigma S\)
in \([-1,1]\) have order \(b\) and occur precisely at
\(t=\cos(j\pi/p)/\omega\) for \(1\le j<p\) with
\((-1)^j=-\sigma\). Each sign interval contains a closed
subinterval of positive length whose image under
\(t\mapsto\arccos(\omega t)\) has length bounded below as
\(p\to\infty\). The spacing \(2\pi/p\) for each parity therefore
supplies enough contacts with \(p=O_g(L)\).

At every contact \(t_i\) put \(\sigma_i=-S(t_i)\). On each side
of \(a\) assign the successive maps of the word on branch
\(\sigma\) to contacts of type \(\sigma_i=\sigma\) in the selected
interval. The order is that of increasing \(t_i\) when \(g<0\)
and decreasing \(t_i\) when \(g>0\). The two types alternate,
so the choices for the two branches are independent.

As in \cite[Appendix~A.3, pp.~48--49]{Many}, we prescribe profiles
at the selected contacts and suppress the rest by Hermite
interpolation. The odd correction there preserves the even part
of the Li\'enard polynomial. Here we need two heights with
constant sum. At a used contact put
\[
 w_i=\frac{c_i}{|g(t_i)|},\qquad
 s=\frac{\epsilon_i N(t-t_i)}{w_i},\qquad D_i(t)=Q_i(s).
\]
At every unused contact put \(D_i(t)=N^q\).
In addition to \(J_N(\pm1)=0\) impose
\[
 \sigma_i J_N(t)\equiv D_i(t)\pmod{(t-t_i)^b}.
\]
At a used contact the coefficient of \((t-t_i)^j\) for \(j<b\)
is therefore \((\epsilon_i N/w_i)^j[s^j]Q_i\) in \(\sigma_i J_N\).
The factor \(\epsilon_i^j\) matters since profiles need not be even.
The unique interpolant of degree at most \(b(p-1)+1\) has
coefficients \(O(N^q)\) by linearity at fixed nodes.
Since \(\deg S=p(b-1)\), we have \(\deg B=O_g(Lq)\).

Take disjoint fixed neighborhoods of the contacts, small enough
that each used neighborhood lies in its selected interval.
Near each contact, used or unused, we have
\[
 H_{\sigma_i}(t)=D_i(t)+E_i(t),\qquad
 c N^r |t-t_i|^b\le E_i(t)\le C N^r |t-t_i|^b
\]
for large \(N\), with \(c,C>0\). Indeed \(1+\sigma_i S\) has
a positive leading coefficient at order \(b\), and the interpolation
error is \(O(N^q|t-t_i|^b)\) with \(q<r\).
Outside the neighborhoods of its own type, including near
contacts of the opposite type, \(H_\sigma\ge c' N^r\) for some \(c'>0\).
Thus \(H_\pm\ge0\) on \([-1,1]\).

At a used contact \(s\) increases along the shot and
\(E_i=O(N^{r-b})\) on bounded \(s\)-intervals. Hence
\[
 \frac{\dd Z}{\dd s}
   =\frac{-\epsilon_i w_i g(t)}{Z+H_{\sigma_i}(t)}
   \longrightarrow \frac{c_i}{Z+Q_i(s)} .
\]
On compact positive \(Z\)-intervals the right side before passage
to the limit and its first two \(Z\)-derivatives are bounded by
\(C_i/(1+s^2)\), since \(H_{\sigma_i}\ge Q_i(s)\).
In the time variable the corresponding bounds have integrals
\(O(N^{1-q})\) on unused neighborhoods of the same type and
\(O(N^{1-r})\) off all neighborhoods of that type.
Both bounds tend to zero since \(q\ge2\).

Extend each rescaled field by zero outside its \(s\)-interval.
By dominated convergence the integral over \(\R\) of the
\(C^1\) norm in \(Z\) of the error tends to zero.
The limiting paths for all four words lie in a
common compact subinterval of \(Z>0\). On a slightly larger
interval we apply Gronwall's inequality up to first exit and
the variational equation as in Lemma~\ref{lem:realization}.
All shots therefore exist on their full half intervals for
large \(N\), and the four maps converge simultaneously in \(C^1\),
with the identity as limit for an empty word.
\end{proof}

To relate a match to the full return, fix either branch and
write \(F,G\) for its left and right shooting maps in \(Z\).
Both derivatives are positive by the scalar variational equation.
The two shots use the same coordinate at the cut, and the endpoint
coordinates agree. Thus for inward shots with common endpoint input
\(z\), the two halves join exactly when \(F(z)=G(z)\).
For outward shots with common cut input \(z\), the halves already
join and equality of the outputs is exactly closure.
At such a match the forward return in the endpoint coordinate
is locally
\[
 \begin{array}{c|c|c|c}
 &\text{initial value}&\text{return map}&\text{multiplier}\\ \hline
 \text{inward}& z & G^{-1}\circ F & F'(z)/G'(z)\\
 \text{outward}& F(z) & G\circ F^{-1} & G'(z)/F'(z).
 \end{array}
\]
Indeed, by uniqueness the half traversed backward has the
inverse map in forward time. The change back to \(x\) preserves
the multiplier since its endpoint derivatives agree and are nonzero.
Consequently distinct simple zeros of \(F-G\) give distinct
hyperbolic closed solutions.

\begin{proof}[Proof of Theorem~\ref{thm:growth}]
For each kernel we prescribe the pair of words of Lemma~\ref{lem:words}
on each sign in Lemma~\ref{lem:four}. Choose one compact positive
input interval containing disjoint brackets for the simple zeros
of the difference of the two words. A sufficiently close \(C^1\) approximation
preserves a simple intersection in every bracket on both signs.
Thus one equation in each family has at least \(2^n-1\) hyperbolic
closed solutions per sign. The return is therefore
not the identity, so the origin is isolated by analyticity.

When \(B=g\) the additional solution \(x=1/P\) lies above the
selected positive graphs. Its return derivative in \(v\) is
\(\exp(-\int g/P)\), by \eqref{eq:reciprocal} and \(P(0)=P(1)\).
If needed, a small variation of \(P\) in the direction \(t(1-t)g\)
gives a nonzero integral, since its derivative is
\(-\int t(1-t)g^2/P^2<0\). This preserves positivity, endpoint
equality, hyperbolicity of the selected graphs and strict ordering.

The degree cost is \(O_g(Jm)\) in the notation of Lemma~\ref{lem:words}.
For \(d\) sufficiently large in terms of \(g\), take
\(n=\lfloor c_0\log d\sqrt{\log\log d}\rfloor\) with a sufficiently
small absolute \(c_0>0\). Since \(\log n/\log\log d\to1\), the
degree bound is at most \(d\), including the last variation.
For any \(0<c<c_0\log 2\), eventually
\(2^n-1>d^{c\sqrt{\log\log d}}\).
\end{proof}

\subsection{A fixed odd coefficient at small degrees}
The asymptotic growth in Theorem~\ref{thm:growth} can start from
quite small counts. For example, after rescaling to \([-1,1]\) we
can keep \(g(t)=t\) and let the other coefficient be any cubic.
Reflection then gives sharp global bounds.

\begin{proposition}\label{prop:odd}
Let \(g\) be a nonzero odd polynomial of one weak sign on \((0,1)\).
Suppose the even part of the other coefficient has at most one
sign change there. For \(A=g\) the total count is at most three.
For \(B=g\) it is at most two. Both maxima are attained with the
other coefficient quadratic, and all isolated nonzero solutions
in these families are simple.
\end{proposition}

\begin{proof}
Write \(E(t)\) for the even part. If \(E=0\), reflection gives
a center. Otherwise shoot from 0 to \(1\) and \(-1\) using the
positive time variable \(s\). For \(A=g\), let
\(D=v_+-v_-\) be the difference of the reciprocal values at \(s,-s\).
For \(B=g\), take \(D=u_+-u_-\) in the squared reciprocal variable
on sign \(\sigma\). By \eqref{eq:reciprocal} the equations are,
respectively,
\[
 D'=\frac{g}{v_+v_-}D-2E,\qquad
 D'=\frac{-2\sigma g}{\sqrt{u_+}+\sqrt{u_-}}D-4E .
\]
In each case, with \(c(s)\) the coefficient of \(D\), equality
of the outputs is equivalent to
\[
         \int_0^1 E(s)W(s)\dd s=0,\qquad
         W(s)=\exp\int_s^1 c(t)\dd t .
\]
Two different initial values on the same branch give weights with
strictly monotone ratio. Indeed the two shots are strictly ordered in
their initial value, so the difference of their respective \(c\)'s
has one sign and is nonzero except at zeros of \(g\). For \(B=g\)
this comparison also holds across the two signs.
If \(E\) changes sign, subtracting the ratio at its change point
from the ratio everywhere shows that the two integrals cannot
both vanish. The same argument with the logarithmic derivative
of \(W\) in the initial value proves simplicity. That derivative is
strictly monotone in \(s\), by positivity of the two initial-value
derivatives and the displayed coefficients of \(D\). This proves the
bounds since the shooting coordinates are locally invertible.

For attainment let the other coefficient initially vanish and start
with a sufficiently large positive reciprocal at \(0\).
Let \(W_0\) be the resulting weight and put
\[
                 \theta=\frac{\int_0^1 s^2 W_0(s)\dd s}
                               {\int_0^1 W_0(s)\dd s}.
\]
Now take the other coefficient to be \(\eps(t^2-\theta)\).
At \(\eps=0\) the matching difference divided by \(\eps\) has a
simple zero in the chosen initial reciprocal, by strict monotonicity
in \(s\) of the logarithmic derivative of \(W\) in that initial value. For \(A=g\) the negative
reciprocal of the same magnitude gives identical \(W_0\), so both
signs give simple zeros. The implicit function theorem proves
attainment for small nonzero \(\eps\).
\end{proof}

%% file: moments.tex
\section{Splitting zeros of polynomial moments}\label{sec:moments}

For moderate degrees we can obtain many solutions near the origin
without approximating long compositions. We perturb the center
\(A=P'\), \(B=0\), where \(P\) vanishes at both endpoints.
The two signs of the initial value then lead to the same moment
conditions.

\subsection{An interpolation argument}
Take \(B=\eps b\). With \(\sigma=\sgn x\), the variable
\(z=x^{-2}+2P\) satisfies
\begin{equation}\label{eq:radicalmotion}
          z'=-2\sigma\eps b(t)\sqrt{z-2P(t)} .
\end{equation}
For \(u=r^2>0\) small, \(z\) starts at \(1/u>\max 2P\).
At \(\eps=0\) the displacement in \(z\), divided by
\(-2\sigma\eps/\sqrt u\), extends to
\begin{equation}\label{eq:moments}
 F(u)=\int b\sqrt{1-2uP}
     =\sum_{j\ge0}\binom{1/2}{j}(-2u)^j M_j,
             \qquad M_j=\int bP^j.
\end{equation}
Every simple positive zero of \(F\) with \(1/u>\max 2P\) gives
a hyperbolic closed solution of each sign for all small nonzero \(\eps\).

We vary the polynomials analytically in real parameters, always keeping
the boundary conditions on \(P\). The rank in the following statement
refers to the differential in those parameters.

\begin{lemma}\label{lem:split}
Let \(s\ge1\). Suppose \(M_0,\ldots,M_{s-1}\) vanish with rank \(s\), and \(M_s\ne0\),
at a parameter value. Then arbitrarily close parameters give \(s\)
simple positive zeros of \(F\) arbitrarily near zero. The same holds
if \(F\equiv0\) at the given parameters and \(M_0,\ldots,M_s\)
have rank \(s+1\). In either case one obtains at least \(2s+1\)
isolated closed solutions, including zero.
\end{lemma}

\begin{proof}
In the first case, for \(\tau>0\) use the \(s\) nodes
\(\tau,2\tau,\ldots,s\tau\). Successive divided differences of \(F\)
at the initial segments of these nodes are analytic in \(\tau\)
at zero, with values the first \(s\) Taylor coefficients there.
By \eqref{eq:moments} the implicit function theorem gives parameters
tending to the base point for which the interpolating polynomial
is zero. All the nodes are zeros, and \(F^{(s)}\) stays nonzero near
zero, so they are simple.
In the second case first vary \(M_s\) to a small nonzero value while
keeping the earlier moments zero, by the rank hypothesis. Apply the
first case and then \eqref{eq:radicalmotion}. The hyperbolic solutions
exclude a center, so the origin is isolated.
\end{proof}

\subsection{An explicit lower bound at arbitrary degrees}
A simple choice with \(F\equiv0\) gives a useful count before the
asymptotic bound of Theorem~\ref{thm:growth} takes effect.

\begin{proposition}\label{prop:linear}
Let \(n=d+1\), \(2\le m\le n\) and \(k=\lfloor n/m\rfloor\).
Put \(s=n+(k-1)m-2k\). Then \(\HP(d)\ge 2s+1\).
In particular one obtains \(4d-O(\sqrt d)\) solutions by this method.
\end{proposition}

\begin{proof}
If \(s=0\), take \(A=0,\ B=1\) for an isolated origin.
For \(s>0\) set \(W=t^{m-1}(1-t)\) on \([0,1]\), \(P=W\), \(b=(W^k)'\).
All the moments vanish. Vary \(P\) and a primitive \(L\) of \(b\)
in the space \(V_n\) of polynomials of degree at most \(n\)
vanishing at both ends. For \(j\ge1\), integration by parts gives
\[
 \delta M_j=j\int W^{j-1}W' U=-\int W^j U',
         \qquad U=kW^{k-1}\delta P-\delta L .
\]
The range of \(U\) is \(V_N\), \(N=n+(k-1)m\).
Indeed \(V_n\cap W^{k-1}V_n=W^{k-1}V_{n-(k-1)m}\), so the dimensions
agree. Thus \(U'\) ranges over all mean-zero polynomials of degree
at most \(N-1\).

For use also in Section~\ref{sec:scales} we compute the rank for
arbitrary integers \(N\ge1,m\ge2\). For \(0\le a<N\) the beta integral
gives
\begin{equation}\label{eq:beta}
  \frac{\int_0^1 t^aW^j\dd t}{\int_0^1 W^j\dd t}
       =\prod_{i=1}^a\frac{(m-1)j+i}{mj+i+1},\qquad j\ge0 .
\end{equation}
As rational functions of \(j\), these span all quotients with a common
denominator of degree \(l=N-1-\lfloor N/m\rfloor\) and numerator
degree at most \(l\).
In fact if \(m\mid i+1\), the associated denominator cancels with
the numerator at index \((m-1)(i+1)/m\le i\). Every other index
introduces a new simple pole. Together with the constant this
gives dimension \(l+1\). Thus integration against \(W^j\) on
polynomials of degree at most \(N-1\) gives independent functionals
for any \(l+1\) distinct nonnegative exponents.

Returning to \(N=n+(k-1)m\), we have \(l=N-2k=s\).
The mean-zero restriction
is vanishing at \(j=0\), so evaluation at \(1,\ldots,s\) has rank
\(s\). An additive constant in \(b\) supplies \(M_0\).
Now apply Lemma~\ref{lem:split}. Taking \(m\) of order \(\sqrt n\)
gives the stated estimate.
\end{proof}

\subsection{Four vanishing moments in degree three}
For \(d=3\) we seek \(s=4\) in Lemma~\ref{lem:split} to obtain
nine solutions. Here and in the next subsection we use \([-1,1]\).
Consider the four-parameter family
\begin{equation}\label{eq:cubicfamily}
 \begin{aligned}
 P(t)&=(1-t^2)\big(t+p+R(t^2-k)\big),\\
 b(t)&=2(1+k)t-4t^3+\beta.
 \end{aligned}
\end{equation}
At
\begin{equation}\label{eq:point}
     (\beta,k,R,p)=(0,-1/7,-11/4,1/7)
\end{equation}
the first four moments vanish and
\[
 M_4=-\frac{131072}{101846745},\qquad
 \det\frac{\pp(M_0,M_1,M_2,M_3)}{\pp(\beta,k,R,p)}
                  =-\frac{16777216}{38239826625}.
\]
These values follow by expanding \eqref{eq:moments} and integrating
\(t^{2i}\) as \(2/(2i+1)\), with odd powers integrating to zero.
Lemma~\ref{lem:split} gives eight hyperbolic nonzero solutions
and the isolated origin. The coefficient norm used to normalize the
equation stays bounded and bounded away from zero, since \(P'\)
tends to a nonzero polynomial. Thus the eight nonzero solutions
can be arbitrarily small also after normalization.

\subsection{Rational certificates for degrees four through twelve}\label{sec:seed}

To reach \(s=2d-2\) in these degrees we exhibit regular zeros of
the first \(s\) moments by a contraction test starting from the
integer data in Table~\ref{tab:cert}.

For \(0\le l<d\) let \(V_l=T_{l+2}-T_l\), where
\(T_l(\cos\theta)=\cos(l\theta)\). Use
\[
              P=\sum_l a_l V_l,\qquad L=\sum_l b_l V_l,\qquad
              b=L'+\beta .
\]
Fix \(a_i=b_j=1,\ b_i=0\) for the two distinct indices in the table.
The variable \(x\in\R^{2d-3}\) lists the remaining \(a_l\)'s followed
by the remaining \(b_l\)'s, in increasing index order within each group.
Set \(\beta=0\), \(F=(M_1,\ldots,M_{s-1})\), \(J=F'\).
The zeroth moment will be \(2\beta\) when \(\beta\) is restored.

\begin{table}
\caption{Starting data and bounds for the moment equations in
Section~\ref{sec:seed}.}\label{tab:cert}
\centering
\small
\newcommand{\Seed}[8]{\(#1\)&\(#2,#3\)&\(#4\)&\(#5\)&\(#6\)&\(#7\)&\raggedright #8\tabularnewline}
\begin{tabular}{@{}rccrrcp{.48\linewidth}@{}}
\(d\)&\(i,j\)&\(l\)&\(B\)&\(p\)&\(u,v,w\)&\(z\)\\
\hline
\input{seeds}
\end{tabular}
\end{table}

Let \([\,\cdot\,]_B\) round entrywise to the nearest multiple of
\(2^{-B}\), ties to an even numerator. Starting at \(2^{-16}z\),
perform \(l\) updates
\begin{equation}\label{eq:update}
                   x\longleftarrow
       [\,x-[J(x)]_B^{-1}F(x)\,]_B .
\end{equation}
Here the rounded matrix is inverted exactly. For each row, all these
inverses exist and the final \(x_0\) satisfies \(\|x_0\|_\infty\le3/2\).
Using the induced matrix norm, the three exponents in the
penultimate column give
\begin{equation}\label{eq:cert}
  \|[J(x_0)]_B^{-1}\|_\infty\le 2^u,\qquad
  \|F(x_0)\|_\infty\le 2^v,\qquad
  |M_s(x_0)|\ge2^w.
\end{equation}
For explicit reproduction, the row of \(J\) at \(M_r\) consists of
\[
         r\int L'P^{r-1}V_l,\qquad \int V_l' P^r
\]
with the fixed columns deleted. Thus \eqref{eq:update}--\eqref{eq:cert}
use only polynomial arithmetic, integration of monomials and rational
linear algebra. The accompanying files \texttt{verify/moments.py} and
\texttt{verify/reconstruct.py} check the final points and reproduce
the table, respectively.

We justify the bounds that convert this finite calculation into
existence. On the box \(\|x\|_\infty\le2\) one has \(|V_l|\le2\),
\(|V_l'|\le2(d+1)^2\), using \(|\sin(k\theta)|\le k|\sin\theta|\).
Consequently \(|P|\le4d\), \(|L'|\le4d(d+1)^2\), and
\[
                         C_d=(4d)^{2d+6}
\]
bounds both the Lipschitz constant of \(J\) and that of \(M_s\).
Indeed a row sum for a second differential is bounded by
\[
 2(2d)^2\big(4s^2(4d)^{s-2}4d(d+1)^2
                          +8s(d+1)^2(4d)^{s-1}\big)<C_d
\]
by differentiating the two kinds of columns. The same estimate
bounds the first differential of \(M_s\).

With \(\rho=2^{-p}\), \(K=[J(x_0)]_B^{-1}\), the table gives
\[
  2^u(2d\,2^{-B}+C_d\rho)<1/2,\qquad
  2^{u+v}<\rho/2,\qquad 2^w>C_d\rho .
\]
Thus \(x\mapsto x-KF(x)\) is a contraction on the closed
\(\rho\)-ball in the maximum norm about \(x_0\), mapping it into
itself. At its fixed point \(F=0\), \(J\) is invertible and
\(M_s\ne0\). Restoring \(\beta\) and applying Lemma~\ref{lem:split}
gives \(4d-3\) solutions. Together with the calculation at \eqref{eq:point} this proves
the finite range in Theorem~\ref{thm:cubic}.

%% file: seeds.tex
\Seed{4}{3}{0}{4}{165}{101}{6,-161,-5}{291, 43333, 11554, -46803, -10291}
\Seed{5}{0}{1}{5}{194}{122}{13,-186,-12}{26995, 62232, -7549, 32233, 50992, -24224, 34932}
\Seed{6}{0}{2}{5}{223}{143}{12,-206,-5}{30855, -25417, -19178, -43432, -3194, -31313, 27690, 61629, 6898}
\Seed{7}{1}{4}{5}{253}{165}{10,-239,-4}{47268, -8849, 34173, -30935, 27182, -26915, 41312, 42433, -23314, -24757, 37105}
\Seed{8}{7}{0}{6}{283}{187}{14,-269,-7}{3464, 3238, 40289, -10262, 58257, 54903, 36196, 13372, 23541, 17452, 2077, 7760, -1101}
\Seed{9}{4}{0}{6}{313}{209}{19,-300,-17}{18479, 8868, 38939, 28547, 2496, 14765, 12043, 15566, 63376, 28041, -8327, 10057, 7894, -7876, -4056}
\Seed{10}{0}{2}{6}{343}{231}{27,-323,-17}{-15539, 32190, -9637, 42382, -51656, 7570, -40707, -8252, -3358, 53607, -42284, 28814, -57230, 20768, -50424, 120, -25631}
\Seed{11}{5}{1}{6}{373}{253}{15,-345,0}{-19209, -26962, -27961, 6377, -55398, -25566, 61293, 7025, 60560, -51242, 17254, -5200, -49151, 15161, 27257, -34400, -7960, -12202, 9089}
\Seed{12}{3}{0}{7}{404}{276}{18,-380,-10}{-8555, 47060, -31685, 6301, 47837, -8264, 28830, -2994, 3868, 10371, 32551, 8256, 16327, 2337, 6049, 10023, 3994, 5665, -10084, 542, -170}

%% file: passages.tex
\section{Accumulation at both ends of a return interval}\label{sec:passages}

The perturbations in Section~\ref{sec:moments} give closed solutions
close to the origin. We now construct solutions at the other extreme,
where the limiting solution becomes infinite at one or more interior
times. Near each such time the reciprocal crosses a small neighborhood
of a saddle. We will prescribe the exponents of these passages and
the signed offsets between successive separatrices.

\subsection{The limiting graphs}
Let \(H\) be a polynomial of degree \(m\) with \(m\) simple roots
\(t_1<\dots<t_m\) in \((0,1)\) and \(|H(0)|=|H(1)|>0\).
At the center
\begin{equation}\label{eq:saddles}
                 A_*=-HH',\qquad B_*=0
\end{equation}
the first integral on a nonzero graph is \(x^{-2}-H^2\).
The return interval is \((-1/|H(0)|,1/|H(0)|)\). The two limiting
reciprocal graphs are \(\pm|H|\), as illustrated for the positive
sign in Figure~\ref{fig:passage}. Their zeros exclude them from the
count. The next result concerns arbitrarily small perturbations of
this particular center, for each fixed \(H\).

\begin{theorem}\label{thm:passage}
There are absolute constants \(c>0,m_0\) such that for every \(m\ge m_0\)
and every \(H\) as above the following holds. Given \(\zeta>0\), there
are \(A,B\) of degrees at most \(2m\) within \(\zeta\) of
\eqref{eq:saddles}, with \(A(t_i)=0\) for all \(i\), for which
each sign \(\sigma\) has more than \(m^{c\sqrt{\log\log m}}\)
hyperbolic closed solutions satisfying
\[
       \max_{0\le t\le1}\big|1/x(t)-\sigma |H(t)|\big|<\zeta,
                  \qquad \sgn x=\sigma .
\]
\end{theorem}

\begin{figure}
\centering
\begin{tikzpicture}[x=5.25cm,y=4cm,font=\small,>=Latex]
\draw[->] (-1.08,0)--(1.1,0) node[right]{\(t\)};
\draw[->] (-1.05,-.02)--(-1.05,.87) node[left]{\(u\)};
\foreach \x/\lab in {-1/{-1},-.5/{-\tfrac12},.5/{\tfrac12},1/1}{
 \draw (\x,0)--(\x,-.024) node[below]{\(\lab\)};}
\foreach \x in {-.65,.35}{
 \draw[gray] (\x,.045)--(\x,.43);}
\foreach \x/\i in {-.65/1,.35/2}{
 \node at (\x,.48){\(\Sigma_{\i}\)};}
\draw[rust,dashed,thick] plot[samples=161,domain=-1:1](\x,{abs(\x*\x-.25)});
\draw[sea,very thick,postaction=decorate,decoration={markings,
mark=at position .23 with {\arrow{Latex}},mark=at position .6 with {\arrow{Latex}},
mark=at position .85 with {\arrow{Latex}}}]
 plot[samples=161,domain=-1:1](\x,{sqrt((\x*\x-.25)^2+.0225)});
\foreach \x in {-.5,.5} \fill[rust] (\x,0) circle[radius=1.8pt];
\node[sea] at (.025,.72){\(u=\sqrt{H^2+0.0225}\)};
\node[rust] at (0,.11){\(u=|H|\)};
\end{tikzpicture}
\caption{The reciprocal \(u=|1/x|\) for \(H=t^2-1/4\) on
\([-1,1]\), its dashed limit and sections before the two saddles.}\label{fig:passage}
\end{figure}

\subsection{The transition through one saddle}\label{sec:transition}
Let \(u=|1/x|\) in this subsection. For fixed
\(\sigma=\sgn x\) a positive graph of \(u\) is an orbit of
\begin{equation}\label{eq:sector}
                  \dot t=u,\qquad \dot u=-A-\sigma Bu .
\end{equation}
We take parameters near \eqref{eq:saddles}, always with \(A(t_i)=0\).
At \((t_i,0)\) the eigenvalues are \(\lambda_i>0\) and \(-\mu_i<0\),
where \(\mu_i-\lambda_i=\sigma B(t_i)\), \(\mu_i\lambda_i=-A'(t_i)\).
For the ratio \(p_i^\sigma=\mu_i/\lambda_i\) we have
\begin{equation}\label{eq:ratio}
 p_i^-=(p_i^+)^{-1},\qquad
 \log p_i^+=2\operatorname{arsinh}\frac{B(t_i)}{2\sqrt{-A'(t_i)}} .
\end{equation}

On a fixed section \(\Sigma_i\) at a time just before \(t_i\), let
\(y_i\) be \(u^2\) minus its value on the incoming separatrix.
We follow each orbit to the next such section, taking indices cyclically.
After the last saddle we identify \(t=1\) with \(t=0\) at equal
values of \(u\). This identification is regular since \(|H(0)|>0\).
On \(\Sigma_{i+1}\) let \(d_i^\sigma\) be the value of \(u^2\) on
the continued outgoing separatrix minus its value on the next
incoming separatrix.

\begin{lemma}\label{lem:transit}
For small \(y_i>0\) the transition is
\begin{equation}\label{eq:transit}
       y_{i+1}=d_i^\sigma+C_i^\sigma y_i^{p_i^\sigma}(1+E_i^\sigma(y_i)),
                         \qquad C_i^\sigma>0 .
\end{equation}
The offsets \(d_i^\sigma\) and factors \(C_i^\sigma\) are analytic in
the parameters, with values \(0,1\), respectively, at
\eqref{eq:saddles}. Uniformly for nearby parameters,
\(E_i^\sigma,\,y_i\pp_{y_i}E_i^\sigma\to0\) as \(y_i\downarrow0\).
As the parameters tend to \eqref{eq:saddles} and the incoming
distances tend to zero, the graphs of \(u\) converge uniformly to
\(|H|\) on each traversed interval.
\end{lemma}

\begin{proof}
We give the local argument, in particular the uniformity as the ratio
passes through one. Suppress \(i,\sigma\). The two invariant curves
are analytic in space and in the parameters. For example, writing
\(t=t_i+s,\ u=s h(s)\) gives
\[
      s h'=-h-\sigma B(t_i+s)-\frac{A(t_i+s)}{s h}.
\]
For either characteristic slope \(h_0\) the right side vanishes
at \((0,h_0)\) and its \(h\)-derivative there is
\(-\gamma=-1+A'(t_i)/h_0^2<0\). Thus for \(v=h-h_0\) we have
\(s v'=-\gamma v+G(s,v)\), with \(G=O(s)+O(v^2)\).
The equation
\(v(s)=\int_0^1 b^{\gamma-1}G(bs,v(bs))\dd b\) is a contraction
on a small ball of analytic functions on a sufficiently small
disc, uniformly also for small complex parameter variations.

Straighten these two transverse curves, taking \(X,Y>0\) in the sector
between the positive branches, with \(X\) the unstable coordinate.
There \(u\) is positive since its linear part is a positive
combination of \(X,Y\). After a positive change of time the equations
are
\[
         \dot X=X,\qquad \dot Y=Y(-p+\chi(X,Y)),\qquad \chi(0,0)=0.
\]
We may assume \(\chi=O(XY)\). Indeed replace \(Y\) by
\(Y\exp(g(X)+h(Y))\), where
\[
    Xg'=-\chi(X,0),\qquad Y(-p+\chi(0,Y))h'=-\chi(0,Y).
\]
The new correction vanishes on both axes.

Rescale the entry and exit sections to \(Y=1,\ X=1\).
At entry \(X=e^{-T}\) write \(X=e^{s-T}\),
\(Y=e^{-ps}V(s)\), \(0\le s\le T\). As long as \(|V|\le2\),
\[
          \int_0^T|XY|\dd s\le 2T e^{-T\min(1,p)} .
\]
Since \(V(0)=1,\ \dot V=V\chi\), this prevents a first exit
for large \(T\) and gives \(V(T)=1+O(e^{-T/2})\), say for
\(|p-1|<1/4\). The estimate holds for the \(T\)-derivative of
the error as well. Indeed take \(s=bT,\ 0\le b\le1\),
in a fixed narrow strip about the positive \(T\)-axis and use
the same bounds with \(\Re T\), on sections small enough that
the complex bidisc contains \(|X|\le1,\ |Y|\le2\).
Cauchy's estimate applies on a narrower strip.

The local output is \(e^{-pT}V(T)\). Regular changes of transverse
coordinates on either side are analytic, with positive linear
coefficients in the chosen directions, as one sees from the first
integral at \eqref{eq:saddles}. Taylor expansion gives
\eqref{eq:transit}. At the base the transition is exactly the
identity in \(y_i\). Finally \(XY\to0\) uniformly in the saddle
sector, so every limit point lies on one of the corresponding
branches. Those branches form a single continuous graph over time
at the base. Regular continuation elsewhere proves the uniform
convergence.
\end{proof}
\subsection{Compositions of powers and translations}
For small \(y_i\) the principal terms of \eqref{eq:transit} suggest
composing powers with translations. We first ignore the factors
\(C_i^\sigma\). By an instruction we mean a map \(z\mapsto z^p+b\),
with \(p>0\), applied only at positive arguments.

\begin{lemma}\label{lem:instructions}
For all sufficiently large \(n\) and every sufficiently small
\(\eta>0\), a list of at most \(3 S R^3\) instructions has
\(2^n-1\) or more hyperbolic positive fixed points, with positive
intermediate arguments. Here \(S,R\) are as in \eqref{eq:complexity}.
The exponents have product one and can be specified in advance as
\(\exp(\eta\omega_i(\eta))\) with \(\omega_i\) analytic at zero.
\end{lemma}

\begin{proof}
Use pure powers and pure translations separately so that inverses
have the same cost. Write \(K=2^n\). For a monomial \(c X^a\) and
\(\nu\in\{-1,0,1\}\) put \(q=\nu+a/K,\ p=1-\eta q\). Then
\[
               (z^p+p c u)^{1/p}
                 =z+u c z^{\eta q}+O(u^2).
\]
This uses three instructions and \(\omega=\log(1-\eta q)/\eta\)
for the first one. The representation of an expression \(F\) of
product size \(P\) (Lemma~\ref{lem:words}, Step~4) in the formula
for \eqref{eq:pn} will have
displacement
\begin{equation}\label{eq:powerword}
            u^P z^{1-P+\eta\nu}F(z^{\eta/K})+O(u^{P+1}).
\end{equation}
All expansions are locally analytic at \(u=0,\ z>0\).

At a fixed order we add by concatenation and multiply by real
scalars by rescaling \(u\) and taking inverses when needed.
If \(U,V\) have leading displacements \(u^P f,u^P g\), then
\[
       V\circ U-U\circ V=u^{2P}[f,g]+O(u^{2P+1}),
                  \qquad [f,g]=fg'-gf'.
\]
Composing on the right with the inverse of \(U\circ V\) gives a
list for the bracket. For each balanced binary product we apply
\eqref{eq:product} with shifts
\(-\eta,0,\eta\). As in \cite[\S\S5.1--5.2]{Many}, this costs
at most eight times the larger length. With powers and translations
we thus obtain \eqref{eq:powerword} at size \(2P\).
The sums cost at most \(S\) in total and the products at most
\(8^{\log_2 R}=R^3\). All lists have product of exponents one.

For fixed \(\eta>0\) take disjoint compact brackets for
\(z^{1-R}F_n(z^{\eta/K})\) around its simple positive zeros.
All intermediate arguments are positive at \(u=0\), hence for
small \(u>0\) on the same brackets. The assertion follows by
\(C^1\) convergence of the displacement divided by \(u^R\).
\end{proof}

We now incorporate the two signs and the factors in
\eqref{eq:transit}. The following choice will also be used with
additional constraints on the coefficients in
Section~\ref{sec:scales}. For large \(m\) apply
Lemma~\ref{lem:instructions} with
\[
       n=n_*=\lfloor c_0\log m\sqrt{\log\log m}\rfloor .
\]
Write \(S_*,R_*\) for \(S,R\) at \(n_*\). For a sufficiently small
absolute \(c_0>0\), \eqref{eq:complexity} gives \(6S_*R_*^3+3\le m\).
Place two successive lists, active first on
the positive branch and then on the negative. On the inactive sign
use reciprocal exponents and zero translations, giving the identity.
Pad with identities up to position \(m-3\). Before choosing the
active translations we thus fix the exponents, including the last three,
\begin{equation}\label{eq:exponents}
 \log p_i^+=\eta\omega_i(\eta),\quad
 \prod_i p_i^\sigma=1,\quad
 (p_{m-2}^\sigma,p_{m-1}^\sigma,p_m^\sigma)=(1,e^{\sigma\eta},e^{-\sigma\eta}).
\end{equation}

\begin{lemma}\label{lem:factors}
Use the two lists and the three reserved positions of
\eqref{eq:exponents} at fixed sufficiently small \(\eta>0\). Suppose the offsets are all zero
and one can vary the \(2m\) offsets independently by a continuous
choice of nearby coefficients, keeping the exponents fixed. Then arbitrarily small such variations give
at least \(2^{n_*}-1\) hyperbolic closed solutions on each sign,
with all incoming distances arbitrarily small.
\end{lemma}

\begin{proof}
Write \(K_i^\sigma\) for \(C_i^\sigma\) with offsets zero.
For each sign define scales by
\[
       L_1^\sigma=\lambda,\qquad
       L_{i+1}^\sigma=K_i^\sigma(L_i^\sigma)^{p_i^\sigma}.
\]
All tend to zero with \(\lambda\), and
\(L_{m+1}^\sigma=\kappa_\sigma\lambda\), with
\(\kappa_\sigma>0\) independent of \(\lambda\) by
\eqref{eq:exponents}. For fixed translations \(b_i^\sigma\) set
\(d_i^\sigma=L_{i+1}^\sigma b_i^\sigma\). In coordinates
\(y_i=L_i^\sigma z_i\), \eqref{eq:transit} converges in \(C^1\)
on compact positive intervals to
\(z_{i+1}=z_i^{p_i^\sigma}+b_i^\sigma\), since
\(C_i^\sigma/K_i^\sigma\to1\). To return to the initial scale
one must multiply the final result by \(\kappa_\sigma\).

For each sign use the last three positions to compensate for this
factor. Set \(q=e^{\sigma\eta}\). The composition
\[
        z\longmapsto ((z+a)^q+b)^{1/q}-c,\qquad
        c=a\kappa_\sigma^{1/(q-1)},\qquad b=c^q-a^q
\]
tends to \(z/\kappa_\sigma\) in \(C^1\) on bounded positive
intervals as \(a\to\infty\), by Taylor expansion in \(z/a\).
All intermediate values are positive. First choose the lists
and their compact fixed point brackets, then take \(a\) sufficiently
large on each sign. The full compositions including the final
multipliers still have hyperbolic fixed points on the brackets.
Now take \(\lambda\) sufficiently small for the actual maps.
Positivity of the finitely many intermediate arguments on the
brackets gives all the required transits. The return to
\(\Sigma_1\) near each fixed point is conjugate to the interval
return by the regular flow from time zero to that section.
\end{proof}

\subsection{Prescribing the separatrix offsets}
It remains to check that polynomials of the asserted degrees allow
all the adjustments in Lemma~\ref{lem:factors}.

\begin{proof}[Proof of Theorem~\ref{thm:passage}]
Use the family
\[
      A=-HH'+Ha,\qquad B=b_0+Hb,\qquad
              \deg a,\deg b\le m,\quad\deg b_0\le m-1.
\]
Interpolation of \(b_0\) at the roots gives arbitrary first
variations of the \(m\) logarithms in \eqref{eq:ratio}.
At the center the differential of each \(\log p_i^+\) in the
\(a,b\) directions is zero.
Let \(I_i\) be the gap from \(t_i\) to \(t_{i+1}\), with
\(I_m\) the union of the two outside intervals. At the center,
the differential of the \(i\)-th offset in the \(a,b\) directions is
\begin{equation}\label{eq:gap}
               -2\int_{I_i} H(a+\sigma |H| b)\dd t .
\end{equation}
Indeed for \(u=|1/x|\) we have \((u^2-H^2)'=-2Ha-2\sigma Bu\). Integrate on the outgoing
and incoming separatrices from their respective nodes to the common
section and differentiate there. The graphs are analytic up to
each node by the slope equation in Lemma~\ref{lem:transit}, and
their squared values at the nodes vanish identically.

For either weight \(H\) or \(H|H|\) the \(m\) gap integrals on
polynomials of degree at most \(m\) are independent. A nontrivial
linear combination has weight of constant strict sign on each
participating open piece cut out by the \(m\) nodes, with at most
\(m\) sign changes. A polynomial with a simple zero between successive
pieces of opposite sign and no other zeros would give a nonzero
integral. Taking sums and differences between signs in \eqref{eq:gap}
therefore gives rank \(2m\).

By the implicit function theorem we may impose \eqref{eq:exponents}
and zero offsets for small \(\eta\), and then vary the offsets as
in Lemma~\ref{lem:factors}. Lemma~\ref{lem:transit} gives the
graph approximation by choosing first \(\eta\), then \(\lambda\)
sufficiently small. Finally \(2^{n_*}-1>m^{c\sqrt{\log\log m}}\)
for any fixed \(0<c<c_0\log 2\) and large \(m\).
\end{proof}

For example, for even \(m\) on \([-1,1]\) we can also take
\(H=t^m\) in the graph approximation and in the limiting center,
by first splitting the roots into distinct symmetric pairs.
The perturbed \(A\) then vanishes at the split nodes. Thus both
families can accumulate at the return endpoints of the normalized
monomial center \(A=-t^{2m-1},\ B=0\), namely \(\pm\sqrt m\).

%% file: scales.tex
\section{Small and large closed solutions of the same equation}
\label{sec:scales}

We prove Theorem~\ref{thm:scales}. Lemma~\ref{lem:factors} requires
independent variations of the signed offsets at fixed exponents.
We show that these variations can be made while retaining almost
all the moment conditions used in Proposition~\ref{prop:linear}.

\subsection{The coefficient family and its first variations}
Take \(m\) even of order \(\sqrt d\). Keep \(n_*\) for the growth
parameter of Lemma~\ref{lem:factors} and set the degree budgets by
\begin{equation}\label{eq:indices}
       n=d+1-2m,\qquad k=\lfloor(n-1)/m\rfloor,\qquad
       J=n+km,\qquad s=J-m-\lfloor(J-m)/m\rfloor-2.
\end{equation}
Use \(H\) as in Section~\ref{sec:passages} with \(H(0)=H(1)>0\).
Its roots will be specified below. Write \(V_l\) for the space of
polynomials of degree at most \(l\) vanishing at \(0,1\).
Take \(T,S\in V_n\), \(a\in H\R[t]\) of degree at most \(2m\)
and \(c\in\R\). Set
\begin{equation}\label{eq:scalefamily}
 \begin{aligned}
 A&=-\tfrac12\big(H^2(1+2\theta T)\big)'+\eps\theta a,
          & B&=\eps g+\eps\theta b,\\
 g&=H'H^{k+1},
          & b&=b_0+cH^2+(H^2S)' .
 \end{aligned}
\end{equation}
We will take \(\eps=\theta^2,\ \eta=\eps\theta\) for small
\(\theta>0\). All degrees in \(A,B\) are at most \(d\), and
\(A(t_i)=0\). For the two lists and final powers of
\eqref{eq:exponents} let \(b_0\)
be the polynomial of degree at most \(m-1\) interpolating
\[
      b_0(t_i)=2\sqrt{-A'(t_i)}
                \frac{\sinh(\eta\omega_i(\eta)/2)}{\eta}.
\]
Since \(B(t_i)=\eta b_0(t_i)\), \eqref{eq:ratio} gives exactly
\eqref{eq:exponents}. The prescription is analytic
through zero, where the nodal values are
\(|H'(t_i)|\omega_i(0)\), independent of \(T,S,a,c\).

Consider the displacements in two regions, at the separatrices
and on compact subintervals of \(z>0\), where
\(z=x^{-2}-H^2(1+2\theta T)\).
Along \(\eps=\theta^2\), both \(\widehat d_i^\sigma(\theta)=
d_i^\sigma/(-2\eps\theta)\) and the displacement in \(z\) divided by
\(-2\eps\theta\) extend analytically to zero. Their values there are
\begin{align}
  &\int_{I_i} a+\sigma\int_{I_i}|H|(b+gT),
                                       &&1\le i\le m,\label{eq:scalegap}\\
  &\int a+\sigma\LL\big(\sqrt{z+X}\big),\qquad
     \LL(F)=\int bF(H^2)+2\int gH^2 T F'(H^2).
                                      &&\label{eq:scalemoment}
\end{align}
Here \(X\) is the test variable and \(b\) is evaluated at
\(\theta=\eps=0\).

Indeed, before setting \(\eps=\theta^2\), the equation
\[
          z'=-2\eps\big(\theta a+
                \sigma(g+\theta b)\sqrt{z+H^2(1+2\theta T)}\big)
\]
has constant \(z\) at \(\eps=0\). Each separatrix has \(z=0\)
there. The first variation in \(\eps\) is obtained by integrating
along the unperturbed graphs, as in \eqref{eq:gap}. At
\(\theta=0\), \(\int g F(H^2)=0\) by substitution in \(H\).
The same cancellation holds on every gap for \(F(X)=\sqrt X\),
since the node values agree and \(H(0)=H(1)\).
The terms linear in \(\theta\) give \eqref{eq:scalegap} and
\eqref{eq:scalemoment}, and the remainder of order \(\eps^2\)
before division contributes \(O(\theta)\).

\subsection{Independence of the offset and moment conditions}\label{sec:joint}
We choose \(H\) so that all \(2m\) rows in \eqref{eq:scalegap}
and \(\LL(1),\ldots,\LL(X^s)\) can be assigned independently.
By the independence argument after \eqref{eq:gap} for weight \(H\),
we may restrict \(a\) to an \(m\)-dimensional space on which its gap
integrals are independent.
The scalar \(c\) supplies \(\LL(1)\), since \(\int H^2>0\).
For the remaining variations in \(T,S\) put \(U=H^k T-S\).
Integration by parts gives
\begin{align}
 \int_{I_i}|H|\big((H^2S)'+gT\big)
       &=-\frac{\sgn(H|_{I_i})}{3}\int_{I_i}H^3 U',
                                                   \label{eq:gaprow}\\
 \int (H^2 S)' H^{2j}+2j\int g H^{2j}T
       &=-\frac{j}{j+1}\int H^{2j+2}U',\qquad j\ge1 .
                                                   \label{eq:momentrow}
\end{align}
The sign on the two outside pieces agrees. The range of \(U\)
is \(V_J\), since
\(V_n\cap H^k V_n=H^k V_{n-km}\) and \(n-km\ge1\).
Thus \(D=U'\) ranges over all mean-zero polynomials of degree
at most \(J-1\).

For \(\rho>0\) small take
\begin{equation}\label{eq:cluster}
   t_i=i\rho\quad (1\le i<m),\qquad
   t_m=\frac{\prod_{i<m}(1-t_i)}
             {\prod_{i<m}(1-t_i)+\prod_{i<m}t_i},\qquad
   H(t)=\prod_{i=1}^m(t-t_i).
\end{equation}
Then \(H(0)=H(1)>0\), and \(H\to-W\), \(W=t^{m-1}(1-t)\).
Include the mean \(\int D\) as a row on all polynomials of degree
at most \(J-1\), and split the outside row of \eqref{eq:gaprow}
into two. We prove independence even of this enlarged list.

The \(m-1\) consecutive rows up to \(t_{m-1}\), after an invertible
change of basis, tend to the first \(m-1\) Taylor coefficients at
zero. In fact put \(t=\rho v\) and divide these rows by
\(\rho^{3(m-1)+1}\). On \(1,t,\ldots,t^{m-2}\) their matrix,
ignoring nonzero row factors, is
\(C(\rho)\operatorname{diag}(1,\rho,\ldots,\rho^{m-2})\).
At zero, \(C(0)\) integrates the corresponding powers of \(v\)
on the consecutive unit intervals against
\(-\prod_{i<m}(v-i)^3\). This weight has constant strict sign on
each open interval. A nonzero polynomial of degree at most \(m-2\)
cannot have a zero in each of them, so \(C(0)\) is invertible.
The higher columns are \(O(\rho^{m-1})\), proving the assertion
after multiplication by the inverse matrix. The row on \([t_m,1]\),
divided by its mass, tends to evaluation at \(1\). The long gap
has limiting weight \(-W^3\).

On the kernel of the endpoint evaluations just obtained we have
\(D=W D_0\), \(\deg D_0\le J-m-1\). The mean, long gap and
\(s\) moment rows now integrate \(D_0\) against powers of \(W\)
with distinct exponents
\[
                       1,\ 4,\ 5,\ 7,\ldots,2s+3 .
\]
Their number is \(J-m-\lfloor(J-m)/m\rfloor\), so they are
independent by the rank calculation after \eqref{eq:beta} with \(N=J-m\).
Independence persists for small positive \(\rho\), as required.

\subsection{Separating the two ranges of initial values}
We now fix the scales in the order that preserves both sets of
solutions. First choose \(\rho\) small enough for the rank conclusion
and for
\[
                 D_*=\sqrt{\|HH'\|},\qquad
                            D_*/H(0)>2R,
\]
where \(R\) is the large threshold in Theorem~\ref{thm:scales}.
This is possible because \(D_*\) has a positive limit while
\(H(0)\to0\).

At \(\theta=0\) set \eqref{eq:scalegap} equal to zero on both
signs, so \(a=0\) on its chosen subspace. Prescribe
\(\LL(X^s)=1\) and initially all preceding moments zero.
On an affine section of the full rank map vary these preceding
moments to give \(\LL(\sqrt{1+vX})\) simple zeros at
\(v=\tau,2\tau,\ldots,s\tau\), by the divided differences in
Lemma~\ref{lem:split}. Thus \eqref{eq:scalemoment} has simple
zeros at \(z=1/v\) on both signs. Take \(\tau>0\) small enough that
the limiting normalized solutions of absolute value
\(D_*/\sqrt{z+H(t)^2}\) are uniformly smaller than \(r/2\), where
\(r\) is the small threshold.

The Jacobian of the \(\widehat d_i^\sigma(\theta)\) together with the
fixed affine moment rows has full row rank at zero by
\eqref{eq:scalegap} and Section~\ref{sec:joint}. By the implicit
function theorem we keep \(\widehat d_i^\sigma(\theta)=0\) and the chosen
moment values for small \(\theta>0\). The exponents stay fixed as
in \eqref{eq:exponents} for each \(\theta\). The \(2s\) simple zeros
of \eqref{eq:scalemoment} persist as hyperbolic solutions since
\(z\) agrees at both endpoints. Now fix such a \(\theta\). Full
rank persists, so we can vary the actual offsets
\(d_i^\sigma=-2\theta^3 \widehat d_i^\sigma(\theta)\) independently.
Lemma~\ref{lem:factors} applies without losing the small solutions
for sufficiently small \(\lambda\).

By Lemma~\ref{lem:transit} the new graphs after normalization can
be as close as desired in reciprocal coordinates to
\(\pm|H|/D_*\), taking \(\theta\) small and then \(\lambda\) small.
Thus the new initial values have absolute value greater than \(R\)
and the \(2s\) small solutions remain below \(r\) in absolute value.
The origin is isolated. Finally \(2s=4d-O(\sqrt d)\) by
\eqref{eq:indices}. Since \(m\) is of order \(\sqrt d\),
the lower bound \(2^{n_*}-1\) on each large branch exceeds \(d^{c\sqrt{\log\log d}}\)
for some absolute \(c>0\). This proves Theorem~\ref{thm:scales}.

%% file: local.tex
\section{A uniform neighborhood of the origin in degree three}\label{sec:local}

In degree three, Section~\ref{sec:moments} gave eight nonzero
solutions near zero by perturbing a center. To obtain a matching
upper bound we must allow arbitrary approaches to the center set.
For real \(A,B\) of degree at most three on \([-1,1]\), we use the
coefficients of the inverse return to separate the parameters that
can make the displacement small.

\subsection{Coordinates for the center set}

Write
\begin{equation}\label{eq:means}
 A=Q'+a,\qquad B=P'+b,\qquad
 P(\pm1)=Q(\pm1)=0 .
\end{equation}
Thus \(a,b\) are the means of \(A,B\). In this section and Sections~\ref{sec:boundary}--\ref{sec:neighborhood},
\(P\) denotes the primitive of \(B-b\).
Put
\begin{equation}\label{eq:basis}
 U=1-t^2,\quad M=tU,\quad L=(t^2+1/7)U,
 \qquad V=U-\tfrac{77}{4}L
\end{equation}
so that \(M,U,L\) form a basis of the polynomials of degree at most
four vanishing at both endpoints.
Choose \(m^2+n^2=1,\ \ell\ge0\) so the column of \(M\)-coefficients
in \((P,Q)\) is \(\ell(m,n)\). When it vanishes any unit vector
will do. Resolve the \(U\)-column in the directions \((m,n),(-n,m)\).
This gives
\begin{equation}\label{eq:chart}
 \begin{aligned}
 R&=\ell M+wV,\quad
 P=mR+gL-n\alpha U,\qquad Q=nR+hL+m\alpha U,\\
 \beta&=mh-ng .
 \end{aligned}
\end{equation}
All coordinates stay bounded on bounded sets of coefficient pairs.

Let \(J(t,x)\) be the initial value at \(-1\) of the solution passing
through \(x\) at time \(t\), as a germ at \(x=0\). From
\(J_t+(Ax^3+Bx^2)J_x=0\), its coefficients satisfy
\begin{equation}\label{eq:inversejets}
 \begin{aligned}
 J(t,x)&=\sum_{j\ge1}J_j(t)x^j,\qquad J_0=0,\quad J_1=1,\\
 J_j'&=-(j-1)B J_{j-1}-(j-2)A J_{j-2},
                    \qquad J_j(-1)=0\quad(j\ge2).
 \end{aligned}
\end{equation}
Write \(I=(J(1,x)-x)/x^2\). Its first two coefficients are
\(-2b\) and \(4b^2-2a\). Moreover
\begin{equation}\label{eq:inverseunit}
              I(T(r))=-\big(r/T(r)\big)^2D(r).
\end{equation}

When \(a=b=0\), the return is the identity if \(\ell=0\), by oddness
of \(A,B\), or if \(\alpha=\beta=0\), by proportionality.
In the latter case one follows an autonomous scalar flow in a common
primitive whose endpoint values agree. Thus by analytic division
\begin{equation}\label{eq:divide}
             I\big|_{a=b=0}=\ell(\alpha I_1+\beta I_2),
\end{equation}
where \(I_2\) is taken at \(\alpha=0\).
Indeed first divide by \(\ell\), then subtract the value at
\(\alpha=0\) and divide the difference by \(\alpha\). At
\(\alpha=0\) divide by \(\beta\), taking \(mg+nh\) as the other
coordinate of the last column. All quotients extend analytically,
also when the divisors vanish simultaneously.
The two center families agree with the description in
\cite[Theorem~7.6]{BY}. The following calculation also proves
necessity over the reals.

\subsection{Successive inverse coefficients}

At \(a=b=0\) one has \(J_4(1)=8\ell\alpha/15\).
For \(\alpha=0\) let \(K_j\) be the coefficient of \(x^{j-2}\)
in \(I_2\), that is, \(J_j(1)/(\ell\beta)\) continued polynomially.
It is essential to divide before specializing the parameters.

\begin{lemma}\label{lem:jets}
Suppose \(a=b=\alpha=0\) and \((P,Q)\ne(0,0)\).
At least one of \(K_5,\ldots,K_{10}\) is nonzero.
If \(K_5,\ldots,K_8\) all vanish, then
\begin{equation}\label{eq:extreme}
             m=g=h=0,\qquad \ell^2=49w^2,\qquad \ell>0.
\end{equation}
\end{lemma}

\begin{proof}
Write \(d_0=49w^2-\ell^2\). Successive integrations of
\eqref{eq:inversejets}, imposing each indicated restriction only
after division, give
\begin{align}
 K_5&=-1024g/169785,\label{eq:k5}\\
 K_6\big|_{g=0}&=512(21m^2d_0-13h)/2207205,\label{eq:k6}\\
 K_7\big|_{g=0,\,h=21m^2d_0/13}
 &=\frac{2048m}{1324007685}
   \big(4199d_0 n+224m^2w(95\ell^2-3381w^2)\big).
                                                   \label{eq:k7}
\end{align}
In particular if \(K_5=K_6=0\), then \((\ell,w)\ne(0,0)\)
since otherwise \(P=Q=0\).

Suppose first that \(m\ne0\) and \(K_5=K_6=K_7=0\).
At \(d_0=0\) the term in \(w\) in \eqref{eq:k7} is nonzero.
Thus \(d_0\ne0\), and substituting the value of \(n\) from
\eqref{eq:k7} gives
\begin{equation}\label{eq:k8}
 \begin{aligned}
 K_8&=-\frac{32768m^4}{54800867226105\,d_0}\,\mathcal P(\ell,w),\\
 \mathcal P(\ell,w)&=2919597\ell^6-120598016\ell^4w^2
       +535052217\ell^2w^4+22286182842w^6 .
 \end{aligned}
\end{equation}
For \(\ell\ne0\), \(\mathcal P/\ell^6\) is a cubic in \(w^2/\ell^2\)
with positive leading and constant coefficients and discriminant
\(-31150896791796899957811241073801088\).
Its only real root is negative. Positivity for \(\ell=0,\ w\ne0\)
is immediate.

If \(m=0\) and \(K_5=K_6=0\), then \(g=h=0\), \(n^2=1\).
Here the coefficient test continues as
\begin{equation}\label{eq:k10}
 \begin{aligned}
 K_8&=256n^2d_0/105105,\qquad K_9=0,\\
 K_{10}&=-1024n^3w(819w^2-19\ell^2)/415701 .
 \end{aligned}
\end{equation}
The two even coefficients cannot both vanish.

To check the integrations, apply
\(t^i\mapsto(t^{i+1}-(-1)^{i+1})/(i+1)\) to the right side
of \eqref{eq:inversejets} and evaluate at \(1\) only after iterating.
Use \eqref{eq:chart} for \(J_4,J_5\), then \(P=mR,\ Q=nR+hL\)
and divide the endpoint polynomials by \(\ell mh\) through order
eight. For \eqref{eq:k10} use \(P=-zL,\ Q=nR\), take the coefficient
linear in \(z\) and divide by \(\ell n\).
The script \texttt{verify/jets.py} performs these polynomial identities
over the rationals.
\end{proof}

By \eqref{eq:divide} and Lemma~\ref{lem:jets}, a center requires
\(a=b=0\) and either \(\ell=0\) or \(\alpha=\beta=0\).
At any noncenter where the undivided displacement vanishes to order
at least five, we have \(a=b=\alpha=0,\ \ell\beta\ne0\).
If \(K_5=0\), then \(g=0\), and \(\beta=mh\ne0\) implies
\(m\ne0\). Thus the order of the isolated origin is at most eight.
It is eight for \(P=M,\ Q=-21L/13\), by
\eqref{eq:k5}--\eqref{eq:k8}.

\subsection{A common radius}
The last multiplicity calculation by itself gives no uniform
neighborhood when parameters tend to a center. The division in
\eqref{eq:divide} provides the needed compactness.

\begin{proposition}\label{prop:radius}
For normalized real noncenters of time degree at most three there is
a common positive radius on which \(D\) has at most eight zeros,
even counting complex zeros with multiplicity. If seven zeros
approach zero along a sequence, then after taking a subsequence
the limiting coefficients have \(a=b=\alpha=0\) and satisfy
\eqref{eq:extreme}.
\end{proposition}

\begin{proof}
For normalized coefficients the germs of the forward and inverse
flows are analytic on a common disc about zero by compactness and
analytic dependence. The same holds on any fixed bounded parameter
set needed in the divisions, after shrinking the disc. Let
\[
                \Delta=\max\{|b|,|a|,\ell|\alpha|,\ell|\beta|\}>0.
\]
Take a subsequence on which the chart coordinates and each of
\(b,a,\ell\alpha,\ell\beta\) divided by \(\Delta\) converge.
Subtracting the values at \(b=0\) and then \(a=0\) separates
the mean terms as analytic multiples of \(b,a\).
Equation~\eqref{eq:divide} gives analytic convergence of \(I/\Delta\)
on a smaller common disc.

If the constant and linear terms of the limit vanish, then
\(b/\Delta,a/\Delta\to0\) by the two initial coefficients of \(I\).
If the quadratic term also vanishes, \(J_4(1)\) gives
\(\ell\alpha/\Delta\to0\), hence \(\ell\beta/\Delta\to\pm1\).
In particular \(\alpha/\beta\to0\), so \(\alpha\to0\) even if
\(\ell\to0\). The limit is then \(\pm I_2\) at the limiting point,
where \((P,Q)\ne(0,0)\) by normalization. Lemma~\ref{lem:jets}
shows that this limit is nonzero of order at most eight, with
\eqref{eq:extreme} necessary for order at least seven.
Since \(T'(0)=1\), \eqref{eq:inverseunit} gives convergence of
\(D/\Delta\) on a smaller disc with the same limiting order as
\(I/\Delta\).

If no common radius existed, take a sequence with nine zeros in
discs shrinking to zero. On a small circle around zero avoiding
other zeros of the nonzero limit, Rouch\'e's theorem gives at most
eight inside for all late members, a contradiction. The same
argument with seven zeros proves the last assertion.
\end{proof}

%% file: endpoint.tex
\section{Excluding additional solutions when seven zeros are small}
\label{sec:boundary}

Proposition~\ref{prop:radius} restricts the limiting coefficients
when seven zeros approach the origin. We now use the same
coefficients to analyze a hypothetical additional closed solution
whose initial value stays away from zero. Its reciprocal can
approach zero during the passage, so the limiting integral below
must be tested even when its radicand vanishes.

\subsection{The limiting quartic}
By \eqref{eq:extreme} we need only the quartics proportional to
\(M\pm V/7\). Reflection in \(t\) interchanges these up to sign.
For one of them write
\begin{equation}\label{eq:extpoly}
 W=-4(M+V/7)=(1-t^2)(11t^2-4t+1),\qquad
 L=(t^2+1/7)(1-t^2).
\end{equation}
At \eqref{eq:point} the polynomials in \eqref{eq:cubicfamily} are
\(P=-W/4,\ b=L'\). Thus the moment calculation there gives
\begin{equation}\label{eq:extmom}
       \int L'W^j=0\quad(0\le j\le3),\qquad \int L'W^4\ne0 .
\end{equation}
We prove that these cancellations cannot extend to a square root.

\begin{lemma}\label{lem:endpoint}
If \(b\ne0\) and \(a+bW\ge0\) on \([-1,1]\), then
\[
                   \int_{-1}^1 L'(t)\sqrt{a+bW(t)}\dd t\ne0 .
\]
\end{lemma}

\begin{proof}
We show that the image of \(L'(t)\dd t\) under \(W\) has a density
with exactly four changes of sign. For the calculation put
\[
 \begin{aligned}
 x&=11t-1,\qquad Y(x)=1331W(t)=-x^4+116x^2-256x+960,\\
 G(x)&=1331\big(77L(t)-7W(t)\big)
        =-28x^3-128x^2+3216x+8640 .
 \end{aligned}
\]
The term in \(W'\) integrates to zero against any continuous
function of \(W\), since \(W(-1)=W(1)=0\). Thus we can count
changes in the density
\begin{equation}\label{eq:extdensity}
        g(y)=\sum_{\substack{-12<x<10\\ Y(x)=y}}
                         \frac{G'(x)}{|Y'(x)|}
\end{equation}
at regular levels. It is integrable by change of variables on the
monotone pieces.

Let \(l<b_0<c\) be the three roots of \(x^3-58x+64=0\).
They lie respectively in \((-9,-8),(1,3/2),(6,7)\) by substitution.
The minimum between the two peaks is positive by \eqref{eq:extpoly}.
The left peak is higher since \(Y(-x)>Y(x)\) for \(x>0\).
Hence \(0<Y(b_0)<Y(c)<Y(l)\), with two, four and two
preimages of \(y\) on the three successive open intervals.

\noindent\textbf{Two preimages.}
Let \(u<v\) be the two roots, and write \(s=u+v,\ p=uv\).
The other two roots have sum \(-s\) and product \(p_*\). Comparing
coefficients of the two quadratic factors gives
\begin{equation}\label{eq:pairpoly}
   p+p_*=s^2-116,\qquad s(p-p_*)=256,\qquad pp_*=y-960 .
\end{equation}
In particular \(s\ne0\) and \(s\) determines \(y\), so \(s\)
is strictly monotone on each interval. On the first interval it
runs from \(-2\) to \(-2b_0\), and on the last from \(-2c\) to
\(2l\), by the double roots at the respective ends.
Since the slopes are opposite, a zero in \eqref{eq:extdensity}
requires \(G'(u)Y'(v)-G'(v)Y'(u)=0\). Dividing by
\(16(u-v)\) and substituting \(p=(s^2-116+256/s)/2\)
gives \(-\mathcal D(s)/(4s^2)=0\), where
\[
 \mathcal D(s)=21s^6+128s^5-4044s^4-9472s^3+
                         16384s^2-211968s+1376256 .
\]
For \(2\le r\le3\) we have \(\mathcal D(-r)>0\), since
\(128\cdot3^5+4044\cdot3^4<1376256\).
For \(r\ge12\) the derivative of \(\mathcal D(-r)/r^4\) is
\[
   42r-128-\frac{9472}{r^2}-\frac{32768}{r^3}
              -\frac{635904}{r^4}-\frac{5505024}{r^5},
\]
positive at \(12\) and increasing. Thus these two intervals
together give at most one change.

\noindent\textbf{Four preimages.}
With \(x_1<x_2<x_3<x_4\) the density is the derivative in \(y\) of
\(G(x_1)-G(x_2)+G(x_3)-G(x_4)\). Now set \(s=x_1+x_3\).
It increases strictly with \(y\), since both slopes are positive.
Applying \eqref{eq:pairpoly} to the pairs \((x_1,x_3),(x_2,x_4)\)
gives the alternating sum as
\[
                       28s^3-3312s+65536/s.
\]
The derivative in \(s\) vanishes only if
\(84s^4-3312s^2-65536=0\). There is just one positive
root in \(s^2\), and \(s\) never passes through zero.
Thus there is at most one further change within this interval.

Allowing a change at each of the two critical levels gives at most
four in all. By \eqref{eq:extmom} the density is nonzero and
orthogonal to every cubic. With fewer than four changes, a product
of linear factors at all the changes would contradict orthogonality.
Hence there are exactly four. Interpolate \(\sqrt{a+by/1331}\)
by a cubic at these four interior levels. At every other interior
level the error divided by the product of the four linear factors
is strictly negative, by the fourth derivative. This argument uses
only interior values even if the radicand vanishes at an endpoint.
The integral of the error against \(g\) therefore has strict sign.
Orthogonality proves the assertion.
\end{proof}

\subsection{An exact identity in reciprocal coordinates}
The integrand in the following proof stays bounded when a sequence
of reciprocal graphs approaches a limiting pole of \(x\).

\begin{proof}[Proof of the last assertion of Theorem~\ref{thm:cubic}]
Consider any sequence of normalized cubic noncenters with seven
zeros of \(D\) tending to zero, counted with complex multiplicity.
Pass to a subsequence as in the proof of Proposition~\ref{prop:radius},
indexing \eqref{eq:chart} by \(i\).
By \eqref{eq:extreme}, \(m_i\to0,\ n_i\to n_\infty\)
with \(n_\infty^2=1\) and
\[
         B_i\to0,\qquad A_i\to Q_*',\qquad
         Q_*=qM+wV,\qquad q^2=49w^2\ne0.
\]
Since \(\ell_i\) has a positive limit, the ratios in that proof give
\begin{equation}\label{eq:rates}
    (a_i,b_i,\alpha_i)/\Delta_i\to0,\qquad
                    \beta_i/\Delta_i\to c_*\ne0 .
\end{equation}
If the assertion failed for every radius, we could choose such a
sequence with more than eight zeros in the union of each shrinking
disc and the real return interval. By Proposition~\ref{prop:radius}
at most eight lie in a fixed larger disc. Thus a real zero \(r_i\)
stays outside that disc. With \(u_i=m_i/n_i\), \eqref{eq:chart} gives
\[
 B_i-u_i A_i=b_i-u_i a_i-
                       (\alpha_i U'+\beta_i L')/n_i .
\]

On the closed solution from \(r_i\) let \(y_i=1/x_i\).
We may assume a fixed sign \(\sigma\) and \(y_i(-1)^2\to z\ge0\).
By \((y_i^2)'=-2A_i-2B_i y_i\) and Gronwall's inequality,
the \(y_i\) are uniformly bounded. Thus
\(y_i^2\to z-2Q_*\) uniformly, which gives
\(z\ge\max 2Q_*\) and \(y_i\to\sigma\sqrt{z-2Q_*}\)
uniformly. Since \(u_i\to0\), the denominators \(1+u_i y_i\)
stay away from zero. Integrating \(y_i y_i'/(1+u_i y_i)\) and
using closure gives
\begin{equation}\label{eq:exact}
       0=\int A_i+\int(B_i-u_i A_i)\frac{y_i}{1+u_i y_i}.
\end{equation}
Divide by \(\Delta_i\) and apply \eqref{eq:rates}. It follows that
\(\int L'\sqrt{z-2Q_*}=0\), contrary to Lemma~\ref{lem:endpoint}
after reflection if needed. This proves the assertion on reducing
the common radius.
\end{proof}

%% file: cluster.tex
\section{The relative positions of eight small roots}\label{sec:cluster}

The last assertion of Theorem~\ref{thm:cubic} applies to any splitting
into eight small roots. We next determine which relative positions
can occur. Even for roots of one sign, the largest and smallest
initial values cannot be close in relative terms.

For \(\xi\in\R^8\) set \(p_j=\sum_{i=1}^8\xi_i^j\) and
\begin{equation}\label{eq:cone}
       F(\xi)=1250p_3-375p_1p_2+7p_1^3 .
\end{equation}

\begin{theorem}\label{thm:cluster}
Consider sequences of normalized real noncenters of time degree
at most three with eight real zeros \(r_i\) of \(D\), counted with
multiplicity, and \(0<\eps=\max_i|r_i|\to0\).
The possible limits of \((r_1,\ldots,r_8)/\eps\) are precisely
\[
           \{\xi:\max_i|\xi_i|=1,\quad F(\xi)=0\}.
\]
Every limit can be obtained with rational cubic pairs and eight
simple nonzero roots. Every distribution between the two signs
occurs, with exactly nine isolated closed solutions in all.
\end{theorem}

\subsection{A rescaling at the limiting center}
At the points in \eqref{eq:extreme} the coefficient of \(M\) in
\(Q\) is nonzero. Thus we may replace \eqref{eq:chart} locally by
\begin{equation}\label{eq:adapt}
          Q=qM+wV+hL,\qquad P=uQ+\gamma L+vU .
\end{equation}
Writing \(w_{\rm old},h_{\rm old}\) for the coordinates in
\eqref{eq:chart}, we have \(q=n\ell,\ u=m/n,\ \gamma=-\beta/n,\ v=-\alpha/n\).
Since \(U=V+77L/4\), we get
\(w=nw_{\rm old}+m\alpha,\ h=h_{\rm old}+77m\alpha/4\).
The limiting point has \(q\ne0,\ w=\pm q/7\) and all other
parameters in \eqref{eq:means}, \eqref{eq:adapt} zero.
Write \(Q_*=q(M\pm V/7)\), \(m_j=\int L'Q^j\). Direct integration
gives
\begin{equation}\label{eq:moving}
 \begin{aligned}
  m_1&=0,\qquad m_2=N h,\quad N=1024q/169785,\\
  m_3|_{h=0}&=512q(q^2-49w^2)/105105,\qquad
  E=\int L'Q_*^4=\mp131072q^4/101846745 .
 \end{aligned}
\end{equation}
In particular \(m_2,m_3\) are local coordinates in place of \(h,w\)
with \(q\) fixed. We allow \(q\) to vary near its nonzero limit.

For a small scale \(\delta>0\) put
\begin{equation}\label{eq:weights}
 \begin{aligned}
 u&=\delta c,\quad m_3=\delta^2 T_3,\quad
 m_2=\delta^4 T_2,\quad \gamma=\delta^5 G,\\
 v&=\gamma\delta^6 v_0,\qquad
 a=\gamma\delta^7 a_0,\qquad b=\gamma\delta^8 b_0 .
 \end{aligned}
\end{equation}
The weights reflect the successive orders of the inverse coefficients.
We give the expansion including the term quadratic in \(\gamma\),
which will allow the coefficient of \(z^3\) to vary independently.

\begin{lemma}\label{lem:weighted}
For bounded rescaled parameters in \eqref{eq:weights} and bounded
\(z\), \(I(\delta z)/(\gamma\delta^8)\) extends analytically
to \(\delta=0\) and \(G=0\). Its value at \(\delta=0\) is
\begin{equation}\label{eq:leading}
\begin{aligned}
 \Phi(z)={}& -2b_0-2a_0z-\tfrac8{15}qv_0z^2+(cT_2+NG)z^3\\
 &+(\tfrac12T_2+c^2T_3)z^4+
       (\tfrac43cT_3+c^3E)z^5\\
 &+(\tfrac12T_3+\tfrac{29}{12}c^2E)z^6+
       \tfrac{25}{12}cEz^7+\tfrac58 Ez^8 .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
The coefficients of \(1,x,x^2\) in \(I\) are \(-2b,4b^2-2a\)
and \(-8qv/15+O(|a|+|b|)\) by \eqref{eq:inversejets}.
In the remaining terms the contributions from \(a,b,v\) are
\(O((|a|+|b|+|v|)|x|^3)\), by analyticity. Set these three
parameters to zero. The return is the identity for \(\gamma=0\),
so \(I\) is divisible by \(\gamma\). By \eqref{eq:k5} and
\eqref{eq:adapt},
\[
                  J_5(1)/\gamma=N(uh+\gamma)=u m_2+N\gamma .
\]
From \(J_6\) on we need only the term linear in \(\gamma\),
since \(\gamma^2 x^4/(\gamma\delta^8)=O(\delta)\).

Let \(X(s,x)\) be the autonomous flow of \(f(x)=ux^2+x^3\).
At \(\gamma=0\) the solution is \(X(Q(t),x)\). Variation of
constants, followed by inversion at the identity, gives
\[
    \partial_\gamma J(1,x)\big|_{\gamma=0}
       =-\int L'\frac{X(Q,x)^2}{X_x(Q,x)}.
\]
In the series in \(Q\) the coefficient of \(Q^j/j!\) in the quotient
is \(\mathcal D^j x^2\), since differentiation of
\(g(X)/X_x\) gives \((\mathcal Dg)(X)/X_x\), where
\[
  \mathcal Dg=fg'-f'g,\qquad
  \mathcal D x^i=(i-2)ux^{i+1}+(i-3)x^{i+2}.
\]
With \(u,x\) of weight one, \(\mathcal D\) raises the weight
by two. For \(j\ge5\) this gives weight at least twelve before
division by \(x^2\), and \(m_0=m_1=0\).
The three remaining polynomials \(-\mathcal D^j x^2\) are
\[
 2ux^5+x^6,\quad
 6u^2x^6+8ux^7+3x^8,\quad
 24u^3x^7+58u^2x^8+50ux^9+15x^{10}.
\]
Multiplying by \(m_j/j!\) and using \(m_4=E+O(\delta^2)\)
gives \eqref{eq:leading}. All calculations use finite jets of
analytic functions, so the discarded terms after division
extend analytically and vanish at \(\delta=0\).
\end{proof}
\subsection{Necessity and realization}
We first show why the scale in \eqref{eq:weights} can be taken to
be the largest root modulus. This prevents loss of conditions when
several parameters approach zero at different rates.

\begin{proof}[Proof of Theorem~\ref{thm:cluster}]
\textbf{Necessity.}
Take a subsequence as in Proposition~\ref{prop:radius}.
By \eqref{eq:rates}, \(\gamma/\Delta=-\beta/(n\Delta)\) has
a nonzero limit. Hence \(I/\gamma\) has an analytic limit of
order eight, as does \(I/\Delta\) by \eqref{eq:k10}.
The zeros of \(D\) and \(I\) coincide locally with multiplicity
by \eqref{eq:inverseunit}, since \(T\) fixes them and is locally
invertible. On a small fixed circle the quotient
\[
              \frac{I(x)}{\gamma\prod_{i=1}^8(x-r_i)}
\]
converges uniformly, hence also inside the circle by removable
division. Its limiting value at zero is \(5E/8\), with \(q\)
evaluated at the limiting point, by \eqref{eq:leading} with
all rescaled parameters zero. In particular
\([x^j]I/\gamma=O(\eps^{8-j})\) for \(0\le j\le8\).
Using the first three coefficients as in Lemma~\ref{lem:weighted}
we obtain
\[
 b/\gamma=O(\eps^8),\qquad a/\gamma=O(\eps^7),
              \qquad v/\gamma=O(\eps^6).
\]

Take \(\delta=\max\{\eps,|u|,|m_3|^{1/2},|m_2|^{1/4},
|\gamma|^{1/5}\}\), so all parameters in \eqref{eq:weights} are
bounded. If \(\eps/\delta\to0\) along a subsequence, the factorization
gives the limit \((5E/8)z^8\) at scale \(\delta\).
In \eqref{eq:leading} the coefficients at orders \(7,6,4,3\)
would then imply successively \(c,T_3,T_2,G\to0\), contrary
to the maximum. Thus \(\delta=O(\eps)\). We may now use
\eqref{eq:weights} with \(\delta=\eps\) and pass to limits.

Write \(\Phi/(5E/8)=z^8+\sum_{j=0}^7 C_jz^j\). Eliminating
\(c,T_3\) from the three highest variable coefficients gives
\begin{equation}\label{eq:monic}
 C_5=\tfrac45 C_7 C_6-\tfrac{147}{625} C_7^3 .
\end{equation}
By the factorization the limiting monic polynomial has roots
\(\xi_1,\ldots,\xi_8\). Newton's identities turn
\eqref{eq:monic} into \(F(\xi)=0\).

\textbf{Realization.}
Conversely fix \(q=1\) and the plus sign in \(Q_*\).
Given the coefficients \(C_7,C_6,C_4,C_3,C_2,C_1,C_0\) in
that order, we can solve \eqref{eq:leading} for
\(c,T_3,T_2,G,v_0,a_0,b_0\) successively, with nonzero diagonal
derivatives. Equation~\eqref{eq:monic} gives \(C_5\). For simple
nonzero real roots, an arbitrarily small change in \(C_3\) ensures
\(G\ne0\) and preserves these properties. By Lemma~\ref{lem:weighted},
the eight roots in the scaled variable tend to the perturbed roots
as \(\delta\downarrow0\). Taking a diagonal sequence gives the
prescribed limit.

This suffices also for repeated or zero entries of \(\xi\).
Indeed the real hypersurface \(F=0\) is smooth away from the origin.
If \(\nabla F=0\), summing its components yields
\(750p_2=582p_1^2\). For a nonzero real vector we then have
\(p_1\ne0\), and each \(y=\xi_i/p_1\) satisfies
\(125y^2-25y-9=0\). Eight choices of the roots
\((5\pm\sqrt{205})/50\) cannot sum to one. No coordinate
hyperplane or diagonal contains a relatively open part of the
smooth hypersurface, since \(F\) does not vanish identically on
any of those hyperplanes. Thus one can approximate any nonzero
real point by points with distinct nonzero entries, rescaling
by the maximum modulus.

Normalization multiplies the roots by a common positive factor
bounded above and away from zero. We can approximate the normalized
pairs arbitrarily closely by rational cubic pairs on the same
face \(\|A\|=1\), since \(B\to0\). The simple nonzero roots
persist. The last assertion of Theorem~\ref{thm:cubic} excludes
any others apart from the isolated origin.

Here are five root lists for \(\Phi\), with \(NG/E\) from \eqref{eq:leading}.
\begin{equation}\label{eq:integers}
\begin{array}{r|rrrrrrrr|r}
 \#\{\xi_i>0\} &\multicolumn{8}{c|}{\text{roots}}& NG/E\\ \hline
 4&-11&-9&-5&-4&2&8&9&10&4050\\
 5&-7&-3&-1&1&5&9&10&11&67975/32\\
 6&-5&-1&1&3&4&5&7&11&-50325/32\\
 7&-1&1&2&4&5&8&15&16&-6000\\
 8&1&2&4&5&8&19&30&31&-97050
\end{array}
\end{equation}
Direct substitution gives \(F=0\) in every row. Use the rational
parameters determined by \eqref{eq:leading}. To avoid any algebraic
inversion in \eqref{eq:weights}, set
\[
      h=\delta^4 T_2/N,\qquad
      w=1/7-(105105/7168)\delta^2 T_3 .
\]
By \eqref{eq:moving} this changes \(m_3\) only by
\(O(\delta^4)\), leaving \(\Phi\) unchanged. For all sufficiently
small positive rational \(\delta\) the coefficients in
\eqref{eq:means}, \eqref{eq:adapt} are rational and the roots
persist. Reflection of the state gives the other counts.
\end{proof}
\subsection{Sharp separation and multiplicity}
The least possible asymptotic spread on one sign occurs at a
configuration with seven equal entries. The corresponding multiple
root can also be realized before taking the limit.

\begin{corollary}\label{cor:seven}
Let \(\tau\in(3,4)\) be the unique positive root of
\[
               \Pi(t)=21t^3-59t^2-38t-172.
\]
For eight nonzero roots of one sign as in Theorem~\ref{thm:cluster},
\[
        \liminf\frac{\max_i |r_i|}{\min_i |r_i|}\ \ge\ \tau ,
\]
with equality attainable even for simple roots.
The sharp uniform bound on the multiplicity of a sufficiently
small nonzero real closed solution of a normalized cubic noncenter
is seven.
\end{corollary}

\begin{proof}
By homogeneity and oddness consider \(F\) on \([1,t]^8\)
for \(1<t\le4\). In each variable the derivative is quadratic
with positive leading coefficient and negative constant term,
since \(21(\sum_{j\ne i}\xi_j)^2<375\sum_{j\ne i}\xi_j^2\).
Thus the maximum occurs at a vertex. With \(k\) entries equal
to \(t\) and \(l=8-k\) equal to 1, the value is
\[
 k(1250-375k+7k^2)t^3-kl(375-21k)t^2
       -kl(375-21l)t+l(1250-375l+7l^2).
\]
For \(k=1\) this is \(42\Pi(t)\). For \(k=2,3\) it has one
positive root and is still negative at \(4\). For \(k=0,4\)
it is negative, and for \(k>4\) it decreases from a negative
value at \(1\). Theorem~\ref{thm:cluster} gives the bound
and attains its limit at the rescaling of
\((1,\ldots,1,\tau)\). In particular eight coincident small
nonzero roots are impossible.

For sharpness of the multiplicity take
\(\Phi/(5E/8)=(z-1)^7(z-\tau)\) in \eqref{eq:leading}.
We check \(G\ne0\) to permit the use of the original displacement.
For the coefficients of \((z-1)^7(z-t)\), set
\(c=3C_7/10,\ T_3/E=5(C_6-58c^2/15)/4\).
Modulo \(\Pi(t)\) we find
\[
 \frac{NG}{E}=\tfrac58(C_3-2c C_4)+2c^3 T_3/E
 \equiv-\frac{38778t^2-32083t+74097}{54880},
\]
whose numerator has negative discriminant.

The differential of the first seven Taylor coefficients at \(z=1\)
on the monic family \eqref{eq:monic} is invertible here.
Indeed a variation in the kernel would be a multiple of
\((z-1)^7\), the direction of varying \(t\). This direction
is transverse to \eqref{eq:monic} because \(\Pi'(\tau)\ne0\).
Using the seven independent parameters of \eqref{eq:leading},
the implicit function theorem now preserves the seven vanishing
coefficients of \(I(\delta z)/(\gamma\delta^8)\) for small
positive \(\delta\). The next coefficient stays nonzero.
After normalization we have a root of multiplicity seven
and a simple root of the same sign, as claimed.
\end{proof}

\input{fixed}
\input{explicit}

%% file: fixed.tex
\subsection{Holding one coefficient fixed up to a scalar}

We ask how many small nonzero real roots can occur when
one coefficient is restricted to a line through the origin.

\begin{proposition}\label{prop:fixed}
For each nonzero real polynomial \(g\) of degree at most three
on \([-1,1]\) there is a radius \(\rho_g>0\) with the following
properties for all normalized cubic noncenters. Count real zeros
of \(D\) in \(|r|<\rho_g\) with multiplicity.

If \(A\in\R g\), there are at most six real zeros, including
any zero at the origin. The same holds if \(B\in\R g\) and
\(g\notin\R L'\). If \(B\in\R g\) and \(g\in\R L'\), then
\(D(0)=0\) and there are at most seven nonzero real zeros.

Six simple nonzero roots occur for \(A\in\R g\) with \(g=-W'/4\),
and seven for \(B\in\R g\) with \(g=L'\). In both examples
the roots can be arbitrarily close to zero.
\end{proposition}

\begin{proof}
Suppose seven real zeros of \(D\) approach zero along normalized
noncenters with the same prescribed line. On a subsequence as in
Proposition~\ref{prop:radius}, the limit of \(I/\Delta\) has order
eight by \eqref{eq:k10}, hence so does that of \(D/\Delta\) by
\eqref{eq:inverseunit}. By Rouch\'e's theorem eight roots approach
zero, all real by conjugation. Their largest modulus \(\eps\) is
positive since \(D\) has order at most six. By the necessity proof
of Theorem~\ref{thm:cluster}, \eqref{eq:weights} at scale \(\eps\)
gives a real-rooted limit \(\Phi\) with a root of modulus one.

\textbf{Prescribed \(A\).}
The fixed line \(\R g\) contains the nonzero limit of \(A\),
a multiple of \((M\pm V/7)'\) by \eqref{eq:extreme}. Thus
\(a=0\) and \(Q\in\R(M\pm V/7)\) throughout the sequence, so
\(T_2=T_3=a_0=0\). The limiting \(c\) cannot vanish, since
\(C_7=C_6=0\) would imply \(p_2=0\).
Substituting \(z=-c x\) and making the polynomial monic gives
\begin{equation}\label{eq:fixedA}
 f(x)=x^8-\tfrac{10}3 x^7+\tfrac{58}{15}x^6-\tfrac85x^5+
                       l x^3+b_2 x^2+d .
\end{equation}
If all roots were real, \(J=f'/x\) and \(J'\) would be
real-rooted. But
\[
 \begin{aligned}
 J'&=\tfrac2{15}x^2(360x^3-875x^2+696x-180)+3l,\\
 J''&=\tfrac8{15}x(10x-3)(45x^2-74x+30).
 \end{aligned}
\]
By interlacing, \(J'(0)\ge0\) and \(J'(y)\le0\) at the last
critical point \(y=(37+\sqrt{19})/45\). The cubic in \(J'\)
at \(y\) equals \(26/3-422y/45>0\), a contradiction.

\textbf{Prescribed \(B\).}
Write \(B=\lambda g\). As \(\gamma=O(\lambda)\) in
\eqref{eq:adapt} and \(b/\gamma\to0\), the mean of \(g\)
must vanish. Thus \(D(0)=0\) and at most seven roots can be
nonzero. Write
\[
 P=\lambda(jM+kV+lL),\qquad
        u=\lambda j/q,\quad v=\lambda k-uw,\quad
        \gamma=\lambda l-uh-77v/4 .
\]
If \(j=0\), then \(k=0\) since \(v/\gamma\to0\), as desired.
If \(j\ne0\), then \(\gamma/u\) stays bounded, and
\(k/j-w/q=O(\eps^6)\) by \eqref{eq:weights}. Hence
\(k/j=\pm1/7\). Since \(h=O(\eps^4)\), \eqref{eq:moving}
gives \(m_3=O(\eps^4)\), so \(T_3\to0\). Again the limiting
\(c\) is nonzero, by \(p_2>0\). Thus \(\lambda\) is of order
\(\eps\), and \(\gamma=O(\eps^5)\) implies \(l=0\).
It follows that \(NG+cT_2\to0\), since
\(N(\gamma+uh)=-77Nv/4\).

Substitute \(z=-cx\), remove the zero root and make the result monic.
We would have a real-rooted polynomial
\[
      f(x)=x^7-\tfrac{10}3x^6+\tfrac{58}{15}x^5-\tfrac85x^4+
                           r x^3+s x+t .
\]
Consequently the quartic
\[
       f''/x=\tfrac2{15}xD_0(x)+6r,\qquad
             D_0(x)=315x^3-750x^2+580x-144
\]
is real-rooted. Its derivative has roots in \((0,3/10)\),
\((3/5,7/10)\), \((9/10,1)\) by substitution. Since
\(D_0>0\) on \([3/5,1]\) by its derivative
\(5(3x-2)(63x-58)\) and the values at \(3/5,58/63\),
the last minimum implies \(r<0\). The quartic then has one
negative root \(a\). Its third root \(b\) lies in \((3/5,1)\),
and \(-a<b\), since the quartic is larger at \(-b\) than at \(b\).
In the ordered list of zeros of \(f''\), \(a,b\) are first and
fourth. Interlacing requires \(f'(a)\le0\le f'(b)\).
In fact \(f'(a)>f'(b)\), since
\[
 f'(x)=x^3(7x^3-20x^2+\tfrac{58}3 x-\tfrac{32}5)+3rx^2+s
\]
and the cubic in parentheses is increasing and negative up to \(1\).
This excludes \(j\ne0\).

\textbf{Attainment.}
To fix \(A\), take \(c=-1\), \(T_2=T_3=a_0=0\).
The signs of \eqref{eq:fixedA} alternate for the following data.
\begin{equation*}\tag{9.8a}\label{eq:testA}
 \begin{aligned}
 (l,b_2,d)&=(10^{-2},10^{-4},-10^{-10}),\\
 x&=-1,-1/25,-7/1000,0,1/50,1/2,2 .
 \end{aligned}
\end{equation*}
This gives three simple roots on each sign since eight real roots
are impossible. To fix \(B\) use \(c=v_0=b_0=0\) and the octic
\begin{equation*}\tag{9.8b}\label{eq:testB}
 \begin{aligned}
 &x\big(x^3(x^2-1)(x^2-4)+x^2/10-10^{-6}\big),\\
 &x=-3,-3/2,-1/10,-1/50,0,1/10,3/2,3 .
 \end{aligned}
\end{equation*}
The factor in parentheses alternates at these points, giving
three positive and four negative roots.
Both choices are available by \eqref{eq:leading}, with \(G\ne0\)
since \(C_3\ne0\) and \(cT_2=0\). In the first case \(Q=Q_*\)
is fixed, in the second \(B=\gamma L'\).
The roots persist for small positive \(\delta\).
All eight complex roots are then in the common disc after
normalization. The last assertion of Theorem~\ref{thm:cubic}
excludes any further real solutions except zero.
\end{proof}

%% file: explicit.tex
\subsection{An explicit rational scale for all the sign distributions}

We now prescribe the numbers \(i,j\) of positive and negative
solutions for every \(i+j\le8\). The construction uses a simple
root at zero in the divided displacement when \(i+j\) is odd.
For \(i+j=8\) use \eqref{eq:integers}, negating all entries
if necessary. For \(i+j=7\) use the following lists and their
negatives.
\begin{equation}\label{eq:sevenlist}
\begin{array}{c|rrrrrrrr}
 i & \multicolumn{8}{c}{\text{roots}}\\ \hline
 4&-8&-7&-6&0&1&5&6&9\\
 5&-6&-2&0&1&10&14&16&17\\
 6&-1&0&1&4&5&10&15&16\\
 7&0&1&2&4&5&8&13&17
\end{array}
\end{equation}

For \(n=i+j\le6\), form a list of six roots from
\begin{equation}\label{eq:sixlist}
     1,\ldots,i,\qquad -1,\ldots,-j,\qquad
     \pm k\sqrt{-1}\quad(1\le k\le\lfloor(6-n)/2\rfloor),
\end{equation}
omitting empty ranges and including zero for odd \(n\).
Here we use \eqref{eq:cone} as a polynomial on \(\mathbb C^8\).
By Newton's identities, \(F=0\) is equivalent to \eqref{eq:monic}
also for lists containing conjugate pairs.
Let \(s\) be the sum of the six entries and \(F_0\) the value
of \(F\) after adjoining \(18,18\). Replace these last two entries by
\[
            18\pm\sqrt{-b_*},\qquad
                b_*=F_0/(108000-750s).
\]
Indeed this changes \(F\) by \((750s-108000)b_*\).
In all 28 cases \(6<b_*<80\) by direct substitution.
For \eqref{eq:sevenlist} substitution in \eqref{eq:cone}
gives zero as well.
Thus the 45 lists give monic rational octics with \(F=0\),
roots separated by at least one and of modulus at most 31.

\begin{proposition}\label{prop:explicit}
For each of the 45 lists and for the octics of
\eqref{eq:fixedA} with \eqref{eq:testA} and of \eqref{eq:testB},
take \(q=1,\ Q_*=-W/4\). Determine the parameters of
\eqref{eq:weights} by equating \(\Phi/(5E/8)\) to the chosen polynomial. Set
\begin{equation}\label{eq:rational}
   \delta=10^{-160},\qquad w=1/7+\delta^2w_2,\quad
       w_2=-105105T_3/7168,\qquad h=\delta^4T_2/N
\end{equation}
in \eqref{eq:adapt}. The rational pair \eqref{eq:means} so obtained
has exactly \(i\) positive and \(j\) negative solutions, all
hyperbolic, and the isolated origin. Here \((i,j)=(3,3)\) for
\eqref{eq:testA} and \((3,4)\) for \eqref{eq:testB}.
For each of the 45 lists
there is one initial value within \(\delta/4\) of \(\delta\xi\)
for each nonzero real entry \(\xi\). These counts hold for
every \(0<\delta\le10^{-160}\).
\end{proposition}

\begin{proof}
We work before state normalization. In \eqref{eq:rational}
we allow \(\delta\) to vary and use \(T_3\) as the target coefficient
of \(\delta^2\) in \(m_3\). By \eqref{eq:moving} the higher terms
in \(m_3\) do not affect \(\Phi\).
In all cases \(|G|>10^{-4}\), and
\[
        c,\ w_2,\ T_2/N,\ G,\ v_0,\ a_0,\ b_0
\]
have absolute values below \(10^5\) by substitution. Put
\(d_0=10^{-8}\), \(R=10^{-4}\), \(\rho=10^{-8}\).
For complex \(|\delta|\le d_0\), uniformly on the real time interval,
\[
    |A-Q_*'|\le10^8|\delta|^2,\qquad |B|\le10^8|\delta|,
               \qquad Q_*=-W/4 .
\]
Indeed \(|Q_*'|\le20,\ |L'|\le6,\ |V'|\le120\).

\noindent\textbf{The small disc.}
For \(|x|\le R\) the backward solution defining \(J(1,x)\) stays
within \(2R\), since \(2(21(2R)^3+(2R)^2)<R\).
The function \(\mathcal I(x,\delta)=I(x)/\gamma\) is holomorphic on this
closed bidisc. To see the division, regard \(\gamma\) temporarily
as an independent parameter in \eqref{eq:weights}. At \(\gamma=0\)
the return is the identity. By the maximum principle on the two
circles,
\[
       |\mathcal I|\le\frac{3}{R\,10^{-4}d_0^5}<10^{49}=:M_0 .
\]
The first variation at \(u=0\) in Lemma~\ref{lem:weighted}
gives \(\mathcal I(x,0)=-\int L'\sqrt{1-2Q_*x^2}\).
Since \(0\le-2Q_*\le8\), the error from replacing \(\mathcal I(x,\delta)\)
by \((5E/8)x^8\) on \(|x|=\rho\) at \eqref{eq:rational} is at most
\[
       12\frac{(8\rho^2)^5}{1-8\rho^2}
              +2M_0\delta/d_0<|5E/8|\rho^8 .
\]
Here we used the binomial series at \(\delta=0\) and Cauchy's
estimate in \(\delta\). Thus there are eight zeros with multiplicity.
For \(|z|\le32\) we can apply the same estimate to
\(\mathcal I(\delta z,\delta)\), since \(32d_0<R\). By
\eqref{eq:leading} its series starts with \(\delta^8\Phi(z)\), so
\[
    |\delta^{-8}\mathcal I(\delta z,\delta)-\Phi(z)|
                      \le 2M_0\delta/d_0^9<10^{-38}.
\]

For the 45 lists the monic polynomial has modulus at least
\(4^{-8}\) on each circle \(|z-\xi|=1/4\) around a root.
Rouch\'e's theorem gives one simple zero in each disc. The
discs centered on the real axis contain real zeros by conjugation,
and \(b=0\) preserves the root at zero whenever prescribed.

For prescribed \(A\), the six brackets of \eqref{eq:fixedA}
at the points of \eqref{eq:testA} persist, as does a conjugate
pair of nonreal roots. Indeed write the monic polynomial
\eqref{eq:fixedA} at \(x=1+43i/100+v/100\) as \(\sum a_jv^j\).
Direct expansion gives \(\Re a_1>6/1000\) and
\(\sum_{j\ne1}(|\Re a_j|+|\Im a_j|)<3/1000\).
Apply Rouch\'e's theorem on \(|v|=1\). For prescribed \(B\),
split the list in \eqref{eq:testB} at zero, using \(-10^{-5}\)
and \(10^{-5}\) on the respective sides. The octic then has seven
brackets away from zero, and \(b=0\) preserves a zero of \(I\)
at zero. In both examples the monic values at the real test points
used for the brackets have modulus \(>10^{-12}\). This accounts
for eight zeros in every case.

\noindent\textbf{The remaining real domain.}
For a closed solution with \(|x(-1)|\ge\rho\) put
\(y=1/x,\ a_*=y(-1)^2\le10^{16}\). Until \(|y|=2\cdot10^8\),
integration of \((y^2)'=-2A-2By\) gives
\[
 \big|y^2-(a_*-2Q_*)\big|
 \le 4\cdot10^8(\delta^2+2\cdot10^8\delta)<10^{-142},
\]
excluding any such exit. Thus \(|y|\) differs from
\(\sqrt{a_*-2Q_*}\) by at most \(10^{-71}\).
In \eqref{eq:exact} we now have
\(B-uA=\gamma L'+v U'+b-ua\), with \(U=1-t^2\)
as in \eqref{eq:basis}. Since \(|u|\le10^5\delta\) and
\(\max(|a|,|b|,|v|)\le10^5|\gamma|\delta^6\),
division by \(\gamma\) yields
\[
              \left|\int L'\sqrt{a_*-2Q_*}\right|<10^{-68}.
\]
Put \(s=-2Q_*=W/2\). Since \(Y=2662s\) and the pushforward
of \(W'\dd t\) vanishes, the measure \(\mu=s_*(L'\dd t)\)
has density \((2/77)g(2662s)\) by \eqref{eq:extdensity}.
By \eqref{eq:extmom} and \eqref{eq:moving}, every monic quartic
has integral \(16E\) against \(\mu\). Interpolate \(\sqrt{a_*+s}\)
at the four sign changes of this density as in Lemma~\ref{lem:endpoint}.
The product of the four linear factors has the sign of the density
up to an overall sign. The absolute fourth divided difference is
at least \((5/128)(a_*+8)^{-7/2}\) in the interior. Hence
\[
        \left|\int L'\sqrt{a_*-2Q_*}\right|
           \ge \tfrac58|E|(10^{16}+8)^{-7/2}>10^{-60}.
\]
This contradiction proves the full counts. The rational checks
are in \texttt{verify/families.py}. The file
\texttt{verify/evaluated.py} checks the estimates independently for
the evaluated coefficients.
\end{proof}

%% file: neighborhood.tex
\section{A full neighborhood with at most nine closed solutions}
\label{sec:neighborhood}

The condition on the number of small roots in Section~\ref{sec:boundary}
selects a limiting direction of the perturbation. We now allow every
direction at the center \(Q_*=-W/4,\ B=0\) from \eqref{eq:extpoly}.
Since \(Q_*<0\) in the interior, limiting solutions can have
poles only at the endpoints. We use the initial reciprocal to
control the derivative of a matching equation there.

\subsection{Three integrals for the derivative}
For \(y\ge0\) define
\begin{equation}\label{eq:kernelbasis}
 (K_0,K_1,K_2)(y)=
       \int_{-1}^1\frac{(1,U',L')}{\sqrt{y^2+W(t)}}\dd t ,
\end{equation}
where \(U,L\) are as in \eqref{eq:basis}. The improper integrals
at zero converge since the endpoint zeros of \(W\) are simple.
Write \(\mathcal W_j\) for the Wronskian of the first \(j\)
functions, with derivative orders \(0,\ldots,j-1\).

\begin{lemma}\label{lem:wronskians}
The functions in \eqref{eq:kernelbasis} extend analytically through
\(y=0\) and satisfy \(\mathcal W_2>0,\ \mathcal W_3<0\) on
\([0,\infty)\). Every nontrivial real linear combination has
at most two zeros there, with multiplicity.
\end{lemma}

The proof of the inequalities is given in Appendix~\ref{sec:wronskians}.
For the zero count, \(K_0>0\) and \((K_1/K_0)'=\mathcal W_2/K_0^2\).
The derivative of \((K_2/K_0)'/(K_1/K_0)'\) is
\(K_0\mathcal W_3/\mathcal W_2^2\), so the assertion follows
by division and Rolle's theorem.

To combine the counts on the two signs we need a value estimate.
For
\(f=\beta+\nu U'+\zeta L'\ne0\) put
\begin{equation}\label{eq:rootshape}
      F_f(y)=\int f\sqrt{y^2+W},\qquad
      H_f(y)=F_f'(y)/y=\beta K_0+\nu K_1+\zeta K_2,
\end{equation}
using continuation at zero. We count zeros of \(H_f\), since
\(F_f'=yH_f\) vanishes automatically at zero.

\begin{lemma}\label{lem:critical}
If \(\beta=0\), then \(H_f\) has at most one zero on
\([0,\infty)\), counted with multiplicity. If \(\beta>0\)
and \(H_f\) has two zeros \(y_1\le y_2\) there, possibly
coincident, then \(F_f(y_2)>0\).
\end{lemma}

\begin{proof}
Set \(X=K_1/K_0,\ Z=K_2/K_0\). Both tend to zero at infinity
since \(\int U'=\int L'=0\). By Lemma~\ref{lem:wronskians},
\(X\) increases with positive derivative and \(Z\) is a strictly
concave function of \(X\) with negative second derivative. Hence
\[
            H_f/K_0=\beta+\nu X+\zeta Z(X)
\]
is affine or has strictly signed second derivative, with limit
\(\beta\) at \(X=0\). If \(\beta=0\), the zero at this limiting
endpoint leaves room for at most one simple finite zero.
If \(\beta>0\) and there are two finite zeros, the function is
strictly convex. On \(X(y_2)\le X<0\) its value is strictly less
than \(\beta\), by the chord to the endpoint. Thus
\(\nu K_1+\zeta K_2<0\) for \(y\ge y_2\). The function
\(F_f-\beta F_1\), where \(F_1=\int\sqrt{y^2+W}\), decreases
strictly there to zero, since \(\int(f-\beta)=0\).
In particular \(F_f(y_2)>\beta F_1(y_2)>0\).
\end{proof}

\subsection{Matching from the two ends}
The two signs give opposite first variations apart from a shared
constant. Taking account of the values and derivatives at large \(y\)
will allow us to combine the two counts.

\begin{proof}[Proof of the upper bounds in Theorem~\ref{thm:neighborhood}]
Fix \(r_0>0\) and suppose there is a sequence of counterexamples
converging to the stated center. We first obtain limiting equations
in two coordinates, then combine their zero counts. Use \eqref{eq:means} and \eqref{eq:adapt}, so
\(Q\to Q_*,\ u\to0\). Set
\[
 \Delta=\max(|a|,|b|,|v|,|\gamma|)>0,\qquad
       (a,b,v,\gamma)/\Delta\to(\alpha,\beta,\nu,\zeta)
\]
after taking a subsequence. Put \(f=\beta+\nu U'+\zeta L'\).
All displacements used below vanish when \(a=b=v=\gamma=0\)
because the coefficients are then proportional with zero means.
They can thus be divided along the sequence by \(\Delta\), with
analytic convergence to the corresponding first variation.

\noindent\textbf{Step 1. The two coordinates.}
Near \(r=0\), variation about \(x=r/\sqrt{1-2r^2Q_*}\) gives
\begin{equation}\label{eq:innerlimit}
         D(r)/\Delta\longrightarrow
                 2\alpha r+\int f\sqrt{1+r^2 W/2}.
\end{equation}
For \(r\ne0\) take \(Y=\sqrt2/|x|\) on sign \(\sigma\).
From each endpoint start with the same \(Y=y=\sqrt2/|r|\)
and shoot to \(t=0\). The scalar equation is
\[
            Y'=-2A/Y-\sqrt2\,\sigma B .
\]
Let \(M_\sigma(y)\) be the squared value from the right minus
that from the left, divided by four. At the center both graphs
are \(\sqrt{y^2+W}\).

For any fixed \(T>0\) these shooting maps extend analytically near
\([0,T]\) for all nearby parameters. Indeed near either endpoint
\(A\ne0\) and we may first solve
\[
               \frac{\dd t}{\dd Y}
                   =-\frac{Y}{2A(t)+\sqrt2\,\sigma B(t)Y}
\]
to a fixed small positive section in \(Y\). This applies for \(y\)
near zero since \(A\) is negative on the left and positive on the
right. The initial-value derivative of this section map vanishes
at \(y=0\), by the zero numerator there. The continuations to the
middle are regular, and for \(y\) bounded away from zero the
original shots are regular as well. For \(y>0\), matching is
equivalent to closure with the same multiplicity, by invertibility
of the half returns. For the proportional pairs, identity extends
to \(y=0\) analytically.

Integration of \((Y^2)'\) on both halves now gives
\begin{equation}\label{eq:outerlimit}
 \frac{M_\sigma(y)}{\Delta}\to
       m_\sigma(y)=2\alpha+\frac{\sigma}{\sqrt2}
                                     \int f\sqrt{y^2+W},\qquad
 \frac{M_\sigma'(y)}{y\Delta}\to
      \frac{\sigma}{\sqrt2}\big(\beta K_0+\nu K_1+\zeta K_2\big).
\end{equation}
The last convergence includes zero since \(M_\sigma'(0)=0\)
throughout the family. The first variations can be computed at
\(y>0\) and then continued to zero.

\noindent\textbf{Step 2. Combining the counts.}
Choose \(T\) large enough that the disc \(|r|\le\sqrt2/T\)
isolates the order at zero in \eqref{eq:innerlimit}, and is
contained in the disc \(|r|<r_0\). We may
increase \(T\) below. Rouch\'e's theorem bounds the number inside by
that order. The rest of the real domain is covered by
\(0<y\le T\). If \(f=0\), then \(\alpha\ne0\), the inner order is
one and the outer limits are constant and nonzero.

For \(f\ne0\) the positive zeros of \(M_\sigma'\) up to \(T\)
are bounded in number by the zeros of \(H_f\) in \([0,T]\)
for all late members, by analytic convergence in
\eqref{eq:outerlimit}. This counts multiplicities and allows
critical points to approach zero. Choose \(T\) beyond all the
zeros of \(H_f\).

If \(\beta=0\), each sign contributes at most two outer zeros
by Lemma~\ref{lem:critical}. Two require
\(M_\sigma(T)M_\sigma'(T)>0\) when both factors are nonzero.
Indeed the sole available critical point must lie between the
two zeros or at a double zero. For \(\alpha\ne0\) the inner
order is one. The limiting values \(m_\sigma(T)\) have the same
sign for large \(T\) since \(F_f(T)\to0\), and their derivatives
are opposite. Thus we have at most \(1+2+1=4\) zeros.
For \(\alpha=0,\ \nu\ne0\) the inner order is two since
\(\int U'W\ne0,\ \int L'W=0\). Each \(m_\sigma\) has leading
term a nonzero multiple of \(1/y\) at infinity. Both final
value-derivative products are negative for large \(T\), giving
at most \(2+1+1=4\) zeros.

Suppose now that \(\beta\ne0\). The inner order is zero.
Replace both \(M_\sigma\) and the limiting vector
\((\alpha,\beta,\nu,\zeta)\) by their negatives if necessary
to have \(\beta>0\). Then \(N_\sigma=\sigma\sqrt2\,M_\sigma/\Delta\)
satisfies
\[
        N_\sigma\longrightarrow F_f+2\sqrt2\,\sigma\alpha .
\]
For large \(T\) each \(N_\sigma\) has positive value and derivative
at \(T\) for all late members. Each has at most two critical points
in \(0<y\le T\), hence at most three zeros. If their combined
count exceeds four along a subsequence, one sign has three zeros
and the other at least two. Thus \(H_f\) has two zeros
\(y_1\le y_2\) on \([0,T]\). On each sign the last positive
critical point tends to the same \(y_2\). If \(y_1<y_2\), the
simple interior zero \(y_2\) persists. If \(y_1=y_2\), even at
zero, there is just one possible limit.

The value at that last critical point must be nonpositive on
each sign. Otherwise all the zeros precede it, so there must be an
earlier critical point by Rolle's theorem. Both critical points
are then simple. The function decreases between them to a positive
minimum and increases strictly before the first, leaving at
most one zero. Passing to the limit on each sign gives
\(F_f(y_2)+2\sqrt2\,\alpha\le0\) and \(F_f(y_2)-2\sqrt2\,\alpha\le0\).
Adding gives \(2F_f(y_2)\le0\), contrary to Lemma~\ref{lem:critical}.

The only remaining case is \(\alpha=\beta=\nu=0,\ \zeta\ne0\).
Lemma~\ref{lem:endpoint} excludes all outer zeros. The inner
order is eight by \eqref{eq:extmom}, and nonreal zeros occur
in conjugate pairs. Thus if more than four real zeros occur,
there are six or eight and all are in \(|r|<r_0\).
\end{proof}
\subsection{Attainment on both scales}
Proposition~\ref{prop:explicit} gives every pair of sign counts
in Theorem~\ref{thm:neighborhood} arbitrarily near the center,
since its coefficient pairs converge to \((Q_*',0)\) through
rational pairs for rational \(\delta\to0^+\). For the outer
bound we can even prescribe two distinct limiting absolute initial
values, each approached from both signs.

\begin{proof}[Attainment of the outer bound in Theorem~\ref{thm:neighborhood}]
Choose \(0<y_1<y_2<\sqrt2/r_0\).
We claim there is \(f=1+\nu U'+\zeta L'\) with
\(F_f(y_1)=F_f(y_2)=0\). The homogeneous system has only the
zero solution. Otherwise \(F_{\nu U'+\zeta L'}\) in
\eqref{eq:rootshape} tends to zero at infinity and has two
finite zeros. Its derivative must then vanish between them and
again after the second, contradicting Lemma~\ref{lem:critical}.
For the inhomogeneous solution both zeros are simple. Otherwise
there would be two positive zeros of \(H_f\) and \(F_f\) would
be nonpositive at the last by Step~2 with \(\alpha=0,\ \beta=1\),
contradicting Lemma~\ref{lem:critical}. Take
\(A=Q_*',\ B=\epsilon f\), with \(\epsilon\to0^+\).
Equation~\eqref{eq:outerlimit} gives two simple roots on each
sign approaching \(\sigma\sqrt2/y_j\) in initial value. These
exhaust the bound of four. The four simple roots also persist
under sufficiently close rational approximation.
\end{proof}

By Theorem~\ref{thm:neighborhood} we can now apply
Proposition~\ref{prop:fixed} on the whole return interval near
this center. For \(B\) the bound depends on the prescribed line.

\begin{corollary}\label{cor:globalfixed}
In a neighborhood of \((Q_*',0)\) as in Theorem~\ref{thm:neighborhood},
consider the nonzero real zeros of \(D\) on the entire return
interval of a noncenter. Each has multiplicity at most seven.
If \(A\in\R Q_*'\), their total multiplicity is at most six.
Both bounds are sharp.

Fix a nonzero real polynomial \(g\) of degree at most three
and put \(S=\operatorname{span}\{Q_*',L'\}\).
In a possibly smaller neighborhood \(\mathcal U_g\) of
\((Q_*',0)\), every noncenter with \(B\in\R g\) satisfies
the following bound on the total multiplicity of its nonzero
real zeros of \(D\).
\[
\begin{array}{c|c}
 \text{condition on }g & \text{upper bound}\\ \hline
 g\in\R L' &7\\
 g\in S\setminus\R L' &5\\
 g\notin S,\ \int g=0 &3\\
 \int g\ne0 &4 .
\end{array}
\]
In each of the first two rows the bound is attained for every
\(g\) in that row. In each of the last two rows it is attained
for some \(g\) in the indicated class.
\end{corollary}

\begin{proof}
The normalizing factor is less than four nearby. Choose \(r_0\)
below one fourth of the applicable local radii in
Corollary~\ref{cor:seven} and Proposition~\ref{prop:fixed}.
For more than four real zeros of \(D\) these bounds then apply
to the entire count. If \(g\in S\setminus\R L'\), then
\(D(0)=0\), so at most
five of the six possible real zeros are nonzero.

For fixed \(g\notin S\), a sequence of noncenters tending to
\((Q_*',0)\) with \(B\in\R g\) and more than four real zeros
of \(D\) would require \(\alpha=\beta=\nu=0\) by Step~2 of the
upper bound proof. But \(B=b+uQ'+vU'+\gamma L'\)
and \((b,v)=o(|\gamma|)\). Dividing by
\(\max(|u|,|\gamma|)\) and taking a subsequence gives a nonzero
limit in \(S\cap\R g\), a contradiction. If also \(\int g=0\),
then \(D(0)=0\), leaving at most three nonzero real zeros.

Corollary~\ref{cor:seven} and Proposition~\ref{prop:fixed} give
attainment for multiplicity, prescribed \(A\) and \(g\in\R L'\).

\textbf{Directions in \(S\setminus\R L'\).}
Rescale \(g\) to \(Q_*'+lL'\) and take \(B=ug\).
In \eqref{eq:adapt} set \(q=1,\ h=\delta^4 T_2/N\). Thus
\[
       v=u(1/7-w),\qquad
       \gamma=u(l-h)-77v/4 .
\]
Put \(a=\gamma\delta^7 a_0\). We give choices with
\(m_3=o(\delta^2)\), \(v/(\gamma\delta^6)\to v_0\) and
\(\gamma/\delta^5\to G\ne0\). In each case \(b=0\) and we
will realize a polynomial \(\Phi/(5Ez/8)\) with five simple
real nonzero roots and one nonreal conjugate pair. This suffices
by Lemma~\ref{lem:weighted}.

If \(l\ne0\), choose
\[
              u=\delta^5G/l,\qquad w=1/7-l\delta^6 v_0 .
\]
Since \(c\to0\), the free parameters \(T_2,G,v_0,a_0\) determine
the coefficients of \(z^3,z^2,z,1\), respectively, below \(z^7\).
Take \(z^7-2z^3+z/2+\eta(z^2+1)\) for small \(\eta>0\).
At \(\eta=0\) the cubic \(s^3-2s+1/2\) in \(s=z^2\)
has two positive roots and one negative root, all simple.

If \(l=0\), choose \(T_2\ne0\) and
\[
           u=-\delta,\qquad G=T_2/N,\qquad
                          w=1/7+\delta^{10}G v_0 .
\]
Now \(c=-1\) and \(cT_2+NG=0\). The polynomial is
\[
  z^4(z^3-\tfrac{10}3z^2+\tfrac{58}{15}z-\tfrac85)
                       +r z^3+s z+t ,
\]
where \(r=4T_2/(5E)\ne0,\ s,t\) are freely prescribable.
The cubic in parentheses has positive derivative and one real
root. For small \(\eta>0\) choose \(r,s,t\) by
\[
 -\tfrac85 z^4+r z^3+s z+t
     =-\tfrac85(z+11\eta/6)(z-\eta)(z-2\eta)(z-3\eta).
\]
The quadratic coefficient vanishes as required. The four simple
roots persist on the scale \(z=\eta x\) after adding the terms
of degrees five to seven. The other three roots approach those
of the cubic. Thus five nonzero real roots occur also for \(l=0\).

\textbf{Directions outside \(S\).}
By Lemma~\ref{lem:endpoint}, \(F_{L'}(1)\ne0\), so we can choose
\(g=U'+\zeta L'\) with \(F_g(1)=0\). The zero is simple by
Lemma~\ref{lem:critical}, since \(F_g\to0\) at infinity and
a further critical point is needed after \(1\). Take
\(B=\epsilon g,\ A=Q_*'+\epsilon^2\). There are two outer
zeros by \eqref{eq:outerlimit}, one on each sign. The inner
order in \eqref{eq:innerlimit} is two, and
\(D(0)=0,\ D'(0)=2\epsilon^2\). Hence there is also one simple
real nonzero root near zero.

For nonzero mean take \(g=f=1+\nu U'+\zeta L'\) from the
attainment proof of Theorem~\ref{thm:neighborhood}. This gives
four outer solutions and \(\int g=2\).
\end{proof}

%% file: compression.tex
\section{A comparison of degree \texorpdfstring{\(\sqrt{2d}+O(1)\)}{sqrt(2d) + O(1)}}
\label{sec:compression}

We prove \eqref{eq:compressed} by constructing two families of
circuits. They pass in the same direction near a graph \(z=f(t)\)
after a choice of orientation on each family. They return on opposite
sides of the graph, according to the sign of the reciprocal.
The important degree saving is that a polynomial in \(t,z\) can
restrict to a function approximating a polynomial in \(t\) of
much higher degree.

\subsection{The required returns}
Use the reciprocal brackets of Section~\ref{sec:twoturns} after the
constant change to \(B\), and recall that \(\mu=\int_0^1 B\ne0\).
Set
\begin{equation}\label{eq:liftq}
 q(t)=\int_0^t(B-\mu),\qquad h=v+q,\qquad
                    h'=-\mu-\frac{A}{h-q}.
\end{equation}
Writing \(h'=(-\mu h-(A-\mu q))/(h-q)\) leaves two functions
of time to approximate separately along a graph, \(q\) and
\(A-\mu q\) in \eqref{eq:approx}. We have \(q(0)=q(1)=0\).
The sign of \(h\) at each endpoint is \(\sigma=\sgn v\).
In the interior only \(h-q\) must keep this sign.

We will approximate the map
\begin{equation}\label{eq:factor}
                h(0)\longmapsto \exp(-\sigma\tau/2)h(1)
\end{equation}
for small \(\tau\) of sign opposite to \(\mu\).
All the original brackets persist. Moreover at
\(h(0)=\sigma u/|\tau|\) for fixed \(u>0\),
\(h(1)=h(0)-\mu+O(|\tau|)\), since the solution stays within
bounded distance of its initial value. The displacement of
\eqref{eq:factor} therefore tends to
\(-\mu-\sgn(\tau)u/2\). Taking two values on opposite sides
of \(2|\mu|\) gives an additional bracket on each sign.
Fix \(\tau\) small enough to have all the disjoint brackets.
The graphs for all their initial values stay a positive distance
from the pole in \eqref{eq:liftq}.

\subsection{Two polynomials on a graph}
Let \(n\ge m\ge1\) and suppose that
\begin{equation}\label{eq:numbergraph}
      N=\binom{n+2}{2}-\binom{n-m+2}{2}\ge d+2 .
\end{equation}
Set
\[
    T_0=1+\eta t,\qquad f=T_0^m,\qquad
                L=1+(f(1)-1)t,\qquad k=t(1-t)
\]
with \(\eta>0\) small. On \(z=f(t)\) the monomials
\(T_0^i z^j\), \(i+j\le n,\ 0\le i<m\), give \(N\) different
powers \(T_0^{i+mj}\). For the corresponding exponents \(a\)
the matrix of \(\binom{a}{b}\), \(0\le b<N\), is nonsingular
by polynomial interpolation. For \(b<N\), match the first \(N\)
Taylor coefficients of \(t^b\) by a linear combination of these
powers. Its multipliers are \(O(\eta^{-b})\), and its error in
\(C^1[0,1]\) is \(O(\eta^{N-b})\).

Thus we can choose polynomials \(Q(t,z),A_*(t,z)\) of total degree
at most \(n\) with
\begin{equation}\label{eq:approx}
           Q(t,f(t))\to q(t),\qquad
           A_*(t,f(t))\to A(t)-\mu q(t)
\end{equation}
uniformly as \(\eta\downarrow0\). Subtract an affine function of
\(t\) tending to zero from \(Q\) to have
\(Q(0,f(0))=Q(1,f(1))=0\) exactly.
No uniform bound on the coefficients off the graph is needed.

\subsection{The field and its three legs}\label{sec:legs}
Use two more small positive parameters, \(e\) and \(\delta\).
We first describe the limit \(\delta\downarrow0\) for fixed
\(\eta,e\), then the limits in \(e\) and \(\eta\), in that order.
Put
\begin{equation}\label{eq:compression}
 \begin{aligned}
 u&=z/f,\quad s=z/L,\quad F(u)=(u-1)u(2-u),\quad H=F(u)/e,\\
 G&=F'(s)+\frac{\theta t(z-L)}{L^2},\qquad
               \theta=\frac{\tau L(1)}{\log(1/e)},\\
 V&=(z-f)/e,\qquad W=-\mu s(2-s)V-A_*/L^2.
 \end{aligned}
\end{equation}
In \(0<t<1\) take the field
\begin{equation}\label{eq:slowfield}
     \dot t=L^2 G V-Q,\qquad
     \dot z=\frac{f'}{f} z\dot t-\delta\frac{k'}k L^3 F(s)V+eL^2 W .
\end{equation}
Multiplication by \(kT_0>0\) gives a polynomial field of total
degree at most \(\max\{m+5,n+3\}\). Indeed
\(f'/f=m\eta/T_0\), the degree of \(L^2G\) is at most two
and that of \(L^3F(s)\) at most three. This calculation uses
\(Q\) and \(A_*\) only linearly, without multiplying them by
\(V\).

Use the section \(t=\delta^2,\ |u-1|<1/4\) with coordinate \(H\).
The three legs use the respective inverse branches of \(F\) near
\(1,0,2\). We follow the field with orientation multiplied by
\(\sigma\). The active leg near \(1\) runs from \(t=\delta^2\)
to \(1-\delta^2\). On turning there we use the leg near \(2\)
for \(\sigma=1\) and near zero for \(\sigma=-1\) to travel back.
The left turn returns to the section. In the limit both families
have the same active leg, as shown in Figure~\ref{fig:compression}.
At finite parameters the sign of \(H\) is prescribed only at the
turns and on the outer leg.

\begin{figure}
\centering
\begin{tikzpicture}[x=8.4cm,y=1.32cm,font=\small,>=Latex,
 directed/.style={very thick,postaction=decorate,decoration={markings,
 mark=at position .55 with {\arrow{Latex}}}}]
 \foreach \uy in {0,1,2}{\node[left] at (0,\uy) {\(u=\uy\)};}
 \node[below] at (0,-.03) {\(t=0\)};
 \node[below] at (1,-.03) {\(t=1\)};
 \draw[directed,sea] (1,1)--(1,2);
 \draw[directed,sea] (1,2)--(0,2);
 \draw[directed,sea] (0,2)--(0,1);
 \draw[directed,rust] (1,1)--(1,0);
 \draw[directed,rust] (1,0)--(0,0);
 \draw[directed,rust] (0,0)--(0,1);
 \draw[directed] (0,1)--(1,1);
 \node[sea] at (.5,1.5) {\(\sigma=+1\)};
 \node[rust] at (.5,.5) {\(\sigma=-1\)};
 \node[right,sea] at (1,1.5) {\(\times e^{-\tau/2}\)};
 \node[right,rust] at (1,.5) {\(\times e^{\tau/2}\)};
\end{tikzpicture}
\caption{Limiting legs in \((t,u)\) and the height multipliers
at the right turn. The left turn preserves height in the limit.}
\label{fig:compression}
\end{figure}

On any compact tube of one of the legs with \(\dot t\ne0\)
and \(F'(u)\ne0\), the limiting equation as \(\delta\downarrow0\)
is
\begin{equation}\label{eq:compleg}
           \frac{\dd H}{\dd t}=\frac{F'(u)}{f}
                              \frac{W}{G V-Q/L^2} .
\end{equation}
Indeed \(\dot u=-(\delta/f)(k'/k)L^3F(s)V+(e/f)L^2W\)
and \(\delta\int_{\delta^2}^{1-\delta^2}|k'/k|\dd t\to0\).
Uniform convergence of these legs to the solutions of
\eqref{eq:compleg} on the full limiting time intervals follows
by Gronwall's inequality up to first exit. Section~\ref{sec:legsigns}
verifies \(\sigma(H-q)>0\) on the active leg and \(\sigma H>0\)
at the cuts with uniform margins.
\subsection{The two connections}
We analyze a turn starting at either cut with \(H\) ranging in
a compact subset of \(\sigma H>0\). On the right the input is on
the active branch and on the left it is on the corresponding outer
branch. On the part between the cut and the endpoint put
\[
          x=-\delta\log\big(k(t)/k(\delta^2)\big)\ge0 .
\]
Divide \eqref{eq:slowfield} by \(L^2 V\) and multiply by
\(k/(\delta|k'|)\). This gives the required orientation where
\(\sgn V=\sigma\). Here \(k/(\delta|k'|)=O(\delta)\).
Let \(a\) be the endpoint, \(\gamma=\sgn k'(a)\), and
\[
  R_a(u)=\frac{Q(a,f(a)u)}{L(a)^2 f(a)(u-1)},\qquad
     \lambda_a=\begin{cases}
             0 & a=0,\\
             \tau/\log(1/e)& a=1 .
                 \end{cases}
\]
The quotient \(R_a\) is polynomial by the endpoint conditions.
Since \(f(a)=L(a)\), the resulting vector fields converge to
\begin{equation}\label{eq:turn}
 \dot x=-\gamma\big(F'(u)+\lambda_a(u-1)-e R_a(u)\big),\qquad
                  \dot u=-\gamma F(u).
\end{equation}
For fixed \(\eta,e\) the convergence is uniform on compact sets
of \(x\ge0,\ 0<\sigma(u-1)<1\). The fields are uniformly
Lipschitz there since \(|\dd t/\dd x|=O(\delta)\).

On each such \(u\)-interval use the function
\begin{equation}\label{eq:turnfunction}
   I_a(u)=\log |F(u)|+\lambda_a\operatorname{arctanh}(u-1)
                        -e\int_{1+\sigma/2}^u \frac{R_a(v)}{F(v)}\dd v .
\end{equation}
Then \(x-I_a(u)\) is constant in \eqref{eq:turn}. For small \(e\)
at fixed \(\eta\), \(I_a\) tends to \(-\infty\) at both ends
and has just one critical point, a strict maximum. Indeed
\(FI_a'=F'+\lambda_a(u-1)-eR_a\) tends in \(C^1\) to \(F'\),
which has one simple zero on each interval and is nonzero at the
ends. The limiting passage goes between the two equal levels of
\(I_a\) at \(x=0\), with \(x>0\) in between. The absolute gap
\(|u-1|\) increases on the right and decreases on the left.
The travel time is finite and both cut intersections are transverse.
For fixed small \(e\) the limiting paths from the chosen compact
inputs are contained in a compact subset with \(0<\sigma(u-1)<1\).
Extend the fields to \(x<0\) by their values at \(x=0\).
Continuous dependence at the transverse return to \(x=0\) gives
existence and uniform convergence of the actual cut transitions.

To evaluate the passages as \(e\downarrow0\), compare two trial
heights in compact subsets of \(\sigma H>0\), one on each leg.
The last term of \eqref{eq:turnfunction} at these points is
\(O_\eta(e(1+|\log e|))\), since all zeros of \(F\) are simple.
The hyperbolic arctangent is \(O(e)\) near \(1\) and equals
\((\sigma/2)\log(1/e)+O(1)\) on the outer branch. Hence the
outer value of \(I_a\) minus the active value is
\[
             \log|H_{\rm outer}/H_{\rm active}|
                           +a\sigma\tau/2+o(1).
\]
Bracketing the solution of
\(I_a(u_{\rm outer})=I_a(u_{\rm active})\) in the output height
gives the uniform limits of the two transitions. The right one
multiplies \(H\) by \(\exp(-\sigma\tau/2)\), and the left one
preserves \(H\).

\subsection{Completion of the comparison}\label{sec:legsigns}
On the active leg with bounded \(H\) we have
\(u=1+eH+O(e^3)\) and \(V\to fH\).
Taking first \(e\) and then \(\eta\) to zero in \eqref{eq:compleg},
the denominator \(GV-Q/L^2\) tends uniformly on the reference
tubes to \(H-q\) by \eqref{eq:approx}. The numerator including
\(F'(u)/f\) tends to \(-\mu H-(A-\mu q)\). Thus we have
\eqref{eq:liftq}, with strictly positive speed in \(t\) after
multiplication of the field by \(\sigma\). In particular the
terminal height is separated from zero with the required sign.
On the outer leg \(V\) grows in magnitude like \(1/e\), with
sign \(\sigma\). The term in \(A_*\) gives a vanishing contribution
for fixed \(\eta\), and \(s(2-s)\) tends to zero when we then
let \(\eta\to0\). Thus the change in \(H\) tends to zero and
the oriented speed in \(t\) is negative.

On slightly enlarged tubes we keep \(\sigma(H-q)>0\) on
the active leg and \(\sigma H>0\) at the cuts on both legs.
On the outer leg \(\sigma V\) is positive of order \(1/e\)
and \(G\) is negative and bounded away from zero.
On each tube the leg estimates,
applied up to first exit, exclude exit for sufficiently small
parameters, by continuous dependence for the limiting equation.
The two transitions have the uniform endpoint estimates just
proved on slightly enlarged compact intervals of heights of
the specified signs. Consequently we can choose first \(\eta\),
then \(e\), then \(\delta\) sufficiently small to approximate
\eqref{eq:factor} with all bracket signs preserved.
The orientation is constant along each circuit even when \(V=0\)
on the active part, since the division by \(V\) was confined
to the two turns.

Each circuit meets the section of Section~\ref{sec:legs} just once,
so the isolation argument of Section~\ref{sec:isolating} applies. We
obtain two more limit cycles than the number of selected nonzero
solutions. At most one isolated solution was omitted. Taking
\(m=n-2\) in \eqref{eq:numbergraph}, with
\(\binom{n+2}{2}\ge d+8\), proves \eqref{eq:compressed}.

%% file: negative.tex
\section{Two signs with the quadratic coefficient prescribed}\label{sec:twoB}

We complete Lemma~\ref{lem:four} for \(B=g\).
Putting \(A=-P(P'+g)\) gives the positive solution \(x=1/P\)
when \(P>0\) on \([0,1]\) has equal endpoint values. To implement the words for
the other sign we need a second closed graph for the squared
reciprocal. The main issue is to make these two reference graphs
small at different points with precise control on their shapes.

\subsection{Scales and locations}

Write \(U_+=P^2\) and seek \(U_->0\) such that
\begin{equation}\label{eq:reference}
    U_\sigma'=2P(P'+g)-2\sigma g\sqrt{U_\sigma},
    \qquad U_\sigma(0)=U_\sigma(1),\qquad \sigma=\pm1.
\end{equation}
For a large parameter \(K\), let
\[
 h=q+2,\qquad m=2h,\qquad
 \ell_+=K^{-1/(m-1)},\qquad \ell_-=K^{-3/(2(m-2))}.
\]
Here \(q\) is the even degree bound in Lemma~\ref{lem:four}.
The two identities \(K\ell_+^m=\ell_+\) and
\(K^{3/2}\ell_-^m=\ell_-^2\) will determine the leading terms
at the two types of nodes. On the branch of sign \(\sigma\),
\eqref{eq:reciprocal} gives
\begin{equation}\label{eq:around}
  Z=\frac{x^{-2}-U_\sigma}{\ell_\sigma^2},\qquad
  Z'=-\frac{2\sigma g}{\ell_\sigma}
             K_2\left(Z,\frac{\sqrt{U_\sigma}}{\ell_\sigma}\right).
\end{equation}
The two references are coupled through
\begin{equation}\label{eq:coupled}
    Y=\frac{U_--P^2}{2K},\qquad
    Y'=g\left(\frac PK+\sqrt{(P/K)^2+2Y/K}\right).
\end{equation}
If \(P/K\to H\ge0\) and \(Y\) stays bounded, then
\(Y'\to2gH\). We arrange that the limiting primitive is positive
where \(P\) is small and negative where \(U_-\) is small.

In each selected interval of strict sign choose a smaller open
interval about a point \(y\) for the concentration of mass.
If \(g<0\) on the left, the order in increasing time is
\[
 \underbrace{+\text{ nodes},\quad\text{mass},\quad-\text{ nodes}}_{\text{left interval}}
 \qquad
 \underbrace{-\text{ nodes},\quad\text{mass},\quad+\text{ nodes}}_{\text{right interval}} .
\]
For \(g>0\) on the left interchange the node signs.
Keep the nodes a fixed positive distance from the smaller intervals.
Within each group place the maps in the direction of traversal
\(\epsilon_i=-\sigma_i\sgn g(t_i)\), as required by \eqref{eq:around}.

We need a polynomial \(H_\lambda\) of degree \(O_g(Lm)\), affine
in \(\lambda\) near zero and positive on \([0,1]\) except for zeros
of exact order \(m\) at the nodes \(t_i\). We require \(H_\lambda(0)=H_\lambda(1)>0\)
and, for some constant \(C\),
\begin{equation}\label{eq:G}
\begin{gathered}
 G_\lambda(t)=\int_0^t gH_\lambda,\qquad G_0(1)=0,\qquad
 \partial_\lambda G_\lambda(1)\ne0,\\
             \sigma_i(C+2G_0(t_i))>0
\end{gathered}
\end{equation}
where \(\sigma_i\) is the prescribed sign of the \(i\)-th node.
To construct \(H_\lambda\), put \(D=\prod_i(t-t_i)^m\).
For each center \(y\) take
\[
             D(t)t(1-t)(1-(t-y)^2)^p
\]
and normalize its integral against \(|g|\) to one. For
\(p=O_g(Lm)\) we can ensure that the mass outside the small interval
is less than \(1/100\). Indeed on a still smaller closed interval
of positive length we have \(D\ge\rho^{Lm}\), \(t(1-t)|g|\ge c_1>0\)
and \(1-(t-y)^2\ge b_1\), with \(\rho>0\) and \(b_1\) strictly larger
than the supremum of this last base outside the small interval.
All these constants can be fixed in terms of \(g\) alone, and
\(D\le1\) on \([0,1]\).

Write \(M_L,M_R\) for the polynomials normalized at the left and
right centers. For small \(\delta,\chi>0\) take
\[
 H_\lambda=\chi\left(M_L+(d_0+\lambda)M_R+
             \delta D\left(\frac{1-t}{D(0)}+\frac{t}{D(1)}\right)\right).
\]
The signed masses differ from their respective signs by at most
\(1/50\). Thus \(G_0(1)=0\) determines \(d_0\) close to one, and
\eqref{eq:G} holds with \(C\) equal to \(\chi\) times the opposite
of the left sign. Denote the coefficients of \((t-t_i)^m\) by
\(\kappa_i(\lambda)>0\).

\subsection{The polynomial and the negative shots}

Let \(c_i,Q_i\) be the data of the words, with \(Q_i>0\) after
an arbitrarily small positive constant addition. For
\(r=t-t_i\) write
\[
 w_i=\frac{c_i}{2|g(t_i)|},\qquad s=\frac{\epsilon_i r}{w_i\ell_{\sigma_i}},
                    \qquad P=K H_\lambda+J.
\]
Use the unique Hermite interpolant \(J\) of degree at most \(Lm+1\)
vanishing at the endpoints and specified through order \(m-1\)
at every node as follows. At a positive node take the Taylor
polynomial of \(P\) through that order to be \(\ell_+ Q_i(s)\).
At a negative node introduce an independent \(R_i>0\) close to
\[
                 R_i^0=\sqrt{-2(C+2G_0(t_i))}.
\]
Prescribe the value and derivative by
\begin{equation}\label{eq:localdata}
\begin{gathered}
 b_i=\sqrt{2R_i\kappa_i(\lambda)w_i^m},\qquad
 L_i(t)=\ell_- (Q_i(s)+b_i s^h),\\
 P(t_i)=\sqrt K R_i,\qquad
 P'+g=\frac{L_i(L_i'-g)}{\sqrt K R_i}\pmod{r^{m-1}}.
\end{gathered}
\end{equation}
This choice will allow a shot of \eqref{eq:reference} starting
at \(U_-(t_i)=L_i(t_i)^2\) to follow \(L_i^2\) on the scale \(\ell_-\).

All subsequent estimates as \(K\to\infty\) are uniform for parameters
\((\lambda,(R_i^2)_i)\) in a sufficiently small closed ball about
\((0,((R_i^0)^2)_i)\), with \(\chi\) fixed.
In degree \(j\le m-2\) the coefficients on the right of
\eqref{eq:localdata} are
\[
          O(\ell_-^{1-j}/\sqrt K)=O(K\ell_-^{m-1-j}).
\]
The positive-node data are \(o(K)\) as well, so \(J=o(K)\)
coefficientwise by linearity. Thus \(P/K=H_\lambda+o(1)\), and
at a positive node
\begin{equation}\label{eq:plusprofile}
 P=\ell_+ Q_i(s)+Kr^m(\kappa_i(\lambda)+O(r)+o(1)).
\end{equation}
In particular \(P\ge c_2(\ell_++K|r|^m)\) near this node, with
\(c_2>0\).

At a negative node, the coefficient of \(r^{m-1}\) in
\(L_i L_i'/(\sqrt K R_i)\) is
\[
        \frac{h b_i^2\ell_-^{2-m}}{w_i^m\sqrt K R_i}
                   =m K\kappa_i(\lambda).
\]
Every coefficient of \(gL_i/(\sqrt K R_i)\) is
\(O(\ell_-^{1-h}/\sqrt K)=O(K^{1/4})\), and \(L_i L_i'\) has
degree \(m-1\). Thus the untruncated right side in
\eqref{eq:localdata} and \(P'+g\) both have coefficient
\(mK\kappa_i(\lambda)+o(K)\) at degree \(m-1\) and \(O(K)\)
coefficients above it, using \(P=KH_\lambda+J\), \(J=o(K)\).
Hence on
\(|r|\le M\ell_-\) for any fixed \(M\),
\begin{equation}\label{eq:minusprofile}
 \frac{P}{\sqrt K}=R_i+o(1),\qquad
       P(P'+g)=L_i(L_i'-g)+o(\ell_-).
\end{equation}
Indeed the derivative prescription has error
\(o(K\ell_-^{m-1})=o(\ell_-/\sqrt K)\), and \(L_i=O_M(\ell_-)\),
\(L_i'=O_M(1)\).
On \(M\ell_-\le |r|\le r_0\) we have
\begin{equation}\label{eq:annulus}
 P'+g=m K\kappa_i(\lambda)r^{m-1}
             (1+O(\ell_-/|r|+|r|)+o(1)),\qquad
 P\asymp\sqrt K+K|r|^m .
\end{equation}
The first estimate follows by summing the bounds on the lower
coefficients. Integrating outwards gives the second for large fixed
\(M\), small fixed \(r_0>0\) and all sufficiently large \(K\).
It follows that \(P>0\) on \([0,1]\).

Shoot \(U_-\) from each negative node in both directions.
On \(|r|\le M\ell_-\) we obtain
\begin{equation}\label{eq:tracking}
             U_-/\ell_-^2=(Q_i(s)+b_i s^h)^2+o(1).
\end{equation}
In fact, by \eqref{eq:minusprofile}, substitution of \(L_i^2\) in
\eqref{eq:reference} has residual \(o(\ell_-)\), hence \(o(1)\)
in the scaled equation. In scaled variables the target stays
uniformly away from zero, so continuous dependence applies.

Beyond this interval a lower barrier is
\[
                c_3 ( K^{3/2}|r|^m+K^2|r|^{2m}).
\]
At \(|r|=M\ell_-\) the barrier lies strictly below \(U_-\)
by \eqref{eq:tracking} for sufficiently small \(c_3>0\), since
\(b_i\) is bounded below. By \eqref{eq:annulus},
\[
        \sgn(r)P(P'+g)\ge c_4(\sqrt K+K|r|^m)K|r|^{m-1}
                      \qquad (c_4>0).
\]
At contact, the outward derivative of the barrier divided by this
lower bound is \(O(c_3)\). The corresponding quotient for
\(2|g|\sqrt{U_-}\) is
\(O(\sqrt{c_3}((\ell_-/|r|)^{h-1}+|r|/\sqrt K))\).
Thus contact is impossible, and throughout the neighborhood
\begin{equation}\label{eq:barrier}
              \sqrt{U_-}\ge c_5\ell_-(1+|r/\ell_-|^h)
                               \qquad(c_5>0).
\end{equation}

\subsection{Matching the references and approximating the words}

We also shoot from the endpoints, starting with \(Y=C\) in
\eqref{eq:coupled}. Choose one cut between each two consecutive
starting points, avoiding all nodes. Continue each shot up to its
adjacent cuts. As long as \(U_->0\), Gronwall's inequality in
\eqref{eq:coupled} bounds \(Y\) uniformly. Consequently
\[
 Y'=2gH_\lambda+o(1),\qquad Y(t_i)=-R_i^2/2+o(1)
                   \quad\text{at negative starting nodes}.
\]
At the central parameters each limiting shot is \(C+2G_0\).
It is strictly positive near each positive node by \eqref{eq:G},
so \(Y>0\) there for parameters sufficiently close to the center
and \(K\) large. Near negative nodes we have \eqref{eq:barrier},
taking the neighborhoods small enough to avoid all cuts. Elsewhere
\(H_\lambda\) is bounded below. Hence each shot reaches its cuts.

For the matching argument index just the negative nodes by
\(t_1<\cdots<t_k\), and put \(p=(R_1^2,\ldots,R_k^2,\lambda)\).
At each cut in time order let \(R_K(p)\) record \(Y\) from the
right starting point minus \(Y\) from the left. Subtracting
\(2G_\lambda(t)\) from each shot gives the limiting constants
\[
 a_0=C,\quad a_i=-R_i^2/2-2G_\lambda(t_i)\ (1\le i\le k),\quad
 a_{k+1}=C-2G_\lambda(1).
\]
Thus \(R_K\) converges uniformly to the affine map
\(R_\infty=(a_i-a_{i-1})_{i=1}^{k+1}\), zero at the ball center
\(p_0\). Its derivative is the unit lower bidiagonal matrix with
subdiagonal \(-1\) times \(D_p(a_1,\ldots,a_{k+1})\). The latter
is upper triangular with diagonal \(-1/2\) repeated \(k\) times
and \(-2\partial_\lambda G_\lambda(1)\ne0\) by \eqref{eq:G}.
This includes \(k=0\). The continuous maps
\(p\mapsto p-(DR_\infty)^{-1}R_K(p)\) converge uniformly to \(p_0\)
and hence map the closed ball into itself for large \(K\).
By Brouwer's theorem they have fixed points. These tend to \(p_0\)
and give exact matches with \(U_-(0)=U_-(1)\).

Near a node of sign \(\sigma\), the scaled profile
\(\sqrt{U_\sigma}/\ell_\sigma\) in \eqref{eq:around} converges on
compact \(s\)-intervals, by \eqref{eq:plusprofile} and
\eqref{eq:tracking}, to
\[
   Q_i(s)+\kappa_i(0) w_i^m s^m\quad(\sigma=+1),\qquad
   Q_i(s)+\sqrt{2 R_i^0\kappa_i(0)w_i^m}\,s^h\quad(\sigma=-1).
\]
The coefficient of \(K_2\) in the \(s\)-equation tends to
\(-2\sigma\epsilon_i w_i g(t_i)=c_i\).
The bounds \eqref{eq:plusprofile} and \eqref{eq:barrier} give
the majorant \(C'/(1+s^2)\) used in Lemma~\ref{lem:realization}.
On the opposite sign the square root of the reference is at least
a constant times \(\sqrt K\), and off the node neighborhoods both
are at least a constant times \(K\). Thus the maps converge in
\(C^1\) to the prescribed words with the indicated additions to
their profiles. These additions tend coefficientwise to zero as
\(\chi\downarrow0\), and the original \(Q_i\) still give integrable
majorants. Choosing \(\chi\) first and \(K\) afterwards gives the
required approximation. Since \(\deg P=O_g(Lm)\) and \(m=2(q+2)\),
this proves the remaining assertion of Lemma~\ref{lem:four}.

%% file: wronskians.tex
\section{Signs of the two Wronskians}\label{sec:wronskians}

We prove the inequalities of Lemma~\ref{lem:wronskians}.
For \(y\ge1\) we use convergent series with an explicit tail.
Near zero the derivatives have cancellations between the two
endpoints and the interior. We obtain bounds there by a polynomial
differential system regular at zero. The finite tests below use
rational arithmetic.

\subsection{The interval \texorpdfstring{\(y\ge1\)}{y at least one}}\label{sec:wrlarge}
Write \(h=(1,U',L')\). Since
\(0\le W\le(1-t^2)(11t^2+5)\le8\), for
\(q=8/(8+y^2)\le8/9\) we have
\[
   (K_0,K_1,K_2)=(8+y^2)^{-1/2}H(q),\qquad
   H(q)=\sum_{j\ge0} c_j q^j\int h(1-W/8)^j,\quad
   c_j=4^{-j}\binom{2j}j.
\]
Write \(D_2,D_3\) for the leading Wronskians of \(H\) in \(q\).
The finite sign tests are
\begin{equation}\label{eq:serieschecks}
\begin{aligned}
  [q^j]D_2&<0 &&(0\le j<700), & D_2(0)&<-1/4,\\
  [q^j]D_3&>0 &&(2\le j<700), & [q^2]D_3&>1/20000 .
\end{aligned}
\end{equation}
The first two coefficients of \(D_3\) vanish by \eqref{eq:extmom}.
To check \eqref{eq:serieschecks} start with the polynomial 1,
multiply successively by \(1-W/8\) through power 701, and integrate
against \(h\) using \(\int t^{2i}=2/(2i+1)\), \(\int t^{2i+1}=0\).
Form the determinants by polynomial differentiation and multiplication.
Each coefficient of \(H\) has modulus at most 12. Consequently the
absolute coefficients of both determinants at \(j\) are bounded by
\(6\cdot12^3(j+3)^5\), using at most three derivatives in total
and at most \((j+3)^2\) summands per product. After division by
\(q^2\), each tail from \(j=700\) is bounded by
\[
       10\cdot6\cdot12^3\cdot703^5(8/9)^{698}<10^{-16}
\]
by a ratio less than \(9/10\). Thus \(D_2<0,\ D_3>0\) for
\(0<q\le8/9\). Under the change back to \(y\), the order-\(k\)
Wronskian acquires the factor
\((8+y^2)^{-k/2}(q')^{k(k-1)/2}\). This gives the desired signs.

\subsection{Continuation to zero}
It is convenient to use the column \(I=(I_0,I_1,I_2)^{\mathsf T}\)
with \(I_i=\int t^i/\sqrt{y^2+W}\). Since
\(\int W'/\sqrt{y^2+W}=0\), the change of basis is
\begin{equation}\label{eq:ItoK}
             (K_0,K_1,K_2)=(I_0,-2I_1,4I_0/11-8I_1/77-12I_2/11).
\end{equation}
With \(v=y^2,\ R=v+W\), let \(P_i\) be the remainder of
\(-2t^i/W'\) modulo \(R\) over \(\mathbb Q(v)\), of degree
at most three in \(t\). Define
\begin{equation}\label{eq:pfsystem}
\begin{aligned}
 D&=2(1331v^3+9608v^2+17072v+7168),\\
 b_i&=D\big(P_i(-1)-P_i(1)\big),\\
 \sum_{j=0}^2 T_{ij}t^j&=
           D\big((t^i+P_i W'/2)/R-P_i'\big).
\end{aligned}
\end{equation}
Here the prime denotes the time derivative. Polynomial division
gives entries of \(b,T\) in \(\mathbb Z[v]\) of degree at most two.
Integrating the derivative of \(P_i/\sqrt R\) gives
\[
                    D I_y=b-yT I \qquad(y>0).
\]
In particular the integrals, continuous at zero by dominated
convergence, extend analytically there. On \(0\le y\le1\),
\(D>10^4\), \(\|yT\|_\infty\le4D\) and
\(|D_y|+\|(yT)_y\|_\infty\le100D\), by the sums of absolute
coefficients in \(y\). We use the maximum norm and its induced
matrix norm.

Set \(s=1-y\). We specify the polynomial approximation \(p(s)\)
to \(I(1-s)\). For \(I(1)\) use the series for \(H(8/9)\)
at the start of Section~\ref{sec:wrlarge} through index 701,
replacing \(h\) by \((1,t,t^2)\) and dividing by three. Round to the nearest multiple
of \(2^{-130}\), breaking ties upwards, to get \(p(0)\).
The initial error is at most \(6(8/9)^{702}+2^{-130}<10^{-30}\).
Use
\begin{equation}\label{eq:residual}
        r(s)=D p_s+b-yT p,\qquad y=1-s,\quad v=y^2 .
\end{equation}
For \(j=0,\ldots,299\) solve \([s^j]r=0\) for the coefficient
of \(s^{j+1}\) of \(p\), with all earlier coefficients already
rounded. Round the result by the same rule. Let \(k(s)\) be
\eqref{eq:ItoK} applied to \(p\) and \(d_2,d_3\) its leading
Wronskians in \(s\). For a component \(f\) of \(r,r_s\) check
\(\sum_{j\ge0}|[s^j]f|<10^{-23}\). For components of \(k,k_s,k_{ss}\)
use the bound \(10\) instead. The last check is
\[
 \min_{0\le l\le\deg f}\sum_{j=0}^l[s^j]f>10^{-3}
 \qquad(f=-d_2,d_3).
\]
Summation by parts gives \(-d_2,d_3>10^{-3}\) on \([0,1]\).
The script \texttt{verify/wronskians.py} checks the coefficient
bounds, \eqref{eq:serieschecks} and \eqref{eq:pfsystem}.

For the analytic error \(e=p-I(1-s)\), \eqref{eq:residual}
and Gronwall give
\[
        \|e\|_\infty\le \exp(4)(10^{-30}+10^{-27})<10^{-24}.
\]
Using \(D e_s=yT e+r\) and differentiating once gives
\(\|e_s\|_\infty<10^{-23},\ \|e_{ss}\|_\infty<10^{-20}\).
Thus after \eqref{eq:ItoK} the determinant errors are below
\(18\cdot11^2\cdot10^{-19}<10^{-12}\).
Changing \(s\) back to \(y\) reverses both signs, as required.

%% file: references.tex
\input{disclosure}

%% file: disclosure.tex
\section*{Use of artificial intelligence}
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.

%% file: nine.tex
\section{Four solutions of each sign}\label{sec:nine}

Our first example is a perturbation of the center \(A=P'\), \(B=0\)
with \(P(\pm1)=0\). We control the displacement up to the ends of
the real return interval, where derivatives of the return may be large.
Take \(A=P'\), \(B=\eps b\), where
\[
 P(t)=(1-t^2)(t+p+R(t^2-k)),\qquad
 b(t)=2(1+k)t-4t^3+\beta .
\]
Use the exact values
\begin{equation}\label{eq:witness}
 \begin{aligned}
 p&=0.13790188337, & R&=-2.6583945873,\\
 k&=-0.14285653287, & \beta&=0.000000001587,\qquad \eps=10^{-32}.
 \end{aligned}
\end{equation}
For each sign there is exactly one solution with
\(j<|1/x(-1)|<j+1\) for each \(j=3,4,5,6\).

\subsection{A fourth derivative and five signs}
On a nonzero graph put \(\sigma=\sgn x\) and \(z=x^{-2}+2P\).
Then \(z'=-2\sigma\eps b\sqrt{z-2P}\).
Write \(z_0=z(-1)\) and introduce
\[
 M=5/2,\qquad D_0(t)=1+2P(t)/M,\qquad
 q=\frac{M}{z_0+M},\qquad W=\frac{z-z_0}{z_0+M}.
\]
All finite nonzero initial values have \(0<q<1\). The equation and
the condition for closure are
\begin{align}
 W'&=-2\sigma\eps\sqrt{q/M}\, b\sqrt{1-qD_0+W},
                         \qquad W(-1)=0, \label{eq:W}\\
 J_\sigma(q)&=\int_{-1}^1 b(t)\sqrt{1-qD_0(t)+W(t)}\dd t=0 .
                                                     \label{eq:Jactual}
\end{align}
Let \(F(q)=\int b\sqrt{1-qD_0}\), \(q_j=5/(5+2j^2)\).
We will use
\begin{equation}\label{eq:four}
  F^{(4)}(q)>9\cdot10^{-5}\quad(0<q<1),\qquad
  (-1)^{j-3}F(q_j)>5\cdot10^{-11}\quad(3\le j\le7).
\end{equation}

Here are the finite checks and a bound for the whole tail. Let
\(D_\pm(t)=D_0(\pm t)=1-(1-t)C_\pm(t)\) for \(0\le t\le1\),
and \(b_0=b-\beta\). We have \(D_+\ge D_-\), \(|b|<6\), and
\begin{equation}\label{eq:bern}
\begin{array}{c|l}
\text{interval}&\text{bounds}\\ \hline
 {[-1,1]} & D_0>0\\
 {[0,1]} & C_\pm>1/10\\
 {[0,2/3]} & D_+<9/10,\quad b_0<2\\
 {[2/3,1]} & b_0<0\\
 {[19/20,1]} & C_+<4,\quad C_->5,\quad b_0<-1 .
\end{array}
\end{equation}
In particular \(D_0\le1\). To verify the table by rational
arithmetic, divide each of the first two intervals into ten equal
parts, and \([0,2/3]\) into twelve for \(D_+\). Leave the remaining
tests undivided. After affine substitution onto \([0,1]\), for
a polynomial \(\sum_{i=0}^n a_i t^i\) check the bounds on
\(\sum_{i=0}^j a_i\binom ji/\binom ni\), \(0\le j\le n\).
These are its coefficients in the nonnegative Bernstein basis
whose sum is one.

Write \(m_n=\int bD_0^n\). Pairing \(t,-t\), the odd part contributes
\(b_0(t)(D_+^n-D_-^n)\) on \([0,1]\). For \(n\ge100\),
\eqref{eq:bern} gives
\begin{align*}
 m_n&\le 2(9/10)^n+\frac{20\beta}{n+1}
           -\int_0^{1/20}\big((1-4s)^n-(1-5s)^n\big)\dd s\\
 &\le 2(9/10)^n+\frac{20\beta-1/20+(4/5)^{n+1}/4}{n+1}<0.
\end{align*}
The last inequality follows at \(n=100\) and then by monotonicity
after multiplication by \(n+1\).

For \(n<100\), multiply successively by \(D_0\) starting at \(b\)
and use \(m_n=\sum_{i\ge0}2[t^{2i}](bD_0^n)/(2i+1)\). This gives
\[
         m_4<-10^{-4},\qquad m_n<0 \quad(5\le n\le99).
\]
Set \(c_0=1\), \(c_n=c_{n-1}(2n-3)/(2n)\).
Then \(F=\sum c_n m_n q^n\). Since \(c_n<0\) for \(n\ge1\),
\(F^{(4)}\ge24c_4m_4>9\cdot10^{-5}\).
At the five rational nodes use the sum through \(n=24\) with
error \(12q_j^{25}/(1-q_j)\). The resulting enclosures are
\[
 \begin{gathered}
  10^{14}(-1)^{j-3}F(q_j)\in[a_j,a_j+1],\\
    (a_3,a_4,a_5,a_6,a_7)=(5378,5535,5810,5748,5948).
 \end{gathered}
\]
The rational checks in this subsection are implemented in
\texttt{verify/cubic.py}. This proves \eqref{eq:four}.

\subsection{Control up to the ends of the return interval}
The four sign changes in \eqref{eq:four} give four distinct zeros
between the extreme nodes. By Rolle's theorem \(F'\) has exactly
three zeros, all between those four. Consequently \(F\) is decreasing
to the left of \(q_7\) and increasing to the right of \(q_3\),
and \(F>5\cdot10^{-11}\) on the two exterior intervals.

For every nonzero real solution defined throughout \([-1,1]\),
\eqref{eq:W} gives \(|W|<100\eps\). Indeed, up to a first equality
the integral of the absolute right side is at most
\(24\eps\sqrt{(1+100\eps)/M}<100\eps\). The inequality
\(|\sqrt a-\sqrt b|\le\sqrt{|a-b|}\) for \(a,b\ge0\) yields
\begin{equation}\label{eq:globalerror}
                |J_\sigma-F|\le12\sqrt{100\eps}<10^{-11}.
\end{equation}
This excludes both exterior intervals even when the radicand along
a solution approaches zero.

For the interior calculation take the complex discs of radius \(1/50\)
about every point of \([q_7,q_3]\). There \(\Re q>0,\ |q|<1/4\).
While \(|W|\le100\eps\), the radicand in \eqref{eq:W} has real
part greater than \(7/10\), and
\(24\eps\sqrt{(5/4+100\eps)/(4M)}<100\eps\).
Thus the principal square roots give analytic solutions throughout
the time interval on these discs. For real \(q\) in the segment
these solutions reconstruct finite \(x\) of either chosen sign.
Rationalizing the difference of square roots gives
\(|J_\sigma-F|\le1200\eps\) in the discs. Cauchy's estimate gives
\[
       |J_\sigma^{(4)}-F^{(4)}|
                \le 24\cdot1200\eps\cdot50^4<9\cdot10^{-5}.
\]
By \eqref{eq:four} and \eqref{eq:globalerror} each \(J_\sigma\)
has exactly four simple zeros, one in each
\((q_{j+1},q_j)\), \(3\le j\le6\).
The changes of initial coordinate are nonsingular there. Finally
\(\int B=2\eps\beta\ne0\), so the origin has multiplicity two.
This proves the count for \eqref{eq:witness}.

%% file: oneside.tex
\section{Eight hyperbolic solutions of the same sign}\label{sec:oneside}

We perturb a proportional center with constant solution \(x=-1\)
at \(\eps=0\). In \(-1<x<0\) an exponential term in the first
variation can be made very small. The remaining integral then
crosses a constant level repeatedly.

On \([-1,1]\) put
\begin{equation}\label{eq:same}
\begin{aligned}
 P&=(1-t^2)(20-15t+135t^2),& h&=t^2+p t-1657/5000,\\
 p&=0.1253713387065110359909403346315826878781,
       &C&=3\cdot10^{-6},\\
 B&=-P'+\eps C/2,\qquad A=B+\eps h,&\eps&=10^{-120}.
\end{aligned}
\end{equation}
The finite decimal is exact. We will show that every nonzero
closed solution lies strictly between \(-1\) and \(0\), and there
are exactly eight, all hyperbolic. Replacing \(B\) by \(-B\)
reflects them to the positive branch.

\subsection{An exponential moment and a sequence of signs}
Write
\[
            D=\int h e^P,\qquad
            \beta=\int h=2(1/3-1657/5000).
\]
Here \(0\le P<69,\ |h|<2\), since
\(P\le(1-t^2)(35+135t^2)\).
The needed rational estimates are
\begin{equation}\label{eq:expmom}
          -11\cdot10^{-9}<D<-9\cdot10^{-9},\qquad
             \int h(70-P)^j>0\quad(j=0,1,\ldots).
\end{equation}
For \(D\) integrate the exponential series through degree \(360\)
in \(P\), with error at most
\(4\cdot69^{361}/(361!(1-69/362))<10^{-103}\).
For \(0\le j<100\) use exact integration of the monomials.
These checks are in \texttt{verify/oneside\_independent.py}
and \texttt{verify/oneside\_domain.py}.
On \([-7/10,7/10]\) one has \(P\ge9\), and outside this interval
\(h>0\). On \([99/100,1]\), \(h\ge1/2\) and \(P\le4\).
Thus \(\int h(70-P)^j\ge66^j/200-4\cdot61^j>0\) for \(j\ge100\).
Expanding around \(P=70\) also gives \(\int h e^{-aP}>0\)
for every \(a\ge0\).

\subsection{Excluding the other branches}
For a finite nonzero trajectory let
\begin{equation}\label{eq:wt}
     w=1+1/x,\qquad U=e^P w e^{-w},\qquad
     U'=\eps(CU/2+h e^{P-w}).
\end{equation}
The coordinate \(U\) has the same endpoint conversion and is
strictly monotone in \(w\) on either side of \(1\).

For \(w>1\) put \(s=-1-\log U\). Then
\[
          w-1-\log w=s+P,\qquad
          s'=-\eps(C/2+h/w),\qquad |s(t)-s(-1)|\le5\eps .
\]
Write \(f(q)=1/w\) for \(q=w-1-\log w>0\), with \(w>1\).
All \((-1)^j f^{(j)}\) are positive, by induction from
\(-f'=f^2/(1-f)\) and its power series in \(f\).
Let \(s_0=s(-1)>0\). For \(0\le u<s_0+70\) the Taylor sums of
\(f(s_0+70-u)\) at \(u=0\) have nonnegative terms and are bounded
above by \(f(s_0+70-u)\) by Taylor's remainder. Thus the radius
is at least \(s_0+70\). By analytic continuation the series sums
to \(f(s_0+P)\) at \(u=70-P\), uniformly in time. By \eqref{eq:expmom},
\(\int h f(s_0+P)>0\). Since
\(\dd(1-f)^2/\dd q=2f^2\le2\), replacing \(s_0\) by \(s(t)\)
changes the integral by at most \(4\sqrt{10\eps}<C\).
Closure in \(s\) is impossible.

Now take \(w<1\) and \(U_0=U(-1)\ge-e^{-14}\), so \(U_0<1/e\).
As long as \(|U|\le2\), \(w\ge-1\) and \(e^{P-w}\le e^{70}\).
Thus \eqref{eq:wt} gives \(|U-U_0|\le10^{32}\eps\), excluding
a first exit. Let \(W\) invert \(w e^{-w}\) on \(w\le1\).
On \([-1,1]\) its direct map has derivative at least \((1-w)/e\),
so the inverse has modulus of continuity \(\sqrt{2e|\Delta|}\)
for increments \(\Delta\) in that image. Consequently the
displacement in \(U\) divided by \(\eps\) differs from
\[
              G(U_0)=C U_0+\int h\exp\big(P-W(U_0 e^{-P})\big)
\]
by at most \(C\,10^{32}\eps+4e^{70}\sqrt{2e\,10^{32}\eps}<10^{-11}\).

For \(0\le U_0<1/e\), Lagrange inversion gives
\[
          e^{-W(z)}=1-z-\sum_{l\ge2}
                     \frac{(l-1)^{l-1}}{l!}z^l,\qquad |z|<1/e .
\]
By \eqref{eq:expmom}, \(G(U_0)\le D+(C-\beta)U_0\le D\).
For negative \(z\), the derivative of \(e^{-W(z)}-1+z\)
is \(-W(z)/(1-W(z))\) of magnitude at most \(|z|\).
Thus for \(-e^{-14}\le U_0<0\),
\[
             G(U_0)\le D+(C-\beta)U_0+2U_0^2<-4\cdot10^{-9}.
\]
This excludes the entire region, including \(U_0=0\).

\subsection{The branch between \texorpdfstring{\(-1\)}{-1} and zero}
The remaining initial values have \(U_0<-e^{-14}\), hence \(w<0\)
and \(-1<x<0\) initially.
Write \(w=-y,\ s=\log(-U)=y+\log y+P\), and let \(Y(a)>0\)
solve \(Y+\log Y=a\). With \(K(a)=1/Y(a)\) we have
\begin{equation}\label{eq:K}
           s'=\eps(C/2-hK(s-P)),\qquad
                   F(s)=C-\int hK(s-P).
\end{equation}
For \(s\ge-15\) we have \(K(s-P)\le e^{85}\) and
\(|K'|,|K''|\le K\), since \(-K'=K^2/(1+K)\).
The factor of \(\eps\) in \eqref{eq:K} and its first two
\(s\)-derivatives are bounded by \(10^{38}\). For every
\(s(-1)\ge-14\) the shot therefore exists with
\(|s(t)-s(-1)|\le2\eps\,10^{38}\), so \(w<0\) throughout.
Also \(|\pp s(t)/\pp s(-1)-1|\le4\eps\,10^{38}\).
The displacement divided by \(\eps\) and its derivative in \(s(-1)\)
differ from \(F,F'\) by less than \(10^{-40}\). For \(s\ge10^7\) one has
\(Y(s-P)>s/3\), hence \(F(s)\ge C-12/s>10^{-6}\).

We give the finite test for the remaining interval. It uses the
separation
\begin{equation}\label{eq:splitexp}
 \begin{aligned}
  F(s)&=C-D e^{-s}-\int h M(s-P),&
     M(a)&=\frac{1-e^{-Y(a)}}{Y(a)},\\
  M'&=-M+z,\qquad z=\frac1{1+Y},& z'&=z^3-z^2 .
 \end{aligned}
\end{equation}
The functions \(M,z\) are holomorphic and bounded by one
in absolute value wherever
\begin{equation}\label{eq:region}
        |\Im a|<\pi/2\qquad\text{or}\qquad |\Im a|<\exp(\Re a).
\end{equation}
Indeed for \(Y=r e^{i\theta}\) with \(|\theta|<\pi/2\) and
\(\Im a=b\) one must have \(\theta+r\sin\theta=b\).
For fixed \(r\) there is a unique such angle if \(|b|<\pi/2+r\).
As \(r\) increases through the admissible range,
\(\log r+r\cos\theta\) has derivative
\(1/r+\cos\theta+r\sin^2\theta/(1+r\cos\theta)>0\).
Its range extends to \(+\infty\) from \(-\infty\) if
\(|b|\le\pi/2\), and from \(\log(|b|-\pi/2)\) otherwise.
This gives a holomorphic inverse with \(\Re Y>0\)
on \eqref{eq:region}. Use \(M=\int_0^1e^{-uY}\dd u\).

\subsection{Interval verification of the count}
For each interval of center \(c\) and half-length \(v\) below,
use degree \(24\) Taylor polynomials of \(F,F'=\dd F/\dd s\) in
\(x=(s-c)/v\). The first list consists of \([i,i+1]\) for
\(i=-14,\ldots,119\). On the second list start at \(a=120\),
take \(c=16a/15,\ v=c/16\), and replace \(a\) by \(17c/16\)
until the right end exceeds \(10^7\).
Use discs in \(s\) of radii \(3/2\) and \(c/4\), respectively.
On these discs \(|F|,|F'|\le12\) by \eqref{eq:expmom},
\eqref{eq:splitexp} and \eqref{eq:region}. Cauchy's estimate bounds
the error for \(|x|\le1\) by \(E_s=12r^{25}/(1-r)\), with
\(r=1/3,1/4\), respectively.

For the Taylor coefficients we use the \(14\)-point Gauss--Legendre
rule on time intervals. Starting with \([-1,1]\), bisect each piece
of center \(m\) and half-length \(l\) until both conditions hold,
\[
 4l\le\tfrac14,\qquad
 \sum_{j\ge1}\big|[t^j]P(m+4lt)\big|\le L,\qquad
 L=\begin{cases}
  3/4 &\text{on the first list},\\
  2^{\lfloor\log_2(c/8)\rfloor} &\text{on the second list}.
 \end{cases}
\]
On the resulting complex time discs of radius \(4l\) we have
\(|h|\le2\), since \(|t|\le1+3l\) in the original variable.
On the first list reduce the \(s\)-radius to \(3/4\) for this
quadrature, so \(|\Im(s-P)|\le3/2\).
For \(|s-c|\le c/4\) on the second,
\(\Re(s-P)\ge5c/8-69,\ |\Im(s-P)|\le3c/8\).
Thus \eqref{eq:region} applies throughout, and the integrands
\(h M,h M'\) are bounded by four. Their Taylor coefficients of
order \(j\) in \(x\) are bounded by \(4(2/3)^j\).
Truncating each in time to degree \(27\) costs at most
\(4(2/3)^j4^{-28}/(1-1/4)\) on the real piece.
The rule has positive weights and is exact through degree \(27\).
Multiplying by four for integral and quadrature over length two
and summing in \(j\) bounds the time quadrature error by
\(E_t=48\cdot4^{-28}/(1-1/4)\) for each Taylor polynomial.

The computation in \texttt{verify/oneside\_domain.py} encloses
all operations by real balls, with \(192\) and \(960\) bits on
the two lists. At real nodes use \(Y(a)\) equal to the positive
Lambert function at \(e^a\), then \eqref{eq:splitexp} for all
derivatives. Evaluate the polynomials by interval Horner evaluation
and add the error bound \(E_s+E_t\). Accept an interval if \(F\)
has strict sign, or if \(F'\) has strict sign and \(F\) has strict
signs at both ends. Otherwise bisect and repeat. All sign tests
used for acceptance have margin \(>10^{-18}\), so they also hold
for the actual divided displacement and derivative. Each initial
\(s\)-interval was accepted without bisection. Crossings are a
subset of the derivative tests.
\[
\begin{array}{c|r|r|r|r}
 &\text{initial}&\text{accepted by }F&
        \text{accepted by }F'\text{ and endpoints}&\text{crossings}\\ \hline
 \text{first list}&134&126&8&6\\
 \text{second list}&91&88&3&2
\end{array}
\]
Hence there are exactly eight simple zeros.
The script \texttt{verify/oneside.py} also verifies the eight
crossings locally by integer arithmetic. The coordinate changes are nonsingular
along these solutions and \(\int B=\eps C\ne0\), proving the
asserted count on the full domain.

%% file: smale-pugh.bbl
\begin{thebibliography}{10}

\bibitem{Alwash}
M.~A.~M. Alwash,
\emph{Polynomial differential equations with piecewise linear coefficients},
\arxiv{1009.6019v1}, 2010.

\bibitem{BB}
D.~Batenkov and G.~Binyamini,
\emph{Uniform upper bounds for the cyclicity of the zero solution of
the Abel differential equation},
J. Differential Equations \textbf{259} (2015), 5769--5781.
\doi{10.1016/j.jde.2015.07.009}.
Numbering as in \arxiv{1504.02208v1}.

\bibitem{BY}
M.~Blinov and Y.~Yomdin,
\emph{Generalized centre conditions and multiplicities for polynomial
Abel equations of small degrees},
Nonlinearity \textbf{12} (1999), 1013--1028.
\doi{10.1088/0951-7715/12/4/317}.

\bibitem{BPY}
M.~Briskin, F.~Pakovich and Y.~Yomdin,
\emph{Algebraic geometry of the center-focus problem for Abel differential
equation}, \arxiv{1211.1296v3}, 2014.

\bibitem{Uniform}
A.~Gerko (listed contributor),
\emph{Uniform finiteness of limit cycles of planar polynomial vector fields},
\hexagon{2612.02523v1}, 2026.
\href{https://github.com/agerko1729/hilbert-16-uniform/blob/b415e7ba0ec3fc30b65fb2a4bc1564c7a0f9f2b2/Hilbert16/ODE.lean}{Lean definitions} and
\href{https://github.com/agerko1729/hilbert-16-uniform/blob/b415e7ba0ec3fc30b65fb2a4bc1564c7a0f9f2b2/Hilbert16/Main.lean}{theorem statement}.

\bibitem{Many}
A.~Gerko (listed contributor),
\emph{Superpolynomially many limit cycles in planar polynomial systems},
\hexagon{2612.06171v1}, 2026.
\href{https://github.com/agerko1729/smale13/blob/d8f0c15325206f3a24cb9a4f20bdf2bebcea023b/paper/smale13.tex#L506-L513}{Arithmetic formula bound, Lemma~2.1}.

\bibitem{HTZ1}
J.~Huang, R.~Tian and Y.~Zhao,
\emph{A Chebyshev criterion for at most two non-zero limit cycles
in Abel equations}, Nonlinearity \textbf{39} (2026), 015030.
\doi{10.1088/1361-6544/ae3b8f}.
Numbering as in \arxiv{2506.14091v2}.

\bibitem{HTZ2}
J.~Huang, R.~Tian and Y.~Zhao,
\emph{On the number of limit cycles in generalized Abel equations
with coefficients having the Chebyshev property},
Canad. J. Math., published online 11 December 2026.
\doi{10.4153/S0008414X26102867}.
Numbering as in \arxiv{2608.15618v1}.

\bibitem{LN}
A.~Lins Neto,
\emph{On the number of solutions of the equation
\(\frac{dx}{dt}=\sum_{j=0}^n a_j(t)x^j,\ 0\le t\le1\),
for which \(x(0)=x(1)\)}, Invent. Math. \textbf{59} (1980), 67--76.
\doi{10.1007/BF01390315}.

\bibitem{OAI}
OpenAI,
\href{https://github.com/openai/math/blob/3344da59991ed94f9ba711217b29c1d760badfa6/preprints/uniform-bounds-for-planar-polynomial-limit-cycles-September-24-2026/uniform-bounds-for-planar-polynomial-limit-cycles-September-24-2026.pdf}{\emph{Uniform bounds for planar polynomial limit cycles}},
preprint, 24 September 2026.

\end{thebibliography}
